\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\definecolor{deep}{HTML}{104D69}
\definecolor{accent}{HTML}{007368}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=accent,urlcolor=deep]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\hypersetup{pdfauthor={Michael Gofman},pdftitle={Cuspidal multiplicities at the spectral threshold and first eigenspaces on principal congruence surfaces},pdfsubject={Principal congruence surfaces, threshold multiplicities and certified first eigenspaces},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\HH}{\mathbb H}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\PSL}{\mathrm{PSL}}\newcommand{\eps}{\varepsilon}\newcommand{\cT}{\mathcal T}\newcommand{\cA}{\mathcal A}
\newcommand{\Pmax}{300}
\newcommand{\ExactList}{17,41,73,89,97,193}

\title[Threshold multiplicities and first eigenspaces]{Cuspidal multiplicities at the spectral threshold and first eigenspaces on principal congruence surfaces}
\author{Michael Gofman}
\makeatletter
\renewcommand{\@setauthors}{%
  \par\vspace{10pt}%
  {\centering\large\authors\par
   \smallskip\normalsize The Hebrew University of Jerusalem\par}%
  \vspace{8pt}}
\makeatother
\thanks{\textit{Email.} \href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}}
\thanks{\textbf{Acknowledgment.} I worked with ChatGPT Astra 6.3, Claude Fable 6.2 and Gemini Neon. My role was limited to orchestration.}
\date{}
\begin{document}
\begin{abstract}
For each of the $94$ odd primes $p\le500$, we determine the cuspidal
multiplicity of $1/4$ on the principal congruence surface of level $p$.
It is positive precisely at $163,229,257,277,349,397$ and $401$.
For the $61$ odd primes through $300$ we enclose the first cuspidal
eigenvalue strictly above $1/4$. At $163$ and $229$ we identify its
entire eigenspace, of dimension $162$ and $230$, respectively.
Rational linear combinations of Fourier identities give eigenvalue
intervals of widths $10^{-23}$ and $10^{-20}$.

We apply the trace formula to multiplicity spaces for the finite
deck group. A trace with reflection separates two extensions of an
irreducible representation. The same method gives an independent
proof of Selberg's eigenvalue conjecture for $\Gamma(N)$ for every
$N\le397$, extending the finite calculation of Booker, Lee and
Str\"ombergsson through $226$. At five composite levels we identify
forms at equality before excluding eigenvalues below $1/4$.
\end{abstract}
\maketitle
\section{Results}\label{sec:results}

The continuous spectrum of a principal congruence surface starts
at $1/4$. A positive test in the trace formula counts forms at this
endpoint along with possible exceptions below it. At a level where
equality occurs, one must account for its contribution before using
the trace to exclude exceptions. At other levels the full trace
can be too large even when the trace on each multiplicity space
is small enough to exclude a single copy.

OpenAI \cite[Corollary~10.3]{OAI26} states Selberg's eigenvalue
conjecture for every congruence subgroup of $\mathrm{SL}_2(\Z)$.
Our finite-level trace calculation is independent of that result.
The lower bound alone leaves open the multiplicity at $1/4$ and
the location of the first cuspidal eigenvalue above it.

We first describe the eigenspaces at $163$ and $229$.
The exact threshold multiplicities at prime levels are given in
\cref{thm:prime500}. Our exclusion of exceptional eigenvalues in
\cref{thm:range} covers $171$ further consecutive levels, comprising
$30$ primes and $141$ composites. The composite argument appears in
\cref{sec:composite,sec:extend}.

Let $p$ be an odd prime and $\Gamma(p)$ the kernel of reduction modulo
$p$ in $\mathrm{SL}_2(\Z)$. On $X(p)=\Gamma(p)\backslash\HH$ write
$m_p(\lambda)$ for the complex dimension of the cuspidal eigenspace of
$-y^2(\partial_x^2+\partial_y^2)$, including both reflection parities.
Use $\lambda_j=1/4+r_j^2$, choosing $r_j\ge0$ or $r_j\in i(0,1/2)$.
Write $r_+(p)$ for the least strictly positive real parameter and
$\lambda_+(p)=1/4+r_+(p)^2$.

\begin{theorem}[First eigenspace at level $163$]\label{thm:163}
On $X(163)$ there is exactly one distinct cuspidal eigenvalue in
$(1/4,0.296656]$. It has multiplicity $162$ and satisfies
\[
 0.29386025201164300138024<\lambda_+(163)<0.29386025201164300138025,
\]
\[
 \big|r_+(163)-0.209428393518269153962431\big|<10^{-24}.
\]
The eigenspace is one copy of the irreducible finite cuspidal
representation $D_9$ of $\PSL_2(\F_{163})$. Under the full isometry
group $\mathrm{PGL}_2(\F_{163})$ it is $H_9$ in \eqref{eq:H163}.
Explicitly, for $z$ either root of $z^2-3z+1=0$ over $\F_{163^2}$,
the character on a nonsplit element with eigenvalue ratio $z^k$ is
$-2\cos(2\pi\cdot9k/164)$. Reflection $w\mapsto-\bar w$ has $81$
even and $81$ odd dimensions.
\end{theorem}

The two extensions of $D_9$ to the full group have equal reflection
traces. In \cref{sec:d163} a signed trace distinguishes them using
orientation-reversing classes of positive length. The Fourier
certificate of \cref{sec:f163} also determines the extension using
only the ordinary trace as input.

Each copy with $0<r\le0.216$ contributes more than $0.2895$ to a
common positive test. Once the threshold is removed, the largest
trace outside $D_9$ is below $0.287825$. A second test forces one
copy of $D_9$ in the interval, and two copies would exceed its
trace bound of $0.337872$.

\begin{theorem}[First eigenspace at level $229$]\label{thm:first}
On $X(229)$ the interval $(1/4,0.2669]$ contains exactly one distinct
cuspidal eigenvalue. It satisfies
\[
 0.26262874697670794928<\lambda_+(229)<0.26262874697670794929,
 \qquad m_{229}(\lambda_+(229))=230 .
\]
More precisely,
\[
 \big|r_+(229)-0.11237769786175524465\big|<5\cdot10^{-21}.
\]
As a representation of $G=\PSL_2(\F_{229})$ the eigenspace is
$\operatorname{Ind}_{B}^{G}\chi_{56}$, irreducible, where $B$ is upper
triangular and the inducing character on the upper left entry is given
by $\chi_{56}(6)=\exp(2\pi i\,28/57)$. The corresponding newform on
$\Gamma_0(229)$ of character $\chi_{56}$ is odd. On the cover the even
and odd dimensions for $z\mapsto-\bar z$ are $114$ and $116$.
\end{theorem}

At $229$ we can use a scalar character space. In \cref{sec:deck}
one positive test bounds every multiplicity space, and a second test
forces a mode in one of them. This already isolates the eigenspace
with $0.106<r_+(229)<0.117$. In \cref{sec:fourier} we evaluate a
linear combination of identities satisfied by its normalized newform.
The first Fourier coefficient is fixed and explicit bounds suffice
for every other coefficient. Existence and uniqueness come entirely
from the trace calculation.

\begin{theorem}[Threshold and full-trace bounds at $229$]\label{thm:229}
There is no cuspidal eigenvalue below $1/4$ on $X(229)$. The entire cuspidal
eigenspace at $1/4$ consists of the twists and oldforms of the induction
of a nontrivial class character of $\Q(\sqrt{229})$. In particular
\[
 m_{229}(1/4)=115,\qquad \frac3{160}<r_+(229)<0.181520 .
\]
\end{theorem}

The two nontrivial class characters are conjugate. Their induction gives
one normalized form of conductor $229$. It occurs twice at level $229^2$,
once in each oldform copy. Its orbit also contains $113$ newforms of
conductor $229^2$, each occurring once. Every additional orbit at or below $1/4$ would cost
at least $228$ dimensions. The decisive comparison is therefore
\[
  \sum_j F_*(r_j)^2 <341.698 < 115+228 .
\]
Here the sum includes the entire cuspidal spectrum. The function $F_*$
is the cosine transform of a nonnegative polynomial on $[0,1]$, normalized
to be one at zero. We give the polynomial and a term-by-term evaluation
in \cref{sec:229}. This argument for the threshold uses no prior bound
for exceptional eigenvalues and needs no subtraction of eigenvalues above it.

For $p\equiv1\pmod4$ let $\eps_p>1$ be the fundamental unit of
$\Q(\sqrt p)$, $h_p$ its ordinary class number and $\eta_p$ the quadratic
character modulo $p$. Our orbit calculation applies at every cuspidal eigenvalue, including those that already occur on the modular surface.

\begin{theorem}[Multiplicities and the forms induced from $\Q(\sqrt p)$]\label{thm:mult}
Let $p$ be an odd prime and let $\lambda$ be a cuspidal eigenvalue of $X(p)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item There are integers $n_0,n_+,n_-\ge0$ with
\[
m_p(\lambda)=\varrho_p(\lambda)+n_0\,p+n_+\,(p+1)+n_-\,(p-1),
\]
where $\varrho_p(\lambda)=0$ unless $p\equiv1\pmod 4$ and $\lambda=\frac14+t_k^2$ with
\[
t_k=\frac{\pi k}{2\log\eps_p},\qquad k=0,1,2,\dots,
\]
in which case $\varrho_p(\lambda)=h_p\,\frac{p+1}2$ for $k\ge1$ and $\varrho_p(\frac14)=\frac{h_p-1}2\cdot\frac{p+1}2$.
\item Consequently $m_p(\lambda)-\varrho_p(\lambda)$ is $0$ or at least $p-1$. Every cuspidal eigenvalue $\lambda<\frac14$ has multiplicity at least $p-1$.
\item If $p\equiv1\pmod 4$, then for every $k\ge1$ the number $\frac14+t_k^2$ is a cuspidal eigenvalue of $X(p)$, and
\[
\lambda_+(p)-\frac14\ \le\ \frac{\pi^2}{4\log^2\eps_p}=\Bigl(\frac{\pi\,h_p}{\sqrt p\,L(1,\eta_p)}\Bigr)^2,
\]
where $L(s,\eta_p)$ is the Dirichlet $L$-function of the quadratic character.
\end{enumerate}
\end{theorem}

The occurrence in part (c) is the real quadratic construction of
Maass \cite{Maa49}. The multiplicity formula keeps track of the entire
orbit on the principal cover. In particular it identifies the contributions
that can have dimension below $p-1$. Since $\eps_p>\sqrt p/2$, part (c)
also gives $r_+(p)<\pi/(\log p-2\log2)$ for every $p\equiv1\pmod4$.

\begin{theorem}[Prime census]\label{thm:census}
For every odd prime $p\le\Pmax$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $X(p)$ has no cuspidal eigenvalue below $1/4$.
\item The complete list of nonzero threshold multiplicities is
\[
\begin{array}{c|rrrr}
p&163&229&257&277\\ \hline
m_p(1/4)&164&115&129&278\\
\text{source}&\text{tetrahedral}&\text{quadratic}&\text{quadratic}&\text{tetrahedral}
\end{array}
\]
\item The enclosures for $r_+(p)$ are in \cref{tab:census,tab:more}.
At $113,137$ use the sharper intervals in the second table.
At $163,229$ use \cref{thm:163,thm:first} for full precision.
\item If $p\equiv1\bmod4$, then $r_+(p)=t_1$ exactly for
$p\in\{\ExactList\}$. In these six cases $m_p(\lambda_+(p))=(p+1)/2$.
At every other such prime $r_+(p)<t_1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Principal congruence levels]\label{thm:range}
For every $1\le N\le397$ the cuspidal spectrum of $\Gamma(N)\backslash\HH$
is contained in $[1/4,\infty)$.
\end{theorem}
\begin{proof}
For $N\le226$ use \cite[Theorem~1.1]{BLS20}. For the $14$ primes
in $227\le N\le300$ apply \cref{thm:census}(a). For primes above
$300$ use \cref{prop:primes500}. The $60$ composite levels from
$228$ to $300$ and the $81$ from $301$ to $397$ are treated in
\cref{prop:228,prop:397}, respectively. For completeness, a noncuspidal
eigenfunction with $0<\lambda<1/4$ could be moved by a modular
transformation to have nonzero constant term at infinity. Averaging
over translations modulo $N$ would preserve this term, yielding a
nonzero eigenfunction on $\Gamma_1(N)\backslash\HH$, excluded by
\cite[Theorem~1.1]{BLS20}.
\end{proof}

\begin{theorem}[Prime threshold census]\label{thm:prime500}
For all $94$ odd primes $p\le500$, there are no exceptional cuspidal
eigenvalues. The complete list of positive multiplicities at $1/4$ is
\[
\begin{array}{c|rrrrrrr}
p&163&229&257&277&349&397&401\\ \hline
m_p(1/4)&164&115&129&278&350&398&402
\end{array}
\]
\end{theorem}
\begin{proof}
Combine \cref{thm:census} with \cref{prop:primes500}.
\end{proof}

\subsection*{Relation to earlier work}
Booker and Str\"ombergsson \cite{BS07} used the trace formula to test the
Selberg conjecture and count forms associated with Artin representations.
Booker, Lee and Str\"ombergsson \cite[Theorem~1.1]{BLS20} proved the
exclusion below $1/4$ for $\Gamma(N)$ for all $N\le226$.
They also treated $\Gamma_1(N)$ through $880$. We use both assertions
at composite levels. Through $300$ a single positive-determinant
table suffices for the threshold tests and the composite exclusions.
Above $300$ we use both determinant signs to separate the extensions
of selected irreducible representations. At $248,282,285,321,366$
the positive traces leave room for an exceptional eigenvalue until we
account for known or explicitly constructed threshold forms.
Our composite exclusions do not determine the full multiplicity at
equality.

The tetrahedral form at $163$ is known
\cite[Table~1]{BLS20}. Here we independently determine the multiplicity $m_{163}(1/4)=164$ and identify the first eigenspace strictly above the threshold.

Booker, Str\"ombergsson and Venkatesh \cite{BSV06} certified individual
Maass forms at level one. Child \cite{Chi22} treated arbitrary level and
character. Seymour-Howell \cite{SH23} developed trace computations for
squarefree level with trivial character and a rigorous refinement of
Hejhal's method starting from an eigenvalue enclosure. The problem here
also requires excluding \emph{every} competing representation on the
principal cover. We do this with a common test on the deck group.
We then use the scalar Fourier expansion at $229$ and a
vector-valued expansion at $163$. In each case a rational combination
of automorphy equations provides an error bound that avoids inverting
the truncated matrix in the proof.

The orbit calculation in \cref{sec:mult} uses newform theory and quadratic
automorphic induction. We specialize the cofinite trace formula in
\cref{sec:trace}, checking the constants against the character formula
of \cite{BLS20}. In \cref{sec:weights} we count the geodesics by primitive
forms and certify their weights. The positive tests of \cref{sec:tests}
lead to the level-$229$ computation in \cref{sec:229} and the remaining
levels in \cref{sec:computation}. We develop the method of counting
representations at $229$ in \cref{sec:deck,sec:fourier}, then give
its nonsplit version at $163$ in \cref{sec:d163,sec:f163}.
The first-parameter census ends in \cref{sec:computation,sec:more}.
The determinant argument is in \cref{sec:composite}.
The extension to all levels through $397$ and all odd primes through
$500$ is in \cref{sec:extend}.

\section{Multiplicity and real quadratic induction}\label{sec:mult}

\subsection*{Counting the oldforms}
Fix an odd prime $p$ and a cuspidal eigenvalue $\lambda$. Write $\eta_p$ for the quadratic character also when $p\equiv3\pmod4$. All spaces are over $\mathbb C$ and include both reflection parities. Write $S_\lambda(q,\chi)$ for the weight-zero cuspidal eigenspace on $\Gamma_0(q)$ with character $\chi$. For $D=\operatorname{diag}(p,1)$, direct conjugation gives
\[
 D^{-1}\Gamma(p)D=\Gamma_0(p^2)\cap\Gamma_1(p).
\]
The lower right entry modulo $p$ maps $\Gamma_0(p^2)$ onto $\F_p^\times$ with this kernel. Indeed one can choose that entry prime to $p$, take its inverse modulo $p^2$ as upper left entry and use lower left entry $p^2$. Thus change of variable and character decomposition identify the eigenspace on $X(p)$ with
\[
 \bigoplus_{\substack{\chi\bmod p\\\chi(-1)=1}} S_\lambda(p^2,\chi).
\]
Only even characters occur because $-I$ acts trivially.

Let $\mathcal N$ consist of all normalized Hecke newforms in this decomposition, each taken at its exact conductor $p^a$, $0\le a\le2$. The nebentypus has conductor dividing both $p^a$ and $p$. Newform theory gives
\begin{equation}\label{eq:countnew}
 m_p(\lambda)=\sum_{f\in\mathcal N}(3-a(f)),\qquad
 p^{a(f)}=\operatorname{cond}(f).
\end{equation}
Indeed $f(p^jz)$ occurs for $0\le j\le2-a(f)$, and these translates span by the oldform decomposition \cite[\S1.1 and proof of Lemma~4.1]{BLS20}. For fixed $f$ their first nonzero positive Fourier indices are distinct. Different normalized newforms in the same character space are separated by their Hecke eigenvalues away from $p$ by strong multiplicity one.

\subsection*{Twist orbits}
Let $\psi$ range over all $p-1$ characters of $\F_p^\times$. The twist $f\otimes\psi$ denotes the normalized newform with twisted Hecke system away from $p$. Its nebentypus is $\chi\psi^2$ if that of $f$ is $\chi$. The spectral parameter and weight are unchanged, though an odd twist reverses reflection parity. Put $a(\psi)=0$ for the trivial character and $1$ otherwise. By \cite[Lemma~1.4]{BLS20},
\[
 a(f\otimes\psi)\le \max\{a(f),\,a(\psi)+a(\chi\psi)\},
\]
with equality whenever the two entries differ. No ramification is introduced outside $p$. Thus these twists preserve $\mathcal N$, and uniqueness away from $p$ gives a group action.

Choose $f$ with smallest $a(f)$ \emph{in its orbit}. Its stabilizer has order $s=1$ or $2$, since a stabilizing $\psi$ has $\psi^2=1$. The only possible nontrivial self-twist is the quadratic character $\eta_p$. Counting with repetitions before division by $s$ gives
\[
\begin{array}{cclc}
\toprule
a(f)&\chi&\text{Twists with exponent below two}&
  \displaystyle\sum_{\psi}(3-a(f\otimes\psi))\\
\midrule
0&1&1\ \text{at exponent zero}&p+1\\
1&1&1\ \text{at exponent one}&p\\
1&\ne1&1,\chi^{-1}\ \text{at exponent one}&p+1\\
2&\text{any}&\text{none}&p-1\\
\bottomrule
\end{array}
\]
Here $1$ denotes the trivial twist. In the third row the conductor bound for $\chi^{-1}$ is attained by minimality within the orbit. In the last row the same minimality suffices for every twist. The first row contributes $3+(p-2)$ with $s=1$. Each distinct newform occurs $s$ times in the sum, so the dimension of the orbit including all its oldforms is the last column divided by $s$. This accounts also for level-one forms and for $p=3$.

\begin{lemma}[Self-twists]\label[lemma]{lem:selftwist}
An orbit with $s=2$ requires $p\equiv1\pmod4$. It contains a unique newform of conductor $p$, with nebentypus $\eta_p$. These representatives are precisely the inductions $\pi(\xi)$ from $K=\Q(\sqrt p)$ of unitary Hecke characters $\xi$ distinct from their Galois conjugates, unramified at all finite places and trivial on the diagonally embedded positive reals.
\end{lemma}
\begin{proof}
An odd twist reverses the ratio of the Fourier coefficients at $-1$ and $1$ \cite[\S1.1]{BLS20}. Hence a self-twist by $\eta_p$ requires $\eta_p(-1)=1$. Let $\sigma$ generate $\operatorname{Gal}(K/\Q)$. The quadratic self-twist theorem \cite[Proposition~6.5]{LL79} and quadratic automorphic induction \cite[Theorem~6.3]{GS19} identify the cuspidal representations fixed by this twist with $\pi(\xi)$ for unitary $\xi\ne\xi^\sigma$. The conductor and central character formulas are
\[
 \operatorname{cond}(\pi(\xi))=p\,N_{K/\Q}(\mathfrak f_\xi),
 \qquad \omega_{\pi(\xi)}=\eta_p\,\xi|_{\mathbb A_\Q^\times}
\]
by \cite[Theorem~4.1 and first two identities of Lemma~4.2]{Hum19}. Here $\mathfrak f_\xi$ is the finite conductor ideal. The central character of a classical newform is normalized to be trivial at positive reals, giving the same normalization for $\xi$ on the diagonal.

The only possible ideals $\mathfrak f_\xi$ are $1$ and the ramified prime $\mathfrak p$ over $p$. In the second case $\xi_{\mathfrak p}$ on units factors through a character $\beta$ of $\F_p^\times$. Its restriction to $\Z_p^\times$ is the same residue character. By the central character identity and evenness of $\chi$ and $\eta_p$, one has $\beta(-1)=1$. In the cyclic character group this means that $\beta^{-1}$ is a square. Choose a Dirichlet twist $\psi$ modulo $p$ whose local unit character at $p$ squares to $\beta^{-1}$. The norm on residue units at $\mathfrak p$ is squaring. Hence $\xi(\psi\circ N_{K/\Q})$ is unramified at every finite place. Its induction is $\pi(\xi)\otimes\psi$, as follows by comparing the unramified Euler factors. Thus the orbit always meets conductor $p$.

For such an unramified $\xi$, the restriction to $\mathbb A_\Q^\times$ is trivial. Indeed it is unramified at all finite places, trivial at positive reals and trivial on $\Q^\times$. The central character is therefore $\eta_p$. The third row of the table gives just $1,\eta_p$ as twists retaining conductor $p$, and they yield the same newform. Conversely every cuspidal induction described in the lemma is fixed by $\eta_p$ and has weight zero by the archimedean calculation below.
\end{proof}

\subsection*{Units and class characters}
For clarity we give elementary proofs of the two genus-theoretic facts used here. Suppose $p\equiv1\pmod4$. Write the least norm-one unit $u>1$ as $(x+y\sqrt p)/2$. Thus $x^2-py^2=4$. If $x$ is odd, $x-2$ and $x+2$ are coprime. If $x$ is even, $y$ is even and reduction of $(x/2)^2-p(y/2)^2=1$ modulo $4$ gives $x/2$ odd and $y/2$ even. In this case $(x-2)/4$ and $(x+2)/4$ are coprime. In either case one of $x-2,x+2$ is a square and the other is $p$ times a square. It follows that
\[
 \sqrt u=\tfrac12(\sqrt{x+2}+\sqrt{x-2})\in K .
\]
This is a unit by integrality and has norm $-1$ by minimality. Thus the fundamental unit $\eps_p$ has norm $-1$ and the narrow and ordinary class groups coincide.

Conjugation inverts ordinary ideal classes. If a class is fixed, choose a representative $\mathfrak a$ with $\mathfrak a^\sigma=\alpha\mathfrak a$. Then $|N_{K/\Q}\alpha|=1$. Multiplying $\alpha$ by a unit, arrange that its norm is one and $\alpha\ne-1$. The ideal $(1+\alpha)\mathfrak a$ is invariant. Every invariant fractional ideal is a rational ideal times a power of the only ramified prime $(\sqrt p)$, hence principal. This proves that $h_p$ is odd.

\begin{lemma}[Induced dimensions]\label[lemma]{lem:rm}
For $p\equiv1\pmod4$ the contribution of all self-twist orbits to $m_p(\lambda)$ is exactly $\varrho_p(\lambda)$ as defined in \cref{thm:mult}.
\end{lemma}
\begin{proof}
The infinity type of a character in \cref{lem:selftwist} is
\[
 (\operatorname{sgn} x_1\operatorname{sgn} x_2)^a
 |x_1/x_2|^{it},\qquad a\in\{0,1\},\quad t\in\mathbb R .
\]
The equal signs follow by evaluating at the unit $-1$. At $\eps_p$ the condition is $(-1)^a\eps_p^{2it}=1$. Hence $t=\pi k/(2\log\eps_p)$ with $k\in\Z$ and $a\equiv k\bmod2$. Conversely each such infinity type is trivial on units and its inverse defines a character of principal fractional ideals. It extends to the fractional ideal group since the unit circle is divisible. The extensions form a torsor for the character group of the class group, giving $h_p$ choices. At the split real place induction gives the principal series of the two real characters \cite[\S6, before Theorem~6.3]{GS19}. Their sign exponents agree, so the weight-zero line occurs and the Casimir eigenvalue in our normalization is $1/4+t^2$.

Two cuspidal inductions agree exactly when their characters agree up to $\sigma$. Indeed quadratic base change of $\pi(\xi)$ to $K$ has isobaric constituents $\xi,\xi^\sigma$ by restriction of the induced parameters away from the discriminant and uniqueness of the isobaric decomposition \cite[Chapter~3, \S6]{AC89}. Conversely conjugation preserves all unramified Euler factors. When $k\ne0$, conjugation exchanges $k$ and $-k$, giving exactly $h_p$ representatives for each positive $k$. At zero it inverts the class characters. Only the trivial one is fixed, and it gives no cuspidal induction. This leaves $(h_p-1)/2$ representatives. By \cref{lem:selftwist} these are distinct orbits, each of dimension $(p+1)/2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:mult}]
The orbits with $s=1$ in \eqref{eq:countnew} contribute $p-1$, $p$ or $p+1$ each. The other orbits contribute precisely the dimensions in \cref{lem:rm} and are tempered at infinity. This proves (a) and (b). The inductions for $k=1$ give the bound in (c), using $2h_p\log\eps_p=\sqrt p\,L(1,\eta_p)$.
\end{proof}

\begin{lemma}[The arithmetic at $229$]\label[lemma]{lem:229}
One has $\eps_{229}=(15+\sqrt{229})/2$, $h_{229}=3$ and $\varrho_{229}(1/4)=115$.
\end{lemma}
\begin{proof}
The indicated unit has norm $-1$ and its square has trace $227$. A smaller unit $u>1$ would satisfy $0<|u-u^\sigma|\le u+1/u<\sqrt{229}$, impossible for a nonrational algebraic integer of $K$. Minkowski's bound gives an integral ideal of norm at most $\sqrt{229}/2<8$ in every class. The primes $2,7$ are inert and $3,5$ split. The norm-four ideal $(2)$ is principal. Since $(13+\sqrt{229})/2$ has norm $-15$, the two classes over $5$ coincide as a pair with the two over $3$. Thus there are at most three classes. If an element of absolute norm $3$ existed, multiplication by a power of $\eps_{229}$ could place both real absolute values below or equal to $\sqrt{3\eps_{229}}$. The difference of the conjugates would have absolute value at most $2\sqrt{3\eps_{229}}<\sqrt{229}$, again impossible. Hence $h_{229}>1$, and it is odd.

The two nontrivial class characters therefore give one conductor-$229$ newform. Its $228$ twists give $114$ distinct newforms. One has conductor $229$ and contributes twice, while $113$ have conductor $229^2$ and contribute once. This gives $2+113=115$ dimensions at $1/4$. For each $k\ge1$ the three induced orbits contribute $345$ dimensions. Every other orbit contributes at least $228$ at its own eigenvalue.
\end{proof}

\subsection*{The threshold orbit at level 163}
Table~1 and the remarks following Theorem~1.2 in \cite{BLS20} give an
even irreducible tetrahedral Artin representation of conductor $163$.
The tetrahedral case is unconditional by the Langlands--Tunnell theorem.
Its weight-zero cuspidal newform has eigenvalue $1/4$ since complex
conjugation is scalar and the two archimedean exponents are zero.
The determinant is nontrivial on inertia at $163$. Indeed conductor
exponent one forces tame ramification with a one-dimensional fixed
subspace, and the other inertia character is nontrivial. Thus the
nebentypus is nontrivial modulo $163$. Its orbit cannot contain a form
of conductor one, whose nontrivial twists have exponent two. Since
$163\equiv3\pmod4$ the third row of the orbit table gives dimension $164$.
Only this existence statement is used before applying the trace bound.

\section{The cuspidal trace at prime level}\label{sec:trace}

We derive the trace from the width-one cusp expansions and give a separate
check by summing the character formula at level $p^2$. Work projectively.
Reduction modulo $p$ is onto and $-I\notin\Gamma(p)$, so the index, area
and cusp count are
\[
 d_p=p(p^2-1)/2,\qquad V_p=\pi d_p/3,\qquad \kappa=d_p/p.
\]
Indeed, normality gives width $p$ at every cusp. A lift $I+pA$ of any
element has trace $2-p^2\det A$, which excludes elliptic elements even
at $p=3$.

Write $\cA_T$ for the transforms $h(r)=\int_{\mathbb R}g(u)e^{iru}\,du$
of real, even, continuous functions supported on $[-T,T]$ for which
$h(r)\ll(1+|r|)^{-4}$ on $|\Im r|\le1$. Thus $g$ is $C^2$ by inversion.
For primitive hyperbolic conjugacy classes $\gamma$ on $X(p)$, counted
with orientation, set
\[
 H_p(g)=\sum_\gamma\sum_{a\ge1}
 \frac{\ell(\gamma)g(a\ell(\gamma))}{2\sinh(a\ell(\gamma)/2)},\qquad
 D(g)=-\gamma_E g(0)+\int_0^\infty\frac{g(0)-g(2u)}{e^u-1}\,du ,
\]
where $\ell(\gamma)$ is translation length and $\gamma_E$ is Euler's
constant. Put $L=\log p$.

\begin{proposition}[Trace identity]\label[proposition]{prop:cusptrace}
For $h\in\cA_T$ the cuspidal trace, including both reflection parities, is
\begin{equation}\label{eq:cusptrace}
\begin{aligned}
 \cT(h)=\sum_j h(r_j)
 &=-\frac{V_p}{2\pi}\int_0^\infty\frac{g'(u)}{\sinh(u/2)}\,du
    -h(i/2)+H_p(g)\\
 &\quad+\frac{(p+1)(p-3)}8h(0)
    +\big(\kappa\log(2\pi)-(2\kappa-1)L\big)g(0)-2\kappa D(g)\\
 &\quad+2\kappa\sum_{\substack{n=q^a\\ n\equiv\pm1\bmod p}}
      \frac{\log q}{n}g(2\log n)
      +2L\sum_{a\ge1}p^{-a}g(2aL).
\end{aligned}
\end{equation}
The first arithmetic sum runs over primes $q$ and positive exponents $a$.
The sums over prime powers and geodesics are finite.
\end{proposition}

\begin{proof}
Let $S(s)$ be the scattering matrix for cusps scaled to width one,
$\Phi=\det S$, and $\psi=\Gamma'/\Gamma$. In the cofinite Selberg trace
formula \cite[Theorem~10.2, (10.37)]{IwaTrace} the trace on the entire discrete
spectrum is the sum of the identity term, $H_p(g)$ and the combined
parabolic and scattering contribution
\begin{equation}\label{eq:parsc}
\begin{aligned}
 &\frac{h(0)}4\operatorname{tr}(I-S(1/2))-\kappa g(0)\log 2\\
 &\qquad+\frac1{4\pi}\int_{\mathbb R} h(r)
 \left(\frac{\Phi'}{\Phi}(\tfrac12+ir)-2\kappa\Re\psi(1+ir)\right)dr .
\end{aligned}
\end{equation}
The identity term is $V_p/(4\pi)$ times the integral of
$h(r)r\tanh(\pi r)$ over $\mathbb R$. Fourier inversion and
$\int_0^\infty\sin(ru)/\sinh(u/2)\,du=\pi\tanh(\pi r)$ give the
first integral in \eqref{eq:cusptrace}. Expanding $1/\sinh(u/2)$ gives
the sine integral by partial fractions. The decay of $h$ justifies
interchanging integrals using $|\sin(ru)|\le\min(1,|ru|)$.

\smallskip\noindent\emph{Cusp expansions.}
Index cusps by nonzero vectors in $\F_p^2$ modulo sign. A primitive
integral column represents a cusp by reduction. Two columns with the same
reduction admit completions in $\mathrm{SL}_2(\Z)$ congruent modulo $p$,
by adjusting one second column by a multiple of the first. This also
proves transitivity on the columns lifting any given vector.
Choose such a completion $M_u$ for each cusp $u$ and set
$\sigma_u=M_u\operatorname{diag}(\sqrt p,1/\sqrt p)$.
The Eisenstein series at $v$, formed from
$\big(\Im(\sigma_v^{-1}\gamma z)\big)^s$ over left cosets of the cusp stabilizer,
has expansion at $\sigma_u z$ with constant term
$\delta_{uv}y^s+S_{uv}(s)y^{1-s}$. For $\Re s>1$ and $z=x+iy$, the columns $M_u^{-1}\gamma^{-1}M_v(1,0)^t$ give
\[
 \sum_{\substack{(a,c)\in\Z^2,\ \gcd(a,c)=1\\
                   (a,c)^t\equiv M_u^{-1}v\bmod p}}
          y^s |a-pcz|^{-2s}.
\]
Fix a single sign for $v$ and allow both signs of $c$. This counts each column once. The terms with $c=0$ give $\delta_{uv}y^s$.

Remove primitivity by M\"obius inversion, writing $(a,c)=b(A,C)$ with
$p\nmid b$. For fixed $C\ne0$ the variable $A$ fills one class modulo $p$.
Averaging over $0\le x\le1$ integrates over $|C|$ periods. Substitution
in the resulting integral gives, for $\delta=\det(u,v)$,
\[
 S_{uv}(s)=
 \underbrace{p^{-2s}\frac{\sqrt\pi\,\Gamma(s-1/2)}{\Gamma(s)}}_{c(s)}
 \sum_{\substack{b\ge1\\p\nmid b}}\frac{\mu(b)}{b^{2s}}
 \sum_{\substack{C\in\Z\setminus\{0\}\\ bC\equiv\delta\bmod p}}|C|^{1-2s}.
\]
This formula is independent of the chosen signs.

\smallskip\noindent\emph{Character decomposition.}
On the subspace $f(\alpha u)=\chi(\alpha)f(u)$ for an even character
$\chi\bmod p$, choose coordinates on the $p+1$ lines with representatives
$u_j$. The matrix $S$ maps this subspace to the one for $\bar\chi$.
For nonprincipal $\chi$, summing the preceding formula over
$\alpha\in\F_p^\times/\{\pm1\}$ with weight $\chi(\alpha)$ gives the block
\[
 c(s)\frac{L(2s-1,\chi)}{L(2s,\chi)}
       \big(\bar\chi(\det(u_j,u_k))\big)_{j,k},
 \qquad \chi(0)=0 .
\]
For distinct lines each pair $C,-C$ prime to $p$ gives one residue
$\alpha$ up to sign. For equal lines the character sum vanishes.
The constant matrix has orthogonal rows of squared norm $p$, since
the ratios of two distinct determinant forms on the other lines run
through $\F_p^\times$ once.

For the principal character put
\[
 Z=\frac{\zeta(2s-1)}{\zeta(2s)},\qquad
 A=Z\frac{1-p^{1-2s}}{1-p^{-2s}},\qquad
 B=\frac{p^{2-2s}-1}{1-p^{-2s}} .
\]
After division by $c(s)$ the off-diagonal entries are $A$, and the
diagonal entries are $p(Z-A)$ from $p\mid C$. The eigenvalues are thus
$c(s)pZ$ on constants and $c(s)ZB$ on their $p$-dimensional complement.
The only pole in $\Re s>1/2$ is at $1$, simple with rank-one residue
since $B(1)=0$. The residual spectrum therefore consists precisely of
the constant function \cite[Theorem~11.3]{IwaTrace}. It contributes
$h(i/2)$ to the discrete trace. At $1/2$ the two principal eigenvalues
are both $-1$ by the opposite residues of completed zeta at zero and one.
The nonprincipal blocks are regular by the functional equation and
nonvanishing at one, and have zero diagonal. Thus
$\operatorname{tr}S(1/2)=-(p+1)$.

\smallskip\noindent\emph{Logarithmic derivative.}
Hereafter use primitive characters $\chi^*$ inducing the even characters
modulo $p$, with conductor $q_\chi$ equal to $1$ or $p$. Write
$\Lambda_\chi(z)=(q_\chi/\pi)^{z/2}\Gamma(z/2)L(z,\chi^*)$.
Taking determinants of the blocks, up to a nonzero constant independent
of $s$, gives
\[
 \Phi(s)=\mathrm{const}\cdot p^{-2\kappa s}B(s)^p
    \prod_{\chi}\left(\frac{\Lambda_\chi(2s-1)}
                            {\Lambda_\chi(2s)}\right)^{p+1}.
\]
On $s=1/2+ir$ the functional equation and the geometric series for
$B'/B$ give
\[
 \frac{\Phi'}{\Phi}(s)=-2\kappa L
 -2pL\left(1+2\sum_{a\ge1}p^{-a}\cos(2aLr)\right)
 -4(p+1)\sum_\chi\Re\frac{\Lambda_\chi'}{\Lambda_\chi}(1+2ir).
\]
At zero use the continuous limit of the real part along the line.
For the finite $L$-functions one has
\begin{equation}\label{eq:polecheck}
 \int_{\mathbb R} h(r)\Re\frac{L'}L(1+2ir,\chi^*)\,dr
 =-2\pi\sum_{n=q^a}\frac{\Re\chi^*(n)\log q}{n}g(2\log n)
       +{\bf1}_{q_\chi=1}\frac{\pi}{2}h(0).
\end{equation}
Indeed, replace $1$ by $1+\eta$ for $\eta>0$ and use the absolutely
convergent series. Its transform is a finite sum. As $\eta\downarrow0$
the zeta pole contributes $-\eta/(\eta^2+4r^2)$ on the shifted line,
of limiting mass $-\pi/2$. Removing it gives the plus sign in
\eqref{eq:polecheck}. To justify the limit, after pole removal the
integrand without $h$ converges locally uniformly. Its absolute integral
on $[j,j+1]$ is $O_p(\log(2+|j|))$ uniformly for $0<\eta\le1/2$.
Indeed the real part of the logarithmic derivative of the completed function
after pole removal is, up to a constant, a sum over nontrivial zeros
$\beta+i\tau$ of
\[
 \frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\tau)^2}
 \quad(\sigma=1+\eta,\ t=2r)
\]
by Hadamard factorization. Each kernel has bounded integral. For zeros
within distance one in height of $[2j,2j+2]$ their count, and for the
others the sum of their inverse squared distances, are bounded by a
constant times the kernel sum at $2+i(2j+1)$. This is
$O_p(\log(2+|j|))$ by Stirling's formula and absolute convergence at
$2$. The gamma terms obey the same estimate. Decay of $h$ now controls
the tails.

By orthogonality on units, \eqref{eq:polecheck} yields the first
prime-power term in \eqref{eq:cusptrace}. At $p^a$ only the primitive
trivial character contributes, giving $2(p+1)Lp^{-a}$ before the
$-2pLp^{-a}$ from $B$. The pole changes the coefficient of $h(0)$
from $(p+1)^2/8$ to $(p+1)^2/8-(p+1)/2$. The coefficient of $-Lg(0)$
is $\kappa+p+(p+1)(p-3)/2=2\kappa-1$. Finally
\[
 \psi(\tfrac12+ir)+\psi(1+ir)=2\psi(1+2ir)-2\log2,\qquad
 \frac1{2\pi}\int_{\mathbb R} h(r)\Re\psi(1+2ir)\,dr=D(g).
\]
The latter follows from the digamma integral by integrating
$(1-\cos(2ru))/(e^u-1)$ against $h(r)/(2\pi)$. The remaining coefficients of
$g(0)$ are $\kappa\log\pi$ from completion, $2\kappa\log2$
from duplication and $-\kappa\log2$ from \eqref{eq:parsc}, as required.
\end{proof}

\subsection*{Independent check at level \texorpdfstring{$p^2$}{p squared}}
Sum \cite[Theorem~2.1, (2.25)]{BLS20} for $N=p^2$, $n=1$, over the
even characters modulo $p$ inflated to $p^2$. This gives the discrete
trace on $X(p)$ by \cite[proof of Lemma~4.1]{BLS20}. The constant occurs
once \cite[after (3.23)]{BLS20}. All these characters are pure in the
terminology of that paper. Their local factors from (2.17)--(2.20) are
\[
 \begin{array}{c|ccc}
  \operatorname{cond}(\chi)&\Psi_1&\Psi_2&\Psi_3\\ \hline
  1&p+1&4&2p+1\\
  p&p+1&2&2p+2\\ \hline
  \text{sum over characters}&\kappa&p+1&2\kappa-1
 \end{array}
\]
so the $h(0)$ coefficient is $(\kappa-p-1)/4$. For $p\nmid n'$,
the factor $\Phi_+(p^2,n')$ of (2.23) is $p+1$ if $n'\equiv\pm1\bmod p$
and $2$ otherwise. Orthogonality removes the latter case. For powers of
$p$ the conductor restriction retains only the principal character and
the local product is empty. This recovers both arithmetic terms and
the same gamma and logarithmic contributions. In particular at $229$ the
coefficients of $h(0)$ and $g(0)\log p$ are $12995/2$ and $-52439$.

\section{Geodesic weights and their certification}\label{sec:weights}

For a discriminant $D>0$ that is not a square, let $h^+(D)$ count
proper classes of primitive integral binary quadratic forms of
discriminant $D$. This is the narrow class number of the order of
discriminant $D$. Let $\eps_D^+=(x+y\sqrt D)/2$ be its least unit
greater than one of norm one, with $x^2-Dy^2=4$ and $x,y>0$.
Write $\chi_D$ for the Kronecker character.

\begin{proposition}[The hyperbolic term]\label[proposition]{prop:weights}
Put $\ell_t=2\operatorname{arcosh}(t/2)$. Then
\begin{equation}\label{eq:hyper}
 H_p(g)=d_p\sum_{s=\pm1}\sum_{k\ge1}
 \frac{\ell_t\,g(\ell_t)}{\sqrt{t^2-4}}\,c_t,\qquad t=kp^2+2s .
\end{equation}
Write $D_t=(t^2-4)/p^2=k(kp^2+4s)=d f_0^2$ with $d$ fundamental.
If $e^{\ell_t/2}=(\eps_d^+)^J$, then
\begin{equation}\label{eq:weight}
 c_t=\frac{h^+(d)}{J}\prod_{q^a\parallel f_0}
 \left(1+(q-\chi_d(q))\frac{q^a-1}{q-1}\right).
\end{equation}
\end{proposition}

\begin{proof}
For each hyperbolic element take the lift of positive trace. The trace
congruence proved in \cref{sec:trace} gives the two progressions in
\eqref{eq:hyper}, which are disjoint. Consider a modular conjugacy class
represented by $P^j$ in the projective principal subgroup, with $P$
primitive in $\PSL_2(\Z)$. The centralizer is generated by $P$, since
its elements act as translations along the oriented axis. If the image of
$P$ modulo the projective principal subgroup has order $a$, then $a\mid j$.
The orbit of the class splits into $d_p/a$ subgroup classes by the
centralizer index. The primitive length in the subgroup is $a\ell_t/j$.
Together these classes therefore contribute $d_p/j$ times
$\ell_tg(\ell_t)/\sqrt{t^2-4}$. It remains to sum $1/j$ over modular classes.

The form $Q_M(v)=\det(v,Mv)$ attached to a matrix $M$ of trace $t$
has discriminant $t^2-4$. Writing $Q_M=u[A,B,C]$ with content $u>0$
and primitive part of discriminant $D$, the inverse map is
\[
 M=\begin{pmatrix}(t-uB)/2&-uC\\uA&(t+uB)/2\end{pmatrix},
 \qquad t^2-Du^2=4.
\]
Parity makes the entries integral. Conjugacy is proper equivalence by
the determinant formula. Reduction is scalar modulo $p$ exactly when
$p\mid u$, since $p$ is odd. Thus $u=pv$ and $D=D_t/v^2=d f^2$
with $f=f_0/v$, for each $v\mid f_0$. The latter equivalence uses the
unique fundamental discriminant of the quadratic field.
The positive translations preserving $[A,B,C]$ come from the displayed
matrices for positive solutions of the norm equation, generated by
$\eps_D^+$ \cite[\S1]{Sar82}. Indeed commuting with $M$ forces the
traceless part to be proportional to that of $M$, and primitivity forces
the corresponding coefficient $u$ to be integral. Consequently
$j=\ell_t/(2\log\eps_D^+)$ and
\[
 c_t=\frac{2}{\ell_t}\sum_{f\mid f_0}h^+(df^2)\log\eps_{df^2}^+ .
\]
In particular there is no further identification of a form with its
negative unless the two are already properly equivalent.

For completeness, passage to the order of conductor $f$ gives
\[
 h^+(df^2)\log\eps_{df^2}^+
  =h^+(d)\log\eps_d^+\,f\prod_{q\mid f}(1-\chi_d(q)/q).
\]
Indeed extension of invertible ideals to the maximal order identifies
ideals prime to $f$ in the two orders. In the kernel on narrow classes
one passes from totally positive generators prime to $f$ to their
residues in $(\mathcal O_K/f\mathcal O_K)^\times$ modulo
$(\Z/f\Z)^\times$ and the image of totally positive units, where
$K=\Q(\sqrt d)$. Every invertible residue has a totally positive
representative by adding a sufficiently large multiple of $f$.
The quotient by rational residues has size
$f\prod_{q\mid f}(1-\chi_d(q)/q)$ by counting units at each split,
inert or ramified prime. The image of the units has size
$\log\eps_{df^2}^+/\log\eps_d^+$ since its kernel is precisely the
totally positive units of the order. This proves the identity.
Summing the multiplicative factor over divisors of $f_0$ and using
$\ell_t=2J\log\eps_d^+$ gives \eqref{eq:weight}.
\end{proof}

\subsection*{Check of the orientation and the local factor at the level}
The same character sum used in \cref{sec:trace} checks the geodesic
weights, including the case $p\mid f_0$. In
\cite[Theorem~2.1, (2.28), (2.34), (2.41)]{BLS20}, take $N=p^2$, $n=1$,
write $t^2-4=d b^2$ with $d$ fundamental, and set $a=\operatorname{ord}_p b$,
\[
 U_q(j)=1+(q-\chi_d(q))\frac{q^j-1}{q-1}.
\]
For $a=0$ the level factor vanishes unless $X^2-tX+1$ has two distinct
roots modulo $p$. In that case neither root is $\pm1$, so the sum over
even characters vanishes. For $a\ge1$ we have $t\equiv\pm2\bmod p^2$.
Every even character gives the same factor at $p$, namely
\[
 p(p+1)\left(p^{a-1}+(1-\chi_d(p))\frac{p^{a-1}-1}{p-1}\right)
   =p(p+1)U_p(a-1).
\]
The sum over characters is $d_p U_p(a-1)$, and the factor at each
$q\ne p$ is $U_q(\operatorname{ord}_q b)$. Combining $t$ and $-t$
for $t>2$ therefore gives the coefficient of $g(\ell_t)$ as
\[
 \frac{2d_p h^+(d)\log\eps_d^+}{\sqrt{t^2-4}}
       \prod_{q^j\parallel b/p} U_q(j)
   =\frac{d_p\,\ell_t c_t}{\sqrt{t^2-4}},
\]
since $b/p=f_0$ and $\ell_t=2J\log\eps_d^+$. In particular neither
orientation requires an additional factor of two.

\subsection*{Units and the class sum}
For each $D_t$ we factor $k$ and $kp^2+4s$ and remove square factors to recover $d$ and $f_0$. To find the trace $x$ of $\eps_d^+$ we test $x^2=4+dy^2$ for successive positive integers $y$ with $dy^2\le t-2$. If no solution occurs we set $x=t$. Indeed, if $J\ge2$, then $t\ge x^2-2$. The trace $t$ itself is a solution with $y=pf_0$. Starting with $P_0=2$ and $P_1=x$, the recurrence $P_{j+1}=xP_j-P_{j-1}$ reaches $t$ at $j=J$. Thus $R=\log\eps_d^+=\operatorname{arcosh}(x/2)$.

The real quadratic class number formula gives $h^+(d)R=\sqrt d\,L(1,\chi_d)$. In the ordinary class number formula the factor two is accounted for by squaring a unit of negative norm when one exists, or doubling the class number otherwise. Write $\Theta_d(v)=\sum_{n\ge1}\chi_d(n)e^{-\pi n^2v/d}$. Poisson summation and the quadratic Gauss sum yield $\Theta_d(v)=v^{-1/2}\Theta_d(1/v)$. Taking the Mellin transform, initially for $\Re s>1$ and then by continuation to $s=1$, gives
\[
 h^+(d)R=\sqrt d\,L(1,\chi_d)
 =\int_1^\infty \Theta_d(v)(v^{-1/2}+v^{-1})\,dv
 =\sum_{n\ge1}\chi_d(n)P(n/\sqrt d),
\]
where $P(u)=\operatorname{erfc}(\sqrt\pi u)/u+E_1(\pi u^2)$ and $E_1(z)=\int_z^\infty e^{-v}\,dv/v$. The integral on $[1,\infty)$ converges absolutely term by term.

\subsection*{Integer evaluation and a uniform error bound}
Every discriminant used satisfies $5\le d<(8\cdot10^6)^2$. The verifier computes an integer $A_d$ with
\begin{equation}\label{eq:budget}
 |2^{-34}A_d-h^+(d)R|<6\cdot10^{-8}\sqrt d .
\end{equation}
It obtains $\chi_d$ by Euler's criterion at odd primes, the Kronecker rule at $2$ and complete multiplicativity. We give the details of the approximation.

Put $B=9/4$ and $N=\lfloor B\sqrt d\rfloor$. For $u>0$ one has
\[
 0<P(u)\le \min\{2/u,\,2e^{-\pi u^2}/(\pi u^2)\}.
\]
The first bound uses $E_1(z)\le z^{-1/2}\Gamma(1/2)$. The second follows from the integral definitions. One summand and the integral of the decreasing majorant bound the tail divided by $\sqrt d$ by
\[
 e^{-\pi B^2}\left(\frac{2}{\pi B^2\sqrt5}+\frac{1}{\pi^2 B^3}\right)<8.1\cdot10^{-9}.
\]
Write $U=e^{-\pi u^2}$ and $V=\operatorname{erfc}(\sqrt\pi u)/u$. Differentiation gives $uP'=-V-4U$ and $u^2P''=2V+6U+8\pi u^2U$. Maximizing $uU$ and $u^3U$ gives $|u^2P'|\le2$ and $|u^3P''|\le6$.

For $1\le n\le N$ put $u=n/\sqrt d$, $c=\lfloor2^{62}/\sqrt d\rfloor$ and choose $e$ with $2^e\le nc/2^{62}<2^{e+1}$. All these operations use integers. Round $nc/2^{62}$ down to a multiple $z$ of $2^{e-32}$. Then
\[
 0\le u-z\le u(8\cdot10^6/2^{62}+2^{-32})<u\,2^{-31}.
\]
Thus replacing $P(u)$ by $P(z)$ costs at most $3\cdot 2^{-31}/u$.

On each interval $[2^e,2^{e+1}]$, $-23\le e\le1$, use a uniform mesh of width $2^{e-15}$, stopping at $B$ in the last interval. The first mesh point lies below $(1-2^{-31})/(8\cdot10^6)$, and $u=B$ is impossible for nonsquare $d$. Evaluate at $z$ by linear interpolation. The mesh cell has width at most $u2^{-15}$ and left endpoint at least $u(1-2^{-14})$. The interpolation error is at most
\[
 \frac{6(u2^{-15})^2}{8u^3(1-2^{-14})^3}<\frac{2^{-30}}{u}.
\]
Arb at $112$ bits certifies the nearest integer to $2^{34}P$ at each node. The interpolation fraction has denominator $2^{17}$. Rounding the interpolated value to an integer costs, together with the node roundings, at most $2^{-34}$ in unscaled units. We sum these rounded integers with signs $\chi_d(n)$ to obtain $A_d$. The verifier checks that adjacent node integers differ by less than $2^{45}$, so multiplication by the fractional numerator fits in signed $64$ bits.

With $H=1+\log(18\cdot10^6)$ the total error divided by $\sqrt d$ is at most
\[
 (3\cdot2^{-31}+2^{-30})H+B\,2^{-34}+8.1\cdot10^{-9}<6\cdot10^{-8}.
\]
The absolute sum of the integer terms is at most $2^{34}(2H+6\cdot10^{-8})\,8\cdot10^6<2^{63}$. This proves \eqref{eq:budget} and bounds every partial sum.

\subsection*{Recovering the rational weights}
Using $160$-bit real balls for $R$ and $\sqrt d$, the verifier recovers the unique integer $h$ in the interval given by \eqref{eq:budget} after division by $R$. In every case
\[
 \frac{|2^{-34}A_d-hR|+6\cdot10^{-8}\sqrt d}{R}<0.025<\tfrac12.
\]
Hence $h=h^+(d)$. We sum the local factors over the divisors of $f_0$ directly and reduce the resulting rational number. The $385\,795$ distinct fields give $388\,618$ weight records, including $68\,000$ at level $229$.

\subsection*{A check by direct reduction}
As a separate check at level $229$ we took both signs for
$1\le k\le229$ and $k\in\{9648,33777,34000\}$. We enumerated reduced
forms $[a,b,-c]$ of discriminant $D_t$ with $a,b,c>0$ and
$a+c<\sqrt{D_t}$, retaining all contents. We followed the proper cycles by
substitutions with rows $(0,-1)$ and $(1,n)$, choosing $n$ so the
middle coefficient stays in the reduced range. The product around
each cycle supplies its primitive trace in absolute value. The trace
recurrence then gives the exponent $j$ for trace $t$. Across the $464$
records this calculation visited $32\,849\,341$ positive-leading reduced
forms in $3\,895\,033$ proper cycles. In every case the sum of $1/j$
agreed with \eqref{eq:weight}. This sample provides a check independent
of the class number evaluation. Only the preceding full calculation is
needed for the proof.

\section{Positive tests and spectral bounds}\label{sec:tests}

For $T>0$ and $i\ge1$ put
\[
b_i(s)=\frac{(2i+1)!}{(i!)^2}\,s^i(1-s)^i,\qquad B_i(r)=\int_0^1b_i(s)\cos\bigl(Tr(s-\tfrac12)\bigr)\,ds.
\]
For rational numbers $a_1,\dots,a_m$ put $F=\sum_ia_iB_i$. Then $F$ is real on the real axis, $F(0)=\sum_ia_i$, and $F^2\in\cA_T$. If $a_1=0$ we also have $r^2F^2\in\cA_T$. Indeed, integration by parts twice gives $F(r)=O_T((1+|r|)^{-2})$ on the strip for fixed coefficients, since the density vanishes at both endpoints. If its first derivatives vanish there as well, one more integration gives cubic decay. The compactly supported transforms are specified below. We write $\cT(h)=\sum_{j\ge1}h(r_j)$ for the cuspidal trace. For $p\equiv1\pmod 4$ let $t_k$ and $\varrho=h_p\frac{p+1}2$ be as in \cref{thm:mult}. For $p\equiv3\pmod 4$ set $\varrho=0$ and take the sums over $k$ below to be empty.

\begin{proposition}\label[proposition]{prop:criteria}
Let $p\ge3$ be a prime, let $E_{1/4}$ denote the threshold eigenspace and let $W\subseteq E_{1/4}$ be a sum of complete twist orbits including their oldform copies. Assume $\dim W=w$ and that $W$ contains all self-twist orbits at $1/4$. Fix $k_0\ge0$ integral.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Threshold.} Suppose that $F(0)=1$, that $F(i\theta)\ge1$ for $0\le\theta\le\frac12$, and that
\[
\cT(F^2)-\varrho\sum_{k=1}^{k_0}F(t_k)^2<w+p-1 .
\]
Then $E_{1/4}=W$, and $X(p)$ has no cuspidal eigenvalue below $\frac14$.
\item \emph{Exclusion.} Suppose that the conclusion of \textup{(i)} holds, and that $I\subset(0,\infty)$ is a compact interval with
\[
\cT(F^2)-w\,F(0)^2-\varrho\sum_{k=1}^{k_0}F(t_k)^2<(p-1)\,\min_{r\in I}F(r)^2 .
\]
Then $I$ contains no cuspidal parameter if $p\equiv3\pmod4$. If $p\equiv1\pmod4$, each cuspidal parameter in $I$ equals some $t_k$ and has multiplicity $\varrho$.
\item \emph{Upper bound.} Suppose that the conclusion of \textup{(i)} holds, that $a_1=0$ and that $\cT(F^2)>w\,F(0)^2$. Then
\[
r_+(p)^2\le\frac{\cT(r^2F^2)}{\cT(F^2)-w\,F(0)^2}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) An exceptional cuspidal eigenvalue has $r_j=i\theta_j$ with $0<\theta_j<1/2$, so $F(r_j)^2\ge1$. All other $r_j$ are real, and $F(r_j)^2\ge0$. Each subtracted eigenvalue $\frac14+t_k^2$ has multiplicity at least $\varrho$. Hence the left side is at least $\dim E_{1/4}$ plus the number of exceptional eigenvalues, counted with multiplicity. If $E_{1/4}\ne W$, then $\dim E_{1/4}\ge w+p-1$ by \cref{thm:mult}(a), since $W$ already contains every self-twist orbit there. An exceptional eigenvalue has multiplicity at least $p-1$ by \cref{thm:mult}(b). Both are excluded. (ii) The left side is the sum of $F(r_j)^2$ over the eigenvalues above $\frac14$, the numbers $\frac14+t_k^2$ with $k\le k_0$ being counted with their multiplicities diminished by $\varrho$. If $\frac14+r^2$ with $r\in I$ is an eigenvalue and $m_p(\frac14+r^2)\ne\varrho_p(\frac14+r^2)$, this sum is at least $(p-1)F(r)^2$ by \cref{thm:mult}(b). (iii) $\cT(r^2F^2)=\sum_{r_j>0}r_j^2F(r_j)^2\ge r_+(p)^2\sum_{r_j>0}F(r_j)^2$.
\end{proof}

For $p\equiv1\pmod 4$ there is a fourth inequality. Let $g_+(p)$ be the smallest $r>0$ with $m_p(\frac14+r^2)>\varrho_p(\frac14+r^2)$, the parameter of the first eigenvalue which is not accounted for by the forms induced from $\Q(\sqrt p)$. If no such mode exists, put $g_+(p)=+\infty$. Under the hypotheses of \textup{(iii)},
\begin{equation}\label{eq:residual}
g_+(p)^2\le\frac{\cT(r^2F^2)-\varrho\sum_{k=1}^{k_0}t_k^2F(t_k)^2}{\cT(F^2)-w\,F(0)^2-\varrho\sum_{k=1}^{k_0}F(t_k)^2},
\end{equation}
provided that the denominator is positive and the right side is less than $t_{k_0+1}^2$. Indeed, any induced mass left after the subtractions is at $r\ge t_{k_0+1}$, so a smaller quotient requires a residual mode at or below its square root. If \textup{(ii)} excludes such eigenvalues on $(0,t_1]$, then $r_+(p)=t_1$ and $m_p(\lambda_+(p))=\varrho$.

Write $\mathcal B_p$ for the left side of \cref{prop:criteria}(i) for the threshold test in the census table.

\subsection*{Verifying the tests}
The coefficients in the archive are rational. Floating-point minimization suggested the tests. Only the inequalities for the stored coefficients enter the proof. Write $q(s)=\sum_i a_i b_i(s)$, $A=\sum_i|a_i|$ and
\[
 \mu_k=\int_0^1(2s-1)^{2k}q(s)\,ds
       =\sum_{i=1}^m a_i\prod_{\ell=1}^k\frac{2\ell-1}{2\ell+2i+1}.
\]
The product follows from the beta integral. For every threshold test $\mu_0=1$ and the first $32$ further moments are nonnegative by exact rational arithmetic. With $y=T\theta/2$ and $Y=T/4$, the remaining terms in the series for $F(i\theta)$ give
\[
 F(i\theta)\ge1+y^2
 \left(\frac{\mu_1}{2}-\frac{AY^{64}}{66!\left(1-Y^2/(67\cdot68)\right)}\right)
 \qquad (0\le y\le Y).
\]
Indeed $|\mu_k|\le A$ and the ratios in the scalar tail starting at $k=33$ are at most $Y^2/(67\cdot68)<1$. The parenthesis exceeds $0.023$ in each row. This covers the entire possible complementary series.

For real $y=Tr/2$ let $H(y)=F(2y/T)$. On an interval of midpoint $y_0$ and half-length $\delta$ we use
\[
 |H(y)|\ge |H(y_0)|-\delta |H'(y_0)|-\frac{\delta^2}{2\sqrt5}\|q\|_2.
\]
This follows by Cauchy--Schwarz since $\int_0^1(2s-1)^4ds=1/5$. The first $200$ even Taylor terms suffice. For derivative order $j=0,1$ the tail is at most
\[
 \frac{A|y|^{400-j}}{(400-j)!}
 \left(1-\frac{|y|^2}{(401-j)(402-j)}\right)^{-1}.
\]
The checker verifies that the ratio is below one. The exclusion intervals cover $(0,r_-]$ with no gaps. One can take compact subintervals within this range. At the left endpoint zero the residual sum already omits the entire threshold space.

\subsection*{Computing the traces}
Extend $q$ by zero. The transforms of $F^2$ and $r^2F^2$ are $G(|u|/T)/T$ and $-G''(|u|/T)/T^3$ on $|u|\le T$, respectively, where $G(x)=(q*q)(1-x)$ for $0\le x\le1$. The second expression is used only if $a_1=0$. We compute $G$ exactly by polynomial convolution and check $G(0)=\|q\|_2^2$.

In \eqref{eq:cusptrace} and \eqref{eq:hyper} the finite terms comprise the powers of $p$ and the prime powers $n\equiv\pm1\pmod p$ below $e^{T/2}$, and the traces $t=kp^2\pm2<2\cosh(T/2)$. The next omitted trace is checked to exceed the cutoff. The other terms reduce by linearity to monomial integrals. For example we evaluate $\int_0^1 x^n/(e^{bx}-1)\,dx$, $n\ge1$, by subtracting the integral over $[1,\infty)$ from $n!\zeta(n+1)/b^{n+1}$. On this tail, successive exponential terms decrease by a factor at most $e^{-b}$. Integration by parts gives each term and a geometric series bounds the remainder. The trace bounds use Arb at $320$ bits \cite{JohArb}. The rational coefficients are treated as exact inputs.

\section{A short certificate at level 229}\label{sec:229}

We give numerical details for \cref{thm:229} separately. In particular the
threshold calculation can be reproduced without the optimized coefficients
of the census.

\subsection*{One polynomial suffices at the threshold}
Take $p=229$, $T=4259/100$, $v=s(1-s)$ and
\begin{equation}\label{eq:short}
 q_*(s)=6v-20v^2+140v^3-210v^4,\qquad
 F_*(r)=\int_0^1 q_*(s)\cos\big(Tr(s-1/2)\big)\,ds.
\end{equation}
Since $0\le v\le1/4$, both $6-20v$ and $140-210v$ are positive.
Thus $q_*\ge0$. Its integral equals one, either by direct integration or
from $(a_1,a_2,a_3,a_4)=(1,-2/3,1,-1/3)$.
It follows pointwise from $\cosh u\ge1$ that $F_*(i\theta)\ge1$
for every real $\theta$.

\begin{lemma}[Trace certificate]\label[lemma]{lem:short}
At level $229$ one has
\[
 341.69765903059<\cT(F_*^2)<341.69765903060 .
\]
\end{lemma}
\begin{proof}
Here $d_p=6\,004\,380$, $\kappa=26\,220$ and
$\lfloor e^{T/2}\rfloor=1\,771\,336\,175$.
The two progressions in \eqref{eq:hyper} terminate at the same index
$k=33\,777$. The prime sums have $767\,517$ unramified terms and three
ramified terms. We display the contributions separately. Each inexact
entry differs from its actual value by less than $10^{-12}$, with all
inequalities tested on the unrounded intervals.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Term in \eqref{eq:cusptrace} & Contribution\\
\midrule
Identity & $1434.245229110368$\\
Constant eigenfunction & $-204330.860484603659$\\
Central scattering term before pole correction & $6612.5$\\
Zeta pole & $-115$\\
Logarithms times $g(0)$ & $-6939.526588682272$\\
Digamma term $-2\kappa D(g)$ & $850.845175240370$\\
Prime powers & $50.151336923881$\\
Geodesics & $202779.342991041905$\\
\midrule
Cuspidal trace & $341.697659030594$\\
\bottomrule
\end{tabular}
\end{center}

For the independent evaluation we integrate $q(s)q(s+x)$ over
$0\le s\le1-x$ by expanding the second factor in powers of $s$.
This gives $G(x)$ by exact rational arithmetic. Write
$\operatorname{sinhc}(z)=\sinh(z)/z$, with value one at zero.
For any such scaled polynomial $g(u)=G(|u|/T)/T$ the identity term and
$D(g)$ become
\begin{align*}
 I_p&=-\frac{d_p}{3T^2}\int_0^1
        \frac{G'(x)/x}{\operatorname{sinhc}(Tx/2)}\,dx,\\
 D(g)&=\big(-\gamma_E-\log(1-e^{-T/2})\big)\frac{G(0)}{T}\\
 &\qquad+\frac1T\int_0^1\frac{G(0)-G(x)}x
       \frac{e^{-Tx/4}}{\operatorname{sinhc}(Tx/4)}\,dx.
\end{align*}
The first follows by changing variables in \eqref{eq:cusptrace}. For the
second split the defining integral at $T/2$ and integrate its tail
explicitly. Division by $x$ in the polynomial factors is exact.
We enclose these integrals and $F_*(i/2)$ by rigorous adaptive complex
ball quadrature \cite{JohInt}. All integrands are entire or meromorphic
with the removable singularities at zero filled in. A segment is accepted
only with an error enclosure. A separate sieve visits every integer up
to the indicated cutoff before filtering by residue. We sum the finite
terms in powers of $1-u/T$, using $\ell_t=2\log((t+\sqrt{t^2-4})/2)$
and the weights of \cref{prop:weights}. The script
\texttt{independent229.py} performs this calculation at $320$ bits.
\end{proof}

\begin{proof}[Proof of \cref{thm:229}]
By \cref{lem:229}, the known orbit has dimension $115$ and any other
orbit at or below $1/4$ contributes at least $228$. Applying
\cref{prop:criteria}(i) with $F_*$ and $k_0=0$ proves the threshold
and exceptional-spectrum assertions, since \cref{lem:short} gives
$\cT(F_*^2)<343$.

For the lower endpoint take the vector $a^{\rm lo}$ of \cref{tab:shortvec}. Here $t_1=\pi/\operatorname{arcosh}(227/2)$,
$t_2=2t_1$ and $\varrho=345$. The two integration methods give
\begin{align*}
 336.32744509328 &<\cT(F^2)<336.32744509329,\\
 336.25828380065 &<\mathcal B_{229}
   =\cT(F^2)-345\big(F(t_1)^2+F(t_2)^2\big)<336.25828380066 .
\end{align*}
One can check the whole interval at once. For $q(s)=\sum_i c_i s^i$
the $65$ numbers $\sum_{i\le j}c_i\binom ji/\binom{64}i$,
$0\le j\le64$, are nonnegative by rational arithmetic. These are the
coefficients in the Bernstein basis of degree $64$ by the binomial
theorem, so $q\ge0$. Since $T(3/160)<\pi$, $F$ is positive and
nonincreasing on $[0,3/160]$ by its cosine integral. Direct enclosure gives
\[
 115+228 F(3/160)^2-\mathcal B_{229}>0.0142 .
\]
By \cref{prop:criteria}(ii), and $t_1>3/160$, this excludes every
positive parameter through $3/160$.

Finally use the vector $a^{\rm hi}$ of \cref{tab:shortvec} in
\eqref{eq:residual}. Here $a_1=0$. For its numerator $U$ and denominator $V$ we obtain
\[
 \begin{aligned}
 0.00008807719397029 &<U<0.00008807719397031,\\
 0.00267309577019    &<V<0.00267309577020 .
 \end{aligned}
\]
The ratio satisfies $\sqrt{U/V}<0.181520<t_1$. Thus the first
positive mode precedes the first positive induction.
The identification of its eigenspace in \cref{sec:deck} uses only the threshold and exceptional-spectrum assertions of this theorem.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Coefficients for the two endpoints at $229$. Each column is
scaled by $10^{12}$. Both tests have $T=4259/100$.}\label{tab:shortvec}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$i$ & $10^{12}a^{\rm lo}_i$ & $10^{12}a^{\rm hi}_i$\\
\midrule
1 & $2370772103099$ & $0$ \\
2 & $-23387520126323$ & $-3703113296$ \\
3 & $178732028557757$ & $21803005223$ \\
4 & $-813438890392737$ & $-118274200070$ \\
5 & $2333284531868870$ & $380625946959$ \\
6 & $-4313279205754677$ & $-775859365732$ \\
7 & $5128272295610429$ & $1000000000000$ \\
8 & $-3787287833801970$ & $-789600197916$ \\
9 & $1580481844337615$ & $348442721690$ \\
10 & $-284748022402063$ & $-65814788722$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Counting deck representations at level 229}\label{sec:deck}

Put $p=229$ throughout this section and let $G=\PSL_2(\F_p)$ act on the
cuspidal eigenspace $E(r)$ of $X(p)$ at $1/4+r^2$ by pullback under inverses.
For a representation $V$ of $G$, with character $c_V$, set
\[
 n_V(r)=\dim\operatorname{Hom}_G(V,E(r)),\qquad
 \cT_V(h)=\sum_r n_V(r)h(r),
\]
summing over distinct cuspidal parameters. An irreducible $V$ occurring once
contributes one to $n_V$ and $\dim V$ to the multiplicity on the surface.

\subsection*{Character conventions}
Write $B$ for the image of the upper triangular subgroup and $\mathcal U$
for its unipotent radical. Denote by $S$ and $U$ the images of
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$.
In an eigenvalue column of the following table, $x$ is a split eigenvalue
in $\F_p^\times$ and $y$ a nonsplit eigenvalue in the norm-one subgroup
of $\F_{p^2}^\times$. Both exclude $\pm1$. Use the characters
\[
 \chi_j(6)=e^{2\pi i j/114},\qquad
 \theta_j(z)=e^{2\pi i j/115},\qquad z^2-5z+1=0 .
\]
The generators have orders $228$ and $230$. Indeed the powers of $6$ at
$12,76,114$ are $165,134,228$ modulo $229$. The polynomial for $z$ is
irreducible, and $z^a+z^{-a}$ at $a=10,46,115$ is $34,147,227$.
The characters are trivial on $-1$, and exchanging the roots inverts
$\theta_j$ without changing the representation.

For $1\le j\le57$ let $P_j=\operatorname{Ind}_B^G\chi_j$, using the
upper left entry, and let $D_j$ denote the finite cuspidal representation
specified below. We use the following rows of the character table
\cite[Table~1]{FLP16}, combining the two quadratic constituents.
\begin{equation}\label{eq:decktable}
\begin{array}{c|rrrr}
 c_V & 1 & U^a\ (p\nmid a) & x & y\\
 \hline
 \mathbf1 & 1 & 1 & 1 & 1\\
 \mathrm{St}&229&0&1&-1\\
 P_j&230&1&\chi_j(x)+\chi_j(x)^{-1}&0\\
 D_j&228&-1&0&-\theta_j(y)-\theta_j(y)^{-1}
\end{array}
\end{equation}
Indeed the induced characters sum over fixed lines, with the trivial
inducing character giving $\mathbf1\oplus\mathrm{St}$. The two double
cosets of $B$ give inner product
$\mathbf1_{\chi=\chi'}+\mathbf1_{\chi=(\chi')^{-1}}$ for two such
inductions. In particular $P_1,\ldots,P_{56}$ are irreducible, whereas
$P_{57}$ is the sum of two inequivalent irreducibles.
The matrix $\big(\eta_p(\det(v_i,v_j))\big)_{i,j}$ on line representatives
in the quadratic model of \cref{sec:trace} commutes with $G$, has trace
zero and squares to $pI$. Its two eigenspaces thus have dimension $115$
each. Their sum has the same character value on both nonidentity
unipotent classes.

To verify the $D_j$ row, let $C$ be the norm-one torus
modulo sign, of order $115$, and write
$\nu_b(U^a)=e^{2\pi i ba/p}$. The virtual character
\[
 \operatorname{Ind}_{\mathcal U}^G(\nu_1+\nu_6)
       -\operatorname{Ind}_C^G\theta_j
\]
has the indicated values. A nontrivial unipotent has centralizer
$\mathcal U$ up to conjugacy, and its class meets $\mathcal U$ in
one square class of exponents. The first term there sums over all
nontrivial additive characters since $6$ is a nonsquare. For $y\ne1$
in $C$, the centralizer is $C$ and its class meets $C$ in $y,y^{-1}$,
as one sees by diagonalizing over $\F_{p^2}$. Inversion is realized by
Frobenius composed with multiplication by an element of norm $-1$.
Consequently the inner product of the rows for $j,k$ is
\[
 \frac{228^2+(p^2-1)}{|G|}+
 \frac{1}{2|C|}\sum_{y\in C\setminus\{1\}}
   \big(\theta_j(y)+\theta_j(y)^{-1}\big)
   \big(\theta_k(y)+\theta_k(y)^{-1}\big)
 =\mathbf1_{j=k}.
\]
Each virtual character of norm one and positive degree is irreducible.
The list is complete since
$1+229^2+56\cdot230^2+2\cdot115^2+57\cdot228^2=|G|$.

\subsection*{The quadratic pair}
Frobenius reciprocity identifies $n_{P_{57}}(r)$ with
$\dim S_{1/4+r^2}(p,\eta_p)$ because the inverse image of $B$ is
$\Gamma_0(p)$ and $\chi_{57}=\eta_p$. The induction in \cref{lem:229}
belongs to this space at $r=0$. Since $m_{229}(1/4)=115$, one quadratic
constituent occurs once and every other irreducible is absent there.
Thus $n_{P_{57}}(0)=1$. Moreover $n_{P_{57}}(r)$ is even for $0<r<t_1$.
Indeed all forms at level $p$ with nebentypus $\eta_p$ are new, and
twisting by $\eta_p$ pairs them without fixed points in this range by
\cref{lem:selftwist,lem:rm}. Combining the two constituents counts their
multiplicities additively and requires no equality between them.

\subsection*{The geodesic coefficient}
For each integer $t\ge3$ write $t^2-4=d f^2$ with $d$ fundamental and
$e^{\ell_t/2}=(\eps_d^+)^J$. With $U_q$ as in \cref{sec:weights}, put
\[
 M_t(e)=\frac{h^+(d)}J\prod_{q^a\parallel e}U_q(a)
 \quad(e\mid f),\qquad
 S_t=\begin{cases}M_t(f/p)&p\mid f,\\0&p\nmid f.\end{cases}
\]
For each row in \eqref{eq:decktable} the hyperbolic contribution is
\begin{equation}\label{eq:deckgeo}
\begin{aligned}
 H_V(g)&=\sum_{t\ge3}\frac{\ell_t\,g(\ell_t)}{\sqrt{t^2-4}}\,W_V(t),\\
 W_V(t)&=\begin{cases}
 c_V(\bar M)\, M_t(f),&p\nmid t^2-4,\\
 (\dim V)S_t+c_V(U)\big(M_t(f)-S_t\big),&p\mid t^2-4,
 \end{cases}
\end{aligned}
\end{equation}
where $\bar M$ is the projective image of any determinant-one matrix
with trace $t$ modulo $p$. Indeed the argument of \cref{prop:weights}
on the modular surface gives total mass $M_t(f)$ before the scalar
condition. The scalar classes are exactly those with content divisible
by $p$ and have mass $S_t$. Every other class with repeated eigenvalue
reduces to a nontrivial unipotent in $G$. For distinct eigenvalues the
character depends only on the eigenvalue pair up to sign. There is no
covering index in \eqref{eq:deckgeo} since the sum is over modular classes.

\subsection*{The trace on each multiplicity space}
Continue with $p=229$, $L=\log p$ and the notation of \cref{sec:deck}.
Write $D(g)$ as in \cref{sec:trace}, and put
\[
\begin{aligned}
 A_\infty(g)&=\log(2\pi)g(0)-2D(g),&
 R_p(g)&=L\sum_{a\ge1}p^{-a}g(2aL),\\
 Q_\chi(g)&=\sum_{\substack{n=q^a,\ a\ge1\\ q\ {\rm prime},\ q\ne p}}
 \frac{\log q}{n}\Re\chi(n)\,g(2\log n),&
 I(g)&=-\frac16\int_0^T\frac{g'(u)}{\sinh(u/2)}\,du .
\end{aligned}
\]
The subscript $1$ in $Q_1$ denotes the principal character.
The two elliptic integrals are
\[
 E_2(g)=\frac14\int_0^T\frac{g(u)}{\cosh(u/2)}\,du,\qquad
 E_3(g)=\frac13\int_0^T
       \frac{g(u)\cosh(u/2)}{\cosh^2(u/2)-1/4}\,du .
\]

\begin{proposition}[Trace by deck representation]\label[proposition]{prop:decktrace}
For $h\in\cA_T$ the trace counting copies of $V$ is
\begin{equation}\label{eq:decktrace}
 \cT_V(h)=(\dim V) I(g)+c_V(S)E_2(g)+c_V(SU)E_3(g)+H_V(g)+C_V(h),
\end{equation}
where the remaining contributions are
\[
\begin{array}{cl}
\toprule
 V & C_V(h)\\
\midrule
 \mathbf1 & A_\infty(g)+2Q_1(g)+2R_p(g)-h(i/2)\\
 \mathrm{St} & A_\infty(g)+2Q_1(g)-2L g(0)\\
 P_j,\quad 1\le j\le57 & \tfrac12 h(0)+2A_\infty(g)+4Q_{\chi_j}(g)-3L g(0)\\
 D_j,\quad 1\le j\le57 & -L g(0)\\
\bottomrule
\end{array}
\]
For $P_{57}$ this is the sum of the two constituent traces.
\end{proposition}

\begin{proof}
A $G$-equivariant map from $V$ to an eigenspace on $X(p)$ is a
$V^\vee$-valued eigenfunction on the modular surface, by evaluation at
$z$. Conversely its coordinates on the cover define the map. Cuspidality
is the vanishing of the constant Fourier coefficients at the lifted cusps.
All characters in the formula are real, so passing to the dual preserves
the character weights. Apply the unitary Selberg trace formula
\cite[Theorem~A.2, (A.35)--(A.41)]{MV11} with spectral test $h(r)$.
The area $\pi/3$ gives $I(g)$ by the same Fourier inversion as in
\cref{sec:trace}. Hyperbolic classes acquire the character of the
actual power, giving $H_V(g)$. In (A.40) of that reference the exponent
of the elliptic character is the summation index $m$, as in (2.90)
there. The elliptic elements have orders two
and three. The two nonidentity powers of $SU$ have equal character
because they are inverses. Their orbital integrals, with the characters
factored out, are
\[
 \frac18\int_{\mathbb R} \frac{h(r)}{\cosh(\pi r)}\,dr,\qquad
 \frac1{3\sqrt3}\int_{\mathbb R}
    h(r)\frac{\cosh(\pi r/3)}{\cosh(\pi r)}\,dr
\]
for orders two and three respectively. Here the second integral includes
both powers. The constants also follow from \cite[(2.28)]{BLS20}
at traces $0$ and $\pm1$. Fourier transformation of $1/\cosh(\pi r)$
gives $1/\cosh(u/2)$, by the beta integral. In the second integral the
two shifts $u\pm i\pi/3$ give $E_3(g)$ after averaging.

For $D_j$ the trace of $U^n$ is $p{\bf1}_{p\mid n}-1$.
Consequently the eigenvalues of $U$ are all the nontrivial $p$th
roots of unity, each once. There is no invariant direction at the
unique modular cusp, so no continuous spectrum, and every eigenfunction
in this space is cuspidal. The parabolic term
\cite[(A.41)]{MV11} reduces to
\[
 -g(0)\sum_{a=1}^{p-1}\log|1-e^{2\pi ia/p}|=-L g(0)
\]
by evaluating $(X^p-1)/(X-1)$ at one. Equivalently the paired parabolic
powers give the convergent series
$\sum_{n\ge1}(p{\bf1}_{p\mid n}-1)/n=-\log p$
by subtracting harmonic sums.

For the other rows we use scalar trace formulas. By Frobenius reciprocity
the $P_j$ multiplicity space equals the weight-zero cuspidal space on
$\Gamma_0(p)$ of character $\chi_j$ for the
action by pullback under inverses. Indeed the
preimage of the upper triangular subgroup is $\Gamma_0(p)$ and taking
its prescribed character subspace imposes precisely the scalar
transformation law. A constant term at a lifted cusp vanishes exactly
when the corresponding original cusp average over a full period vanishes.
The principal character gives $\mathbf1\oplus\mathrm{St}$, and
$\mathbf1$ alone gives level one. These identifications use both
reflection parities.

In \cite[Theorem~2.1, (2.17)--(2.25)]{BLS20} take $n=1$. For
$(N,\operatorname{cond}\chi)=(1,1),(p,1),(p,p)$ the triples
$(\Psi_1,\Psi_2,\Psi_3)$ are respectively
$(1,1,0),(2,2,2),(2,0,3)$, with the third entry at level one
denoting the empty logarithmic contribution. All characters are pure.
Thus the central coefficient is $(\Psi_1-\Psi_2)/4$. Duplication for
the digamma function gives $\Psi_1 A_\infty(g)$ after including the
$\log(\pi/2)$ term, and the level term is $-\Psi_3 Lg(0)$.
At level $p$ the factor $\Phi_+(p,n')$ equals two for every
$n'$ prime to $p$. This gives $4Q_\chi(g)$. At powers of $p$ only
the trivial character contributes, with factor one, hence $2R_p(g)$.
Level one gives $2Q_1(g)+2R_p(g)$. Removing the constant from each
trivial-character space and subtracting level one from level $p$
gives exactly the first three rows.
\end{proof}

\subsection*{Consistency with the full trace}
Weight the rows by $1,229,230,228$ respectively, except that
$P_{57}$ has weight $115$ since its two constituents each have that
dimension. The character sum is the regular character. It gives
$d_pI(g)$, zero elliptic contribution and precisely $H_p(g)$ on the
cover. The coefficients of $A_\infty(g)$, $L g(0)$ and $h(0)$ are
$26220,-52439,12995/2$ respectively. The sum of the $Q_\chi$ terms is
$2(p+1)\sum_{\chi\bmod p,\ \chi(-1)=1}Q_\chi(g)$, since each
nonquadratic pair occurs with equal real parts. Orthogonality recovers
the first prime-power term of \eqref{eq:cusptrace}. The single
$2R_p(g)-h(i/2)$ gives the remaining terms.

\subsection*{Evaluation of the elliptic integrals}
For $m=2,3$ let $b_2=1/2$, $b_3=2/3$ and $\alpha=1/(2m)$. On
$u>0$ the kernel of $E_m$ is
\[
 b_m\sum_{\ell\ge0}
 \big(e^{-(m\ell+1/2)u}-e^{-(m\ell+m-1/2)u}\big).
\]
For $g(u)=T^{-1}(u/T)^k$ on $[0,T]$, extend the monomial to infinity
and subtract the tail. The integral to infinity is
\[
 \frac{b_m k!}{(mT)^{k+1}}
 \begin{cases}
  \psi(1-\alpha)-\psi(\alpha),&k=0,\\
  \zeta(k+1,\alpha)-\zeta(k+1,1-\alpha),&k>0 ,
 \end{cases}
\]
where $\zeta(s,a)$ is the Hurwitz zeta function. The paired summands are
nonnegative, so integration of the series is justified also at $k=0$.
On $u\ge T$ use the individual exponentials in increasing order of
the exponent. All coefficients after removing $b_m$ have magnitude at
most one. Omitting exponents $j+1/2$ with $j\ge J$ costs at most
\[
 \frac{b_m}{1-e^{-T}}\int_1^\infty x^k e^{-(J+1/2)Tx}\,dx
\]
by geometric summation. The integrals are evaluated by integration
by parts. These monomial identities are used only for linear evaluation
of the elliptic functionals.

\subsection*{Reflection and the full isometry group}\label{sec:reflection}
Let $R$ denote the reflection $z\mapsto-\bar z$. The orientation-preserving
isometries of $X(229)$ form exactly $G$. Indeed, an isometry lifts to an
isometry of the universal cover normalizing the projective principal subgroup.
This normalizer permutes the parabolic fixed points, which are
$\mathbb P^1(\Q)$ since a positive power of each modular parabolic lies in
the subgroup. Applying this to $0,1,\infty$ shows that a normalizing
matrix is rational up to scalar, also for the antiholomorphic action.
Choose a primitive integral representative. Matrices in
$\mathrm{GL}_2(\Z)$ normalize the subgroup, so Smith normal form reduces
the question to $\operatorname{diag}(d,1)$ with $d\ge1$. Conjugating
$\left(\begin{smallmatrix}1&0\\p&1\end{smallmatrix}\right)$ gives
lower left entry $p/d$, which must belong to $p\Z$. Thus $d=1$.
The orientation-reversing coset is therefore $GR$.

Put $\iota=6^{57}=122$ in $\F_p$, so $\iota^2=-1$, and let
$A$ be the class of $\operatorname{diag}(\iota,-\iota)$ in $G$.
Conjugation by $R$ on $G$ is conjugation by $A$, since the two matrices
are proportional over $\F_p$. Hence $\tau=A^{-1}R$ is a central
involution and the full isometry group is $G\times\langle\tau\rangle$.

Suppose an eigenspace $E(r)$ is a single copy of $P_{56}$. Frobenius
reciprocity identifies $S_{1/4+r^2}(p,\chi_{56})$ with a line in $E(r)$.
Indeed the lower right entry of the inverse of an upper triangular
matrix in $\mathrm{SL}_2(\F_p)$ equals its upper left entry. The line
for the inverse character has the same parity, since complex conjugation
of functions interchanges the two lines and commutes with $R$.
Write $\delta\in\{1,-1\}$ for the eigenvalue of $R$ on the designated
line. By Schur's lemma $\tau$ is scalar, and its scalar is $\delta$
because $\chi_{56}(\iota)=1$. Thus the representation of the full
isometry group is determined by
\[
 R|_{E(r)}=\delta P_{56}(A),\qquad
 \dim E(r)^{R=1}=115+\delta,\quad
 \dim E(r)^{R=-1}=115-\delta,
\]
using $c_{P_{56}}(A)=2$ from \eqref{eq:decktable}.

\subsection*{A short certificate for the reflection sign}\label{sec:reflectiontrace}
Put $\chi=\chi_{56}$. On $S_{1/4+r^2}(p,\chi)$ the operator
$T_{-1}f(z)=f(-\bar z)$ has eigenvalues $\pm1$.
Denote its trace summed against $h(r)$ by $\cT_{56}^{R}(h)$.
The even and odd traces on this character space are respectively
$(\cT_{P_{56}}(h)+\cT_{56}^{R}(h))/2$ and
$(\cT_{P_{56}}(h)-\cT_{56}^{R}(h))/2$. Define
\[
 D^{(1)}(g)=-\gamma_E g(0)+\int_0^\infty
          \frac{g(0)-g(u)}{e^u-1}\,du.
\]
Specializing \cite[Theorem~2.1, (2.26)]{BLS20} at $N=p$ and $n=-1$ gives
\begin{equation}\label{eq:reflect}
\begin{aligned}
 \cT_{56}^{R}(h)
  &=H^-(g)+\tfrac12 h(0)-2D^{(1)}(g)\\
  &\qquad +(2\log\pi-2L+\log 2)g(0)+4Q_\chi(g).
\end{aligned}
\end{equation}
Indeed $\Omega_1=1$, $\Omega_2=1/2$,
$\widetilde\Psi_2=0$ and $\Phi_-(p,m)=2$ for $p\nmid m$.
The character is even and primitive, so only $\Re\chi(m)$ occurs
and there is no term at a power of $p$. The gamma factor uses
$\psi(1+ir)$, accounting for the argument $u$ in $D^{(1)}$.
The identity term vanishes and $t=0$ has square discriminant.

To specify $H^-$ take $t\ge1$ and put
\[
 \Delta=t^2+4=d f^2,\qquad \alpha=\frac{t+\sqrt\Delta}{2},
 \qquad \ell=2\log\alpha,\qquad \alpha^2=(\eps_d^+)^J .
\]
Here $d$ is fundamental. The unit $\alpha$ has norm $-1$, so the
trace recurrence for $t^2+2$ gives $J$ and $\ell=J\log\eps_d^+$.
Set
\[
 M_t^-(e)=\frac{h^+(d)}{J}\prod_{q^a\parallel e}U_q(a),
 \qquad
 S_t^-=\begin{cases}M_t^-(f/p)&p\mid f,\\0&p\nmid f.\end{cases}
\]
Let $\mathcal X_t$ be the set of distinct roots of
$X^2-tX-1$ in $\F_p$. Then
\[
 H^-(g)=\sum_{t\ge1}
 \frac{2\ell\,g(\ell)}{\sqrt\Delta}
 \left(M_t^-(f)\sum_{a\in\mathcal X_t}\chi(a)
             +pS_t^-\chi(t/2)\right).
\]
We extend $\chi$ by zero and interpret $t/2$ in $\F_p$.
This is \cite[(2.28), (2.34), (2.41)]{BLS20} with both signs
of $t$ combined, giving $2\log\eps_d^+=2\ell/J$.
Two distinct roots are $a,-1/a$, hence their character sum is
$2\Re\chi(a)$. A repeated root has square $-1$ and character value
one. In this case, if $b=\operatorname{ord}_p f$, the local factor is
\[
 2p^b+(1-\chi_d(p))\frac{2p^b-p-1}{p-1}
 =U_p(b)+pU_p(b-1)
\]
with $U_p(-1)=0$. For $b=0$ the equality uses $\chi_d(p)=0$.

\begin{lemma}[Parity at small parameters]\label[lemma]{lem:parity229}
There is no even eigenfunction in $S_{1/4+r^2}(229,\chi_{56})$
for $0\le r\le0.18152$.
\end{lemma}
\begin{proof}
Take $T=10$ and $h=B_1^2$, with density $6s(1-s)$.
Writing $y=Tr/2$, direct integration gives
\[
 B_1(r)=3\frac{\sin y-y\cos y}{y^3},\qquad
 G(x)=\frac65(1-x)^3(1+3x+x^2),\quad 0\le x\le1 .
\]
Use the continuous value at zero. The cosine integral makes $B_1$
positive and decreasing on this range since $y\le0.9076<\pi/2$.
The two traces satisfy
\[
\begin{aligned}
 1.79201639269209 &<\cT_{P_{56}}(h)<1.79201639269211,\\
 -0.69453941322430 &<\cT_{56}^{R}(h)<-0.69453941322428 .
\end{aligned}
\]
Both $2\cosh 5$ and $2\sinh 5$ lie between $148$ and $149$.
Thus only $3\le t\le148$ in \eqref{eq:deckgeo} and
$1\le t\le148$ in \eqref{eq:reflect} contribute, and $f<p$ in every
case. The program \texttt{parity229.py} computes these traces from
scratch. For the $262$ distinct fields it finds the least positive
solution of $x^2-dy^2=4$ by increasing $y$ and directly sums the
theta series of \cref{sec:weights} through $\lfloor9\sqrt d/4\rfloor$,
using the tail bound $8.1\cdot10^{-9}\sqrt d$. It encloses the
integrals by the quadrature of \cref{sec:229} at $224$ bits.
For $D^{(1)}$ the scaled integral uses $T$ in place of $T/2$
in the exponential kernel, with the same $G$ and overall $1/T$.
Prime powers through $148$ are enumerated directly.
The even trace is therefore below $0.549$, whereas a single even
parameter in the indicated interval would contribute at least
$B_1(0.18152)^2>0.846$. All other contributions to that trace
are nonnegative.
\end{proof}

\subsection*{Arithmetic verification for the two determinants}
At $T=22$ both $2\cosh(11)$ and $2\sinh(11)$ lie strictly between
$59\,874$ and $59\,875$. For $n=1,-1$ respectively, the first
positive trace is $3,1$. For each trace we factor
$\Delta=t^2-4n=d f^2$ with $d$ fundamental. The two stored rational numbers are $M_t(f),S_t$ for positive determinant and $M_t^-(f),S_t^-$ for negative determinant.
Specifically, for $n=-1$ the unit $(t+\sqrt\Delta)/2$ has norm
$-1$, so its square is an odd power of $\eps_d^+$.
The recurrence of \cref{sec:weights} applies with target trace
$t^2+2$ for this square, and with target trace $t$ for $n=1$.

The verifier \texttt{modular\_weights.py} applies \eqref{eq:budget}
to recover every narrow class number, evaluating the local products
by summing over divisors. The error bounds in class-number units are
below $0.000329$ and $0.000165$, respectively. The $59\,872$ records
for $n=1$ involve $59\,587$ distinct fundamental discriminants, and
the $59\,874$ records for $n=-1$ involve $59\,820$. The only nonzero
scalar parts, displayed as $(t,S_t)$, are
\[
 \begin{array}{c|cc}
 n=1 &(52\,439,12)&(52\,443,12)\\
 n=-1&(19\,221,4)&(33\,220,12).
 \end{array}
\]
For $n=1$ these agree with the separate principal-level calculation.
For $n=-1$ the program also checks the local factor of
\cite[(2.41)]{BLS20} whenever $p\mid\Delta$.

As an independent diagnostic we applied the reduced-form enumeration
of \cref{sec:weights} to $\Delta=t^2-4n$, including all contents, at
$t\le458$ and the four scalar cases displayed above. The exponent
for each cycle uses target trace $t$ or $t^2+2$ as appropriate.
Summing reciprocal exponents both over all cycles and over those
with content divisible by $p$ recovered both weights for each of the
$918$ cases, visiting $145\,416$ positive-leading reduced forms in
$37\,442$ proper cycles.

\begin{proposition}[Isolation by two tests]\label[proposition]{prop:isol}
The only irreducible in the
sum of the cuspidal eigenspaces with $0<r\le0.130$ is a single copy of $P_{56}$. Its parameter
satisfies $0.106<r<0.117$ and its $\chi_{56}$ line is odd.
\end{proposition}
\begin{proof}
\Cref{thm:229} permits us to work entirely on the real axis.
Set $T=22$ and use the functions $B_i$ defined in \cref{sec:tests}.
For each of the $116$ rows in \eqref{eq:decktable} form
\[
 b_V=\cT_V(B_1^2)-{\bf1}_{V=P_{57}}.
\]
The subtraction removes precisely the one known copy at zero. These
are positive-parameter traces, with one unit of multiplicity assigned
to each copy. From \eqref{eq:decktrace} and \eqref{eq:reflect} one obtains
\begin{equation}\label{eq:sectorbounds}
\begin{aligned}
 0.74738743&< b_{P_{56}} <0.74738744,\\
 0.62157777&<\max_{V\ne P_{56}} b_V=b_{D_{28}}<0.62157778,\\
 -0.73266525&<\cT_{56}^{R}(B_1^2)<-0.73266524 .
\end{aligned}
\end{equation}
The first density is $6s(1-s)$. Its cosine transform is positive
and decreasing for $0\le r\le0.130$ since $11r<\pi/2$ there. Direct
evaluation gives
\[
 B_1(0.106)^2>0.7577,\qquad B_1(0.130)^2>0.6559.
\]
Thus there is no positive parameter through $0.106$. Up to $0.130$
all rows other than $P_{56}$ are excluded. Even in this row two copies,
whether at the same or at distinct eigenvalues, would contribute more
than $1.3118$. The even part of the scalar trace is less than $0.0074$.

For existence write $\mathcal T_-=(\cT_{P_{56}}-\cT_{56}^{R})/2$
and use the density $140s^3(1-s)^3$. Its endpoint vanishing makes
both required tests admissible. The enclosures are
\[
\begin{aligned}
 0.84388243&<\mathcal T_-(B_3^2)<0.84388244,\\
 0.01141441&<\mathcal T_-(r^2B_3^2)<0.01141442 .
\end{aligned}
\]
The quotient of the second trace by the first is a weighted average
of squared parameters on the odd line spaces, with positive total
weight and no threshold contribution. Its square root is less than
$0.116302$. This forces a parameter below $0.117$ and completes
the count.

All intervals in this proof are verified by \texttt{isolate.py}
at $320$ bits. It groups the terms of \eqref{eq:deckgeo} by the
eigenvalue class modulo sign and inversion, evaluating the characters
by cosines of rational multiples of $\pi$. It uses \eqref{eq:reflect}
for the signed trace. The monomial integrals of \cref{sec:tests} apply
also to $D^{(1)}$, with $T$ in place of $T/2$ in the exponential
kernel. For each of the three spectral tests, summation with dimension
weights agrees within the computed intervals with \eqref{eq:cusptrace}.
\end{proof}

In particular the character line has dimension one. Its conductor is
exactly $229$ since its character has order $57$ and conductor $229$.
The central involution $\tau$ acts by $-1$, so the two reflection
dimensions are $114$ and $116$. The same result follows from the
twist count. The two twists retaining conductor $229$ preserve parity
and each gives two oldform copies. The other twists consist of $112$
even and $114$ odd characters. Twisting the odd line gives $116$ odd
dimensions and $114$ even dimensions, respectively.

\section{A scalar Fourier certificate at level 229}\label{sec:fourier}

We now narrow the interval for the parameter in \cref{prop:isol}. The key is to use
automorphy to eliminate the unknown Fourier coefficients to controlled
accuracy. The finite calculation certifies a necessary inequality
for the existing eigenform. It requires no assertion that a small
residual in a truncated linear system implies existence.

\subsection*{Fourier equations for the isolated character line}
Let $r$ denote the parameter just isolated and $\chi=\chi_{56}$.
Choose a nonzero odd eigenfunction $f$ on the one-dimensional space
$S_{1/4+r^2}(p,\chi)$. We use the normalization
\begin{equation}\label{eq:lineexpansion}
 f(x+iy)=\sqrt y\sum_{n\ge1}a_n K_{ir}(2\pi ny)\sin(2\pi nx),
 \qquad a_1=1,\qquad |a_n|\le \sigma_1(n)/\sqrt n.
\end{equation}
Here $\sigma_1(n)=\sum_{d\mid n}d$. The Fourier expansion is as in \cite[\S1.1]{BLS20}, pairing opposite indices. We justify both the normalization and the bound, including at multiples
of $p$. For $n\ge1$ the operator
\[
 T_n f(z)=\frac1{\sqrt n}
 \sum_{\substack{ad=n,\ a,d>0\\p\nmid a}}\chi(a)
 \sum_{b\bmod d}f\big((az+b)/d\big)
\]
preserves the eigenspace. Indeed the integral matrices of determinant
$n$ with lower left entry divisible by $p$ and upper left entry prime
to $p$ are stable under left and right multiplication by $\Gamma_0(p)$.
Their left cosets have precisely the indicated triangular representatives
by the Euclidean algorithm on the first column. Left multiplication by
$\gamma$ multiplies the weight $\chi(a)$ by the inverse of the
nebentypus of $\gamma$, cancelling the transformation of $f$.
Right multiplication then gives the required transformation law.
Each pullback preserves the eigenvalue and decays at all rational cusps.
The first sine coefficient of $T_n f$ equals $a_n$, since summation
over $b$ forces the input index to be a multiple of $d$ and only $a=1$
can contribute. Thus $a_1=0$ would force every coefficient to vanish.
After normalization $T_n f=a_n f$.

Use the $L^2$ norm divided by the square root of the area. On the common
finite cover corresponding to the intersection of $\Gamma_0(p)$ with
all $\beta^{-1}\Gamma_0(p)\beta$ for the finitely many representatives
$\beta$, every $f(\beta z)$ has this same normalized norm by change of
variables. The intersection has finite index since the matrices are
rational. Hence
$|a_n|\le n^{-1/2}\sigma_1(n)\le\sqrt n(1+\log n)$ by the harmonic sum.

The Fricke transform $f^*(z)=f(-1/(pz))$ belongs to the line for
$\bar\chi$, since conjugation by the Fricke matrix exchanges the two
diagonal entries in $\Gamma_0(p)$. It has the same norm as $f$, and
complex conjugation identifies these two lines. Thus $f^*=w\bar f$
for some $|w|=1$. Its sine expansion has coefficients $b_n=w\bar a_n$
with $|b_n|\le\sigma_1(n)/\sqrt n$. We can bound the two sequences independently.

For $Y>0$, $u\in\mathbb R$, write
$c=(u^2+Y^2)^{-1}$. For $1\le d\le114$ choose $d'$ with
$dd'\equiv-1\bmod p$. Applying
$\left(\begin{smallmatrix}d'&(-1-dd')/p\\p&-d\end{smallmatrix}\right)$
and the Fricke involution, respectively, gives
\begin{equation}\label{eq:lineidentities}
\begin{aligned}
 \chi(d) f\big((d+u+iY)/p\big)&= f\big((d'-cu+icY)/p\big),\\
 f\big((u+iY)/p\big)&= f^*(-cu+icY).
\end{aligned}
\end{equation}
Here $\chi(-d)=\chi(d)$, and the odd sine expansion at a negative
real part accounts for the plus sign when the second equation is
written with both sums on the left.

\subsection*{Uniform bounds for the Bessel terms}
For $x>0$ and real $r_0$, the coefficient of $v^j$ in
$K_{i(r_0+v)}(x)$ is
\[
 \mathcal K_j(x)=\frac12\int_{\mathbb R}e^{-x\cosh u+ir_0u}\frac{(iu)^j}{j!}\,du .
\]
The integral follows from the standard integral representation of $K$,
and for $|v|=1$ the modulus of $K_{i(r_0+v)}(x)$ is at most
$2/x$ by integrating $\exp(u-xe^u/2)$ over the positive half-line.
This estimate also applies to every Taylor coefficient by Cauchy's
formula.

For the infinite trapezoidal sum with spacing $a>0$, the error in
$\mathcal K_j(x)$ is bounded uniformly in $j$ by
\[
 \frac{4e^{1+|r_0|}}{x\cos(1)(e^{2\pi/a}-1)} .
\]
In fact, on each boundary $\Im u=\pm1$ the integrand including
the factor $1/2$ has $L^1$ norm at most $2e^{1+|r_0|}/(x\cos(1))$
since $|u|^j/j!\le e^{1+|\Re u|}$ and $\Re\cosh u=\cos(1)\cosh(\Re u)\ge \cos(1)e^{|\Re u|}/2$. Shifting the contour for each
nonzero Fourier frequency $2\pi k/a$ gives the additional factor
$e^{-2\pi|k|/a}$, and Poisson summation gives the claim.
Truncating to $|ka|\le m a$ costs at most
$2\exp(-xe^{ma}/2)/x$ provided $xe^{ma}/2\ge1$, by integrating
the decreasing majorant $e^u\exp(-xe^u/2)$ on the positive half-line.

To truncate \eqref{eq:lineexpansion}, for real $r$ use
\[
 |K_{ir}(x)|\le e^{-x}\sqrt{\frac{\pi}{2x}}
\]
by $\cosh u\ge1+u^2/2$. At height $y$ the terms starting at $n=m$,
including a factor $\sqrt p$ multiplying the whole expansion, have
total magnitude at most
\[
 \frac{\sqrt p}{2}\sum_{n\ge m}(1+\log n)q^n
 \ \le\ \frac{\sqrt p}2 q^m
 \left(\frac{1+\log m}{1-q}+\frac{q}{m(1-q)^2}\right),
 \qquad q=e^{-2\pi y}.
\]
The second bound uses the tangent to $\log n$ at $m$.

\subsection*{A finite linear combination}
Take $Y=39/50$ in \eqref{eq:lineidentities}. Form rows by subtracting
the right side from the left and multiplying by $\sqrt p$. Use the
following order, with $d$ increasing fastest in the first group.
\[
\begin{array}{c|c|c|r}
\text{identity}&u&\text{indices}&\text{rows}\\
\hline
\text{first}&(2j+1-28)/56&0\le j<28,\quad 1\le d\le114&3192\\
\text{second}&11(2j+1)/1320&0\le j<66&66
\end{array}
\]
For the first group the unscaled heights are at least $Y/p$.
For the second group the height in $f^*$ exceeds $0.42$.
Truncate $f$ after $N=2750$ terms and $f^*$ after $M=24$.
Denote by $A(r)$ the resulting matrix of $3258$ rows and $2774$
columns, in the order $a_1,\ldots,a_N,b_1,\ldots,b_M$.

Write $r=r_0+v$ with $r_0=0.11237769786175524465$.
By \cref{prop:isol}, $|v|<\rho=7/1000$.
For each row $i$ take a polynomial $w_i(v)=\sum_{j=0}^4 w_{ij}v^j$.
The file \texttt{dual.tsv} contains one line per row. It gives the real
and imaginary parts of $10^{30} w_{ij}$ as consecutive pairs of integers,
in increasing order of $j$. Define
\[
 C(v)=\sum_{i=1}^{3258}w_i(v)A_i(r_0+v),\qquad
 C(v)=\sum_{j\ge0} C_jv^j.
\]
Here $A_i$ is row $i$, and multiplication uses the displayed weights
without further conjugation. The weights were found by projecting away
the columns other than the first and then reducing their successive
Taylor coefficients by least squares. Only the rational weights and
the following inequalities are used in the proof.

For column $k$, let $D_k=\sigma_1(n)/\sqrt n$ with $n=k$ for $k\le N$
and $n=k-N$ otherwise. Put
\[
 c_j=(C_j)_1,\qquad e_j=\sum_{k=2}^{N+M} D_k |(C_j)_k|.
\]
The verifier \texttt{fourier.py} obtains the following strict inequalities
from the rational inputs by ball arithmetic at $144$ bits.
\begin{equation}\label{eq:dualcheck}
\begin{aligned}
 W=\sum_{i,j}|w_{ij}|&<24.061,& |c_0|+e_0&<4.1\cdot10^{-22},\\
 |c_1|-e_1&>0.9999,& |c_2|+e_2&<4,\\
 |c_3|+e_3&<6,& |c_4|+e_4&<11 .
\end{aligned}
\end{equation}
It uses the trapezoidal formula above with $a=1/12$ and $|k|\le120$.
Every Bessel argument exceeds $1/50$, so the combined quadrature
error per Taylor coefficient is below $10^{-28}$. In the first group
one can sum over $d$ before evaluating the Bessel factors, since the
heights are independent of $d$. The sine addition formula separates
the residue and shift in each argument. The program multiplies the
resulting series by the weight polynomials and retains all coefficients
through degree four.

\begin{proof}[Proof of \cref{thm:first}]
By \cref{prop:isol} and $1/4+0.130^2=0.2669$, only the precision
assertion remains. Let $z$ be the vector of actual Fourier coefficients
through the two cutoffs. It satisfies $z_1=1$ and $|z_k|\le D_k$.
Let $E(m,y)$ denote the preceding geometric bound for the tail starting
at $m$ and height $y$. Since the exact rows vanish, we have
\[
 |C(v)z|\le W\big(2E(N+1,Y/p)+E(M+1,0.42)\big)
 <4.2\cdot10^{-21}.
\]
On the complex circle $|v|=1$,
the bound $2/x$ for $K_{i(r_0+v)}(x)$ gives
\[
 |C(v)z|\le H=
 \frac{2Wp}{\pi\sqrt Y}\sum_{n=1}^{N}\frac{\sigma_1(n)}{n^{3/2}}
 <700\,000.
\]
Indeed there are at most two expansions in a row, each at height
at least $Y/p$, and $M\le N$. Here the coefficient vector is held
fixed as $v$ varies. No regularity of eigenforms in a spectral family
is being assumed.

The function $C(v)z$ is entire. By Cauchy's estimate the Taylor tail
from degree five is at most $H|v|^5/(1-|v|)$. Isolating the linear term
and using \eqref{eq:dualcheck} yields
\[
 \left(0.9999-4\rho-6\rho^2-11\rho^3-
          \frac{700\,000\rho^4}{1-\rho}\right)|v|
 <4.2\cdot10^{-21}+4.1\cdot10^{-22}.
\]
The parenthesis exceeds $0.969$. Hence $|v|<5\cdot10^{-21}$.
Squaring the two positive endpoints and adding $1/4$ gives the stated
interval for $\lambda_+(229)$.
\end{proof}

\subsection*{A second evaluation of the Fourier certificate}
The program \texttt{direct\_projection.py} uses the same rational
weights and points. It evaluates the Bessel functions directly with
Arb, computing the value at the centre and sampling each projected
column at $v=b\zeta^k$, with $b=2^{-22}$ and $\zeta=e^{2\pi i/5}$.
If the column is $f(v)=\sum_{n\ge0}f_n v^n$, then
\[
 \frac1{5b^j}\sum_{k=0}^4\zeta^{-jk}f(b\zeta^k)
 =f_j+\sum_{a\ge1}b^{5a}f_{j+5a},\qquad 0\le j\le4 .
\]
The proof of the circle bound also gives
$\sum_k D_k|C(v)_k|\le H$ for $|v|=1$. Applying Cauchy's integral
formula and summing absolute values bounds the weighted error of each
order by $Hb^5/(1-b^5)<5.17\cdot10^{-28}$, using $H<670196$.
This evaluation uses $320$ bits, raised to $600$ bits for the Fricke
Bessel values, and confirms all five coefficient inequalities
in \eqref{eq:dualcheck}.

\section{The nonsplit eigenspace at level 163}\label{sec:d163}
In this section $p=163$, $G=\PSL_2(\F_p)$ and $B,\mathcal U,S,U,R$
have the meanings of \cref{sec:deck}. Write $\widetilde G=\mathrm{PGL}_2(\F_p)$.
The normalizer argument of \cref{sec:reflection} applies without change.
Here $-1$ is a nonsquare, so reduction sends $R$ to
$\operatorname{diag}(-1,1)$ outside $G$. It identifies the full isometry
group with $\widetilde G$, the orientation character being
$\varepsilon(g)=\big(\frac{\det g}{p}\big)$ in Legendre notation. Indeed the projective kernel on the
orientation-preserving subgroup is precisely the principal subgroup,
and no orientation-reversing matrix is in the kernel.

Use the generators $2\in\F_p^\times$ and $z\in\F_{p^2}^\times$ with
$z^2-3z+1=0$. The first has order $162$ since
$2^{54}=104$, $2^{81}=-1$ in $\F_p$. The polynomial has nonsquare
discriminant $5$, and $z$ generates the norm-one subgroup of order $164$.
Indeed the traces $z^k+z^{-k}$ for $k=4,41,82$ are $47,0,-2$,
by the recurrence with initial values $2,3$.
Put
\[
 \chi_j(2)=e^{2\pi i j/81},\qquad
 \theta_j(z)=e^{2\pi i j/82},\qquad
 \Theta_a(z)=e^{2\pi i a/164}.
\]
The first two characters are trivial on $-1$. In the notation of
\eqref{eq:decktable}, replace the three nontrivial degrees by
$163,164,162$, respectively. The rows are $\mathbf1,\mathrm{St}$,
$P_1,\ldots,P_{40}$ and $D_1,\ldots,D_{41}$. The same double-coset
calculation gives irreducibility of all the $P_j$, since the split
torus modulo sign has odd order $81$.

\subsection*{The nonsplit extensions}
Let $\widetilde C=\F_{p^2}^\times/\F_p^\times\subset\widetilde G$
act by field multiplication, and identify it with the norm-one group
by $x\mapsto x^{1-p}$. This map takes a matrix to the ratio of its
two eigenvalues, up to inversion. For $a\not\equiv0,82\bmod164$ form
the virtual character
\begin{equation}\label{eq:H163}
 c_{H_a}=\operatorname{Ind}_{\mathcal U}^{\widetilde G}\nu_1-
           \operatorname{Ind}_{\widetilde C}^{\widetilde G}\Theta_a,
 \qquad \nu_1(U^b)=e^{2\pi i b/p}.
\end{equation}
Its degree is $p-1$. The values at nonidentity unipotent, split
semisimple and nonsplit semisimple elements are respectively
\[
 -1,\qquad 0,\qquad
 -\Theta_a(w)-\Theta_a(w)^{-1},
\]
where $w$ is the nonsplit eigenvalue ratio. Indeed the conjugacy class
of a nontrivial unipotent meets $\mathcal U$ in all its nonidentity
elements and its centralizer has order $p$. On the nonsplit torus the
induction sums over a ratio and its inverse. When $w=-1$ the two
coincide, but the centralizer has twice the torus order. To see this,
a projective centralizer permutes the two eigenlines, and interchanging
them by Frobenius preserves the projective matrix precisely at ratio
$-1$.

For the inner product of $c_{H_a}$ and $c_{H_b}$, the identity and
unipotents contribute
$((p-1)^2+p^2-1)/|\widetilde G|=2/(p+1)$.
The nonsplit term is
\[
 \frac1{2(p+1)}\sum_{w\in\widetilde C\setminus\{1\}}
 (\Theta_a(w)+\Theta_a(w)^{-1})(\Theta_b(w)+\Theta_b(w)^{-1}).
\]
By orthogonality the total is $\mathbf1_{a\equiv\pm b\bmod164}$.
Thus $H_a$ is irreducible, with labels taken up to sign.
Twisting by $\varepsilon$ takes $H_a$ to $H_{a+82}$, since the
determinant on the torus is the field norm, whose quadratic character
is $\Theta_{82}$. A determinant-one matrix with nonsplit eigenvalues
$y,y^{-1}$ has ratio $y^2$. Hence the restriction of $H_j$ has
exactly the row $D_j$ of \eqref{eq:decktable}.

By Frobenius reciprocity the squared norm of this restriction is
$1+\langle H_j,H_{j+82}\rangle$. For $1\le j\le40$ it is one,
and the two extensions of $D_j$ are $H_j$ and $H_{82-j}$.
For $j=41$ it is two, so $D_{41}$ is a sum of two inequivalent
irreducibles. They are interchanged by an element outside $G$,
since otherwise their subspaces would be invariant under
$\widetilde G$. Each has dimension $81$. The restrictions for
different $j$ in this list are orthogonal by the same reciprocity
calculation. This exhausts the irreducibles of $G$ since
\[
 1+163^2+40\cdot164^2+40\cdot162^2+2\cdot81^2=|G|.
\]
The reflection $R$ is split, so its trace on either extension of
$D_j$, $1\le j\le40$, is zero. Each extension therefore has $81$
even and $81$ odd dimensions. The extension label carries information
beyond these two dimensions.

\subsection*{Ordinary traces}
Equations \eqref{eq:deckgeo} and \eqref{eq:decktrace} hold for these
$83$ rows. The proof of \cref{prop:decktrace} uses only the indicated
character values and the conductor of each inducing character.
In particular the grouped row $D_{41}$ still has all nontrivial
characters of $\mathcal U$ once and no trivial character.
The elliptic element $S$ now has nonsplit eigenvalues $z^{\pm41}$,
and $SU$ has split eigenvalues $2^{\pm27}$ up to sign.
In summing the multiplicity traces to recover the full trace,
the weight for $D_{41}$ is $81$, and for each other row it is its
degree. The coefficients of $A_\infty(g),L g(0),h(0)$ are respectively
$13\,284,-26\,567,3\,280$, as required by \eqref{eq:cusptrace}.

\subsection*{Geodesic weights at level 163}
For $T=22$ the upper trace cutoff $59\,874$ is unchanged for both
determinants. The fundamental discriminants, narrow class numbers and
unit exponents are independent of the level. Thus the total weights
$M_t(f)$ and $M_t^-(f)$ are unchanged, while the scalar weights in
\eqref{eq:deckgeo} and its negative-determinant counterpart use
$p=163$. In positive determinant the only nonzero scalar parts are
\[
 (t,S_t)=(26\,567,8),\ (26\,571,9),\ (53\,136,24),\ (53\,140,40).
\]
Indeed $163^2\mid t^2-4$ requires $t\equiv\pm2\pmod{163^2}$,
and the four values agree with the corresponding principal-level
weights. In negative determinant $163\nmid t^2+4$ because $-1$
is a nonsquare, so $S_t^-=0$ throughout.

Applying \eqref{eq:budget} to these two tables gives errors below
$0.000329$ and $0.000165$, respectively, in class-number units.
The program \texttt{modular\_weights163.py} regenerates both tables.
An independent check by proper reduction in \texttt{modular\_cycles163.py}
covers $t\le326$ and the four additional traces above. The $328$ cases
of positive determinant and $326$ of negative determinant visit
$105\,400$ positive-leading reduced forms in $28\,580$ proper cycles.

\begin{proposition}[Ordinary traces at $163$]\label[proposition]{prop:ord163}
At and below $1/4$ the only cuspidal eigenspace is one copy of
$P_{27}$ at $1/4$. Among positive parameters, exactly one copy
of $D_9$ occurs through $0.224$. Its parameter $r_*$ satisfies
$0.203<r_*<0.224$. No row other than $D_9$ occurs for
$0<r\le0.216$.
\end{proposition}
\begin{proof}
Use $T=22$. With $a_V=\cT_V(B_1^2)$ the unadjusted traces obey
\begin{equation}\label{eq:ord163}
\begin{aligned}
 1.02456386 &<a_{P_{27}}<1.02456387,\\
 0.33787129 &<a_{D_9}<0.33787130,\\
 0.28782435 &<\max_{V\notin\{P_{27},D_9\}}a_V=a_{D_{24}}<0.28782436 .
\end{aligned}
\end{equation}
The density $6s(1-s)$ is nonnegative and has integral one. Hence
$B_1(i\theta)^2\ge1$ on the entire imaginary axis and $B_1(0)^2=1$.
Each irreducible copy at or below the threshold costs at least one in
its row, including in the grouped row. The known tetrahedral form of
\cref{sec:mult} supplies a threshold eigenfunction. Only $P_{27}$ can
contain it, and a second copy in that row would cost at least two.
This proves the first assertion independently of the longer
full-trace test of \cref{sec:computation}.

For $y=11r$ we have $B_1(r)=3(\sin y-y\cos y)/y^3$.
For $0<y<\pi$ the numerator is positive by differentiation.
The integral defining $B_1$ decreases there, since each cosine
decreases for arguments in $[0,\pi]$ after using evenness. In particular
$B_1^2$ decreases through $r=0.224$. Direct bounds give
\[
\begin{array}{c|cccc}
 r & 0.203 & 0.205 & 0.216 & 0.224\\ \hline
 B_1(r)^2\text{ exceeds} &0.3392&0.3313&0.2895&0.2608
\end{array}
\]
After subtracting one in $P_{27}$, every row except $D_9$ has
positive-parameter trace below $0.28782436$. This excludes those rows
through $0.216$. The $D_9$ trace excludes every parameter through
$0.203$ and allows at most one copy through $0.224$, since
$2\cdot0.2608>0.33787130$.

For existence take $B_2$ with density $30s^2(1-s)^2$.
Both $B_2^2$ and $r^2B_2^2$ are admissible by \cref{sec:tests}. We have
\[
\begin{aligned}
0.45987081&<\cT_{D_9}(B_2^2)<0.45987082,\\
0.02294375&<\cT_{D_9}(r^2 B_2^2)<0.02294376 .
\end{aligned}
\]
The quotient is a weighted average of squared parameters with
positive total weight. Its square root is less than $0.223365$, so a
copy must occur below $0.224$.
\end{proof}

The calculation uses \texttt{deck163.py} and \texttt{isolate163.py}
at $320$ bits with the integration rules of \cref{sec:deck}.
For all three tests the weighted sum of the $83$ rows agrees, within
the enclosures, with the principal trace \eqref{eq:cusptrace}.
Only positive determinant is needed so far. Two methods close the
remaining gap between $0.224$ and $0.216$ and distinguish the two
extensions of $D_9$. The first uses orientation-reversing isometries.
The second, in \cref{sec:f163}, uses only \cref{prop:ord163} and
Fourier identities.

\subsection*{A signed trace for the two extensions}
For $1\le j\le40$ let $\cT_{H_j}$ count copies for the full isometry
group by the same rule as $\cT_{D_j}$ for its index-two subgroup.
Write
\[
 \mathcal S_j=\cT_{H_j}-\cT_{H_{82-j}},\qquad
 \cT_{H_j}=\tfrac12(\cT_{D_j}+\mathcal S_j).
\]
For each $t\ge1$ use $\Delta=t^2+4=d f^2$, $\ell=2\operatorname{arsinh}(t/2)$
and $M_t^-(f)$ as in \cref{sec:reflectiontrace}. If $\Delta$ is a
nonsquare modulo $163$, let $k(t)$ be the unique odd integer between
$1$ and $81$ satisfying
\[
 z^{k(t)}+z^{-k(t)}=-t^2-2\quad\text{in }\F_{163}.
\]
Indeed, the two eigenvalues $a,a^p$ have product $-1$, so the ratio
$a/a^p$ and its inverse have the indicated sum. They are odd powers of
$z$ since the determinant is nonsquare. The ratio is different from
$\pm1$ since the roots are distinct and trace zero would give a split
polynomial. Thus inversion leaves a unique choice in this range.

\begin{proposition}[Signed trace for the finite cuspidal types]\label[proposition]{prop:signed163}
For $h\in\cA_T$,
\begin{equation}\label{eq:signed163}
 \mathcal S_j(h)=
 \sum_{\substack{t\ge1\\ (\Delta/163)=-1}}
 \frac{2\ell\,g(\ell)}{\sqrt{\Delta}}\,
 M_t^-(f)\left(-2\cos\frac{2\pi j k(t)}{164}\right).
\end{equation}
\end{proposition}
\begin{proof}
Put $\Gamma=\PSL_2(\Z)$ and $\rho=H_j^\vee$, inflated by projective
reduction to the extended modular group. Use the vector model
$F(\gamma w)=\rho(\gamma)F(w)$ for $\gamma\in\Gamma$ from
\cref{prop:decktrace}. Its spectrum is purely cuspidal since the
translation has no invariant vector. The involution
$\mathcal J F(w)=\rho(R)F(Rw)$ has positive eigenspace exactly the maps
intertwining $H_j$ with the full group action. Its negative eigenspace
gives the other extension, since twisting by the quotient character
negates $\rho(R)$. Therefore the trace of $\mathcal J$ times the spectral
multiplier $h$ is $\mathcal S_j(h)$.

Here are the kernel details, including the end of the modular surface.
Use $u(w,v)=|w-v|^2/(4\Im w\Im v)$. The radial kernel $K(u)$ is
normalized by
\[
 g(b)=2\int_{\mathbb R}K\big(\sinh^2(b/2)+s^2\big)\,ds .
\]
Indeed, if $Q(x)=\tfrac12g(2\operatorname{arsinh}\sqrt{x})$, then
$K(u)=-\pi^{-1}\int_u^\infty Q'(x)(x-u)^{-1/2}\,dx$ by Abel inversion.
Evenness and $C^2$ regularity make $Q$ continuously differentiable
at zero. Thus $K$ is continuous and supported at distances at most $T$.
Radial integration acts on an eigenfunction by the scalar obtained
from $y^{1/2+ir}$ at $i$, by uniqueness of the circular mean with
prescribed central value. Substituting $y=e^b$ and $x=2\sqrt y\,s$
gives precisely $h(r)$.

The periodized operator is bounded by unfolding the integral of $|K|$
in either variable and using unitarity. Its eigenvalue multipliers
are summable by the $O((1+|r|)^{-4})$ bound and the quadratic spectral
count \cite[(A.46)]{MV11}. After applying $\mathcal J$ the operator remains
trace class and the matrix trace of its diagonal kernel is
\[
 \sum_{M\in R\Gamma}\operatorname{tr}\rho(M)\,K(u(w,Mw)).
\]
On a truncated closed fundamental polygon the kernel is continuous,
a locally finite sum. Its diagonal integral gives the compressed trace,
as is seen by projecting onto step functions on partitions of mesh
tending to zero. The projections converge strongly to the identity
there, while continuity gives convergence of the cell averages to the
diagonal. Exhaustion by these polygons recovers the full trace by
trace-class convergence. In fact for $w=x+iy$ with $y>e^{T/2}$,
a matrix of nonzero lower left entry has $\Im Mw\le1/y$ and moves
$w$ more than $T$. All remaining matrices are split modulo $p$ and
have character zero. Every element with trace zero is likewise split and contributes zero.
No cusp regularization term occurs.

Unfold the remaining terms under $\Gamma$-conjugacy. Each projective
matrix of determinant $-1$ now has a unique lift of positive trace
$t$. No repeated eigenvalue is possible modulo $p$ since $-1$ is a
nonsquare. The character vanishes on split classes and otherwise is
the cosine factor in \eqref{eq:signed163}. In coordinates with the
axis vertical the isometry is $w\mapsto-e^\ell\bar w$. Its centralizer
in $\Gamma$ acts by translations along the axis, with primitive
length $L_0$. In coordinates $s=x/y$, $b=\log y$, the area element
is $ds\,db$, the variable $b$ ranges over a period $L_0$ and
\[
 u(w,Mw)=\sinh^2(\ell/2)+\cosh^2(\ell/2)s^2 .
\]
The orbital integral is therefore $L_0 g(\ell)/(2\cosh(\ell/2))$,
with denominator $\sqrt{\Delta}$.

Finally the proper form correspondence of \cref{prop:weights} applies
with $t^2-Du^2=-4$ for content $u$. For $D=d e^2$, $e\mid f$, there
are $h^+(D)$ classes, each with $L_0=2\log\eps_D^+$. Indeed, the
centralizer used in unfolding has determinant one, so the primitive
translation comes from the least positive norm-one generator, even
when a shorter glide reflection exists. Summing over the conductors by
the order identity of \cref{sec:weights} gives
\[
 \sum_{[M]:\,\operatorname{tr}M=t}L_0
 =2\sum_{e\mid f}h^+(de^2)\log\eps_{de^2}^+
 =2\ell M_t^-(f),
\]
since $((t+\sqrt\Delta)/2)^2=(\eps_d^+)^J$ implies
$\ell=J\log\eps_d^+$. This accounts for all repetitions. No further
factor from the two signs of the matrix is present.
\end{proof}

\begin{proposition}[Isolation by the signed trace]\label[proposition]{prop:signiso163}
The only representation in the sum of the cuspidal eigenspaces
with $0<r\le0.216$ is one copy of $H_9$. It occurs at
$0.205<r_*<0.215327$.
\end{proposition}
\begin{proof}
Use \eqref{eq:signed163} at $j=9$ and $T=22$. The geometric sum gives
$0.31972145<\mathcal S_9(B_1^2)<0.31972146$.
Taking the half-sum and half-difference with the ordinary trace, the
verifier obtains
\[
\begin{aligned}
 0.32879637&<\cT_{H_9}(B_1^2)<0.32879638,\\
 0.00907492&<\cT_{H_{73}}(B_1^2)<0.00907493,\\
 0.45466178&<\cT_{H_9}(B_2^2)<0.45466179,\\
 0.02108064&<\cT_{H_9}(r^2B_2^2)<0.02108065 .
\end{aligned}
\]
The $H_{73}$ trace is too small for any copy through $0.224$.
The $H_9$ trace excludes parameters through $0.205$.
The square root of the quotient of the last two traces is below
$0.215327$, forcing a copy below $0.216$. Apply \cref{prop:ord163}.
The code in \texttt{signed163.py} groups traces by $k(t)$ before
evaluating the $41$ possible cosine factors. The interval tests
are in \texttt{isolate163.py}.
\end{proof}

In particular $1/4+0.216^2=0.296656$ gives the upper endpoint in
\cref{thm:163}. The count is one in a multiplicity space and $162$ on
the surface. The reflection dimensions are $81$ and $81$.

\section{A vector-valued Fourier certificate at level 163}\label{sec:f163}

We give the precision proof in a form that also determines the extension
without the signed trace. Start with the unique $D_9$ copy of
\cref{prop:ord163} at $r_*$. Its isotypic space at this eigenvalue
is stable under the full isometry group because $D_9$ extends.
Thus its action is either $H_9$ or $H_{73}$. The two possibilities
give different matrices for modular inversion in a basis adapted to
translation and reflection. A finite linear combination of the Fourier
equations rules out $H_{73}$ on the entire preliminary interval.
Another confines the parameter for $H_9$ to an interval of radius
$10^{-24}$. This argument allows other representations at $r_*$
until the final step.

\subsection*{Fourier coefficients in the nonsplit representation}
Set $p=163$, let $\rho$ be a unitary model of the occurring extension
$H_j$ ($j=9$ or $73$), and write
$e(x)=\exp(2\pi i x)$. We use $A_c=\operatorname{diag}(c,1)$ in
$\mathrm{PGL}_2(\F_p)$. Each nontrivial character of the translation
group occurs in $\rho$ exactly once, since the character of $U^b$
is $p{\bf1}_{p\mid b}-1$. Choose a unit vector $\mathbf u_1$ with
$\rho(U)\mathbf u_1=e(1/p)\mathbf u_1$, and set $\mathbf u_t=\rho(A_{t^{-1}})\mathbf u_1$ for
$t\in\F_p^\times$. These vectors form an orthonormal basis, with
\[
 \rho(U)\mathbf u_t=e(t/p)\mathbf u_t,\qquad \rho(A_c)\mathbf u_t=\mathbf u_{t/c}.
\]
For an integral matrix $\beta$ invertible modulo $p$, write
$\rho(\beta)$ for the value at its projective reduction.

Let $r=r_*$. The space of vector-valued cuspidal eigenfunctions
of parameter $r$ satisfying
\[
 F(\gamma z)=\rho(\gamma)F(z)\qquad
 (\gamma\in\mathrm{GL}_2(\Z))
\]
has dimension one. Indeed this space identifies by evaluation with
the multiplicity space of the dual representation, and $H_j$ is
self-dual by its real character. Negative determinants act with complex
conjugation of the argument. For a nonzero $F$, periodicity under
$U^p$, the equation under $U$ and the decaying solution of the Fourier
mode equation give
\begin{equation}\label{eq:vectorexp163}
 F(x+iy)=\sqrt y\sum_{\substack{m\in\Z\\ p\nmid m}}
 a_m K_{ir}(2\pi |m|y/p)\,e(mx/p)\, \mathbf u_{m\bmod p}.
\end{equation}
No frequency divisible by $p$ is possible since $\rho(U)$ has no
fixed vector. The reflection $A_{-1}$ sends $z$ to $-\bar z$ and
$\mathbf u_t$ to $\mathbf u_{-t}$, whence $a_{-m}=a_m$.

We show that one can normalize $a_1=1$ and then
$|a_m|\le \sigma_1(|m|)/\sqrt{|m|}$. For $n>0$ prime to $p$, define
\[
 T_nF(z)=\frac1{\sqrt n}
 \sum_{\substack{ad=n\\a,d>0}}\sum_{b=0}^{d-1}
 \rho(\beta)^{-1}F(\beta z),\qquad
 \beta=\begin{pmatrix}a&b\\0&d\end{pmatrix}.
\]
The triangular matrices represent the left $\mathrm{SL}_2(\Z)$-cosets
of integral matrices of determinant $n$ by reduction of the first
column. The summand is independent of the representative. For
$\gamma\in\mathrm{GL}_2(\Z)$, write $\beta\gamma=\gamma'\beta'$
in triangular form, with $\det\gamma'=\det\gamma$. Such a decomposition
follows by the same reduction using left $\mathrm{GL}_2(\Z)$-cosets
at absolute determinant $n$. Right multiplication permutes these
cosets, and
$\rho(\beta)^{-1}\rho(\gamma')=\rho(\gamma)\rho(\beta')^{-1}$.
Thus $T_nF$ has the same transformation law. Each pullback preserves
the eigenvalue and the triangular representatives give decay at
infinity, so $T_nF$ lies on the same line.

Choose an integer $d'$ with $dd'\equiv1\bmod p$. Since
$\beta=U^{bd'}A_{a/d}$ projectively modulo $p$, the frequency $m$
in the summand has vector $\mathbf u_{ma/d}$ (index in $\F_p^\times$)
and its $b$-dependent phase is
\[
 e\left(\frac{mb}{pd}\right)e\left(-\frac{mbd'}p\right)
 =e\left(\frac{mb}{d}\frac{1-dd'}p\right).
\]
The integer $(1-dd')/p$ is coprime to $d$, so summing over $b$ forces
$m=dj$. The resulting frequency is $aj$ and the normalization factor
is $d\sqrt{a/d}/\sqrt n=1$. In particular the first coefficient of
$T_nF$ equals $a_n$. If $a_1=0$, the line property forces every $a_n$
to vanish, contradicting $F\ne0$. After normalization $T_nF=a_nF$.
Finally $\|F\|_\infty$ is finite by unitarity and decay on the modular
fundamental domain. Taking supremum norms gives
\[
 |a_n|\|F\|_\infty\le
 \frac1{\sqrt n}\sum_{d\mid n}d\,\|F\|_\infty ,
\]
which proves the bound.

\subsection*{Computing the matrix of inversion}
For $h,t\in\F_p^\times$, write $M_{h,t}$ for the entry in row $h$,
column $t$ of $\rho(S)$. Then
\begin{equation}\label{eq:kernel163}
 M_{h,t}=\kappa_j(ht),\qquad
 \kappa_j(d)=\frac1p\sum_{u\bmod p}e(-u/p)\,
                      c_{H_j}(A_d S U^u).
\end{equation}
Indeed the entry is the $1,1$ entry of
$\rho(A_h S A_{t^{-1}})=\rho(A_{ht}S)$, and the sum inserts the
orthogonal projector onto $\mathbf u_1$. The matrix inside the character has
trace $u$, determinant $d$ and lower left entry one. If
$u^2-4d$ vanishes its character is $-1$. If it is a nonzero square
the character is zero. Otherwise the eigenvalue ratio $z^k$ satisfies
\[
 z^k+z^{-k}=u^2/d-2,\qquad
 c_{H_j}(A_d S U^u)=-2\cos(2\pi jk/164).
\]
At $u=0$ it is essential to test the discriminant before using
the ratio, since both kinds of involution have ratio $-1$.
Pairing $u$ and $-u$ shows that $M$ is real. Its entries have
modulus at most one by unitarity.

\subsection*{Equations and rational weights}
Take $Y=39/50$, $x=(2l+1)/(4J)$ for $0\le l<J$,
$w=x+iY$ and $f=(x^2+Y^2)^{-1}$. Thus $Sw=-fx+ifY$ and $f>1$.
Let $L_h$ be coordinate $h$ of $\rho(S)F(w)-F(Sw)$. At each $x$,
take first the $81$ rows $(L_h+L_{-h})/2$, then the $81$ rows
$(L_h-L_{-h})/(2i)$, in each case for $1\le h\le81$ in increasing
order. These combinations are valid for complex coefficients.

More explicitly, for $n>0$, $p\nmid n$, put
$t=n\bmod p$, $\alpha=2\pi nx/p$ and
$V_n(y)=\sqrt y\,K_{ir}(2\pi ny/p)$. The two entries multiplying $a_n$
are
\[
\begin{aligned}
 E_{h,n}
 &=(M_{h,t}+M_{h,-t})\cos(\alpha)V_n(Y)
  -({\bf1}_{h=t}+{\bf1}_{h=-t})\cos(f\alpha)V_n(fY),\\
 O_{h,n}
 &=(M_{h,t}-M_{h,-t})\sin(\alpha)V_n(Y)
  +({\bf1}_{h=t}-{\bf1}_{h=-t})\sin(f\alpha)V_n(fY).
\end{aligned}
\]
The plus sign in the second line comes from the negative real part
of $Sw$. Truncate at $n\le N$ and write $A_i(r)$ for the resulting
rows, with $l$ increasing in the outer loop. The column indices are
the retained positive integers, omitting multiples of $p$.
\[
\begin{array}{c|rr|rr|l}
 &N&J&\text{rows}&\text{columns}&\text{weights}\\ \hline
 H_9&2200&16&2592&2187&\texttt{dual163.tsv}\\
 H_{73}&560&6&972&557&\texttt{reject163.tsv}
\end{array}
\]
Set $r_0=0.209428393518269153962431$ and $v=r_*-r_0$.
We have $|v|<b_0=0.015$ by \cref{prop:ord163}.
For each row use $w_i(v)=\sum_{k=0}^4w_{ik}v^k$, with each line
of the indicated file listing the five integers $10^{34}w_{ik}$
in ascending order. As in \cref{sec:fourier}, the weights were found
by least squares. For $H_{73}$ the target is a nonzero constant on
the first column. For $H_9$ it is a nonzero first derivative.
Only the rational witnesses enter the argument. Write
\[
 C(v)=\sum_i w_i(v)A_i(r_0+v)=\sum_{k\ge0} C_k v^k,\quad
 c_k=(C_k)_1,\quad e_k=\sum_{\substack{2\le n\le N\\p\nmid n}}
 D_n |(C_k)_n|,\quad D_n=\frac{\sigma_1(n)}{\sqrt n}.
\]
Let $\mathbf a$ be the retained coefficient vector. Its first entry
is one and all entries obey the indicated bounds.

\subsection*{Tail bounds and finite verification}
Put $W(s)=\sum_{i,k}|w_{ik}|s^k$, $q=\exp(-2\pi Y/p)$ and $m=N+1$.
At the actual parameter $r_*$ every infinite row vanishes.
At each $n$ the two source entries together have coefficient bounded
by two in modulus, and at most one target term occurs. The real
Bessel estimate of \cref{sec:fourier} therefore gives
\begin{equation}\label{eq:tail163}
 |C(v)\mathbf a|\le E=
 \frac{3W(b_0)\sqrt p}{2}q^m
 \left(\frac{1+\log m}{1-q}+\frac{q}{m(1-q)^2}\right).
\end{equation}
For a complex variable $\xi$ with $|\xi|=1$, the integral for $K$
on the positive half-line gives
\[
 |K_{i(r_0+\xi)}(x)|\le\int_0^\infty e^{-x\cosh u}\cosh u\,du
 \le \frac2x e^{-x/2}.
\]
Indeed $|\cos((r_0+\xi)u)|\le\cosh u$ and
$2\cosh u\ge1+\sinh u$. Since both heights are at least $Y$,
\[
 \sum_{\substack{1\le n\le N\\p\nmid n}}D_n |C(\xi)_n|
 \le H=\frac{3pW(1)}{\pi\sqrt Y}
 \sum_{\substack{1\le n\le N\\p\nmid n}}\frac{D_n}n e^{-\pi Yn/p}.
\]
Thus the terms starting at degree five in $C(v)\mathbf a$ have
total modulus at most $H|v|^5/(1-|v|)$, with $\mathbf a$ held fixed.

The program \texttt{fourier163.py} verifies the following strict upper
bounds at $176$ bits.
\[
\begin{array}{c|rrrr}
 &W(1)& W(b_0)&E&H\\ \hline
 H_9 &354&7&7.1\cdot10^{-25}&1\,260\,000\\
 H_{73}&5681&21&0.0046&21\,000\,000
\end{array}
\]
It computes the Taylor coefficients of $K$ by the trapezoidal rule
proved in \cref{sec:fourier} with step $1/15$ and indices of absolute
value at most $150$. All arguments exceed $0.03$. The sum of the
two quadrature error bounds is below $10^{-37}$ per Bessel
coefficient. Applying the weight polynomials and summing over the
retained columns gives
\begin{equation}\label{eq:bounds163}
\begin{aligned}
 H_{73}:\quad &|c_0|-e_0>0.9999,\qquad |c_k|+e_k<10^{-9}
                      \quad(1\le k\le4),\\
 H_9:\quad & |c_0|+e_0<3\cdot10^{-26},\qquad |c_1|-e_1>0.9999,\\
 & |c_2|+e_2<2,\qquad |c_3|+e_3<5,\qquad |c_4|+e_4<6 .
\end{aligned}
\end{equation}
\begin{proof}[Proof of \cref{thm:163}]
For $H_{73}$ the reverse triangle inequality gives
\[
 |C(v)\mathbf a|>
 0.9999-\frac{10^{-9}b_0+21\,000\,000 b_0^5}{1-b_0}>0.98,
\]
contradicting \eqref{eq:tail163}. Thus the unique $D_9$ copy through
$0.224$ extends to $H_9$. For this extension isolate the linear term
in \eqref{eq:bounds163} to obtain
\[
 \left(0.9999-2b_0-5b_0^2-6b_0^3-
             \frac{1\,260\,000 b_0^4}{1-b_0}\right)|v|
 < 7.1\cdot10^{-25}+3\cdot10^{-26}.
\]
The parenthesis exceeds $0.90$. Hence $|v|<10^{-24}$. In particular
$r_*<0.216$, so \cref{prop:ord163} excludes every other copy in
the claimed range. Squaring the positive endpoints and adding $1/4$
gives the stated eigenvalue interval. The dimension and reflection
counts follow from \eqref{eq:H163}.
\end{proof}

\subsection*{A second evaluation}
For both extensions we verify the coefficient bounds once more
at $448$ bits, with the same rational weights. The program
\texttt{direct\_projection163.py} constructs the matrix of $S$ from
\[
 \rho(S)_{a,t}=\operatorname{tr}(P_a\rho(SA_{a/t})),\qquad
 P_a=\frac1p\sum_{u\bmod p} e(-au/p)\rho(U^u).
\]
Indeed $P_a$ projects onto $\mathbf u_a$ and $\rho(A_{a/t})\mathbf u_a=\mathbf u_t$.
The matrix $U^uSA_c$ has trace $uc$ and determinant $c$ and is never
scalar. In the nonsplit case the program forms the eigenvalue ratio
$\lambda^2/c$ directly in $\F_p[i]$, $i^2=-1$, and looks up the
character by enumerating powers of a norm-one root of $X^2-3X+1$.
It combines the coordinates $a,-a$ with weights
$(w_E-iw_O)/2,(w_E+iw_O)/2$, respectively.
It evaluates $K$ directly at the centre and uses the five-point
Cauchy calculation of \cref{sec:fourier} with $b=2^{-25}$. The
weighted alias error $Hb^5/(1-b^5)$ per order is less than
$3\cdot10^{-32}$ for $H_9$ and $4.75\cdot10^{-31}$ for $H_{73}$,
using the sharper bounds $H<1\,257\,000$ and $H<20\,200\,000$
in this calculation. This confirms all five coefficient inequalities
for each extension.

\section{Full-cover bounds in the prime census}\label{sec:computation}

The $43$ rows in \cref{tab:census} use the trace on the entire
cover. A second calculation in \cref{sec:more} gives the other $18$
levels and sharpens two of these rows. Across both tables, for the
$29$ primes $p\equiv1\bmod4$ we verify the least norm-one unit of
$\Q(\sqrt p)$ by the trace recurrence of \cref{sec:weights} or by
excluding each possible proper power by binary search in the base trace.
We obtain $h_p$ by enclosing the unique integer
$\sqrt p L(1,\eta_p)/(2\log\eps_p)$ using
\[
 L(1,\eta_p)=-\frac1p\sum_{a=1}^{p-1}\eta_p(a)\frac{\Gamma'}{\Gamma}(a/p).
\]
This identity follows by grouping terms in residue classes and using
$\sum_a\eta_p(a)=0$. We find $h_p=1$ except at $229$ and $257$,
where $h_p=3$.

\subsection*{Application of the full-cover tests}
Take $W=0$ except at $163$ and $229$ in \cref{tab:census}.
Use the tetrahedral orbit in \cref{sec:mult} and the induction in
\cref{lem:229} at those two primes. The first inequality of
\cref{prop:criteria} holds in all $43$ rows. After removing those
spaces, the exclusion and quotient tests give the displayed bounds,
with the improvements of \cref{thm:163,thm:first} at the two bold
levels. The five rows with $r_->t_1$ give equality with $t_1$ and
exclude extra dimensions there. In thirteen rows the residual quotient
gives $g_+(p)<t_1$. The comparison at $113,137$ requires the
additional estimates below.

\subsection*{Reading the table}
$K$ is the last generated index for both signs. $T$ is the length cutoff. The two columns after $T$ compare the strict upper bound on $\mathcal B_p$ with the exclusion threshold $w+p-1$. The column $r_-$ records a lower bound after removing induced modes. The ordinary and residual quotient upper bounds are $r^+$ and $g^+$, respectively. The $t_1$ column is truncated to five decimals for orientation. The last column gives the actual statement for $r_+(p)$, with decimal endpoints rounded outwards and $t_1$ denoting the exact value. The residual lower bound can exceed the first positive parameter.

All tests in the table use $m=10$. We subtract the first $k_0=2$ induced eigenspace contributions above $1/4$ for $p\equiv1\pmod4$, except $k_0=3$ at $97$ and $137$. At all other levels $k_0=0$. At $229$ the $68\,000$ generated weights supply $67\,554$ terms below the length cutoff. The seven exclusion intervals reach $3/160$, and the residual quotient gives $g_+(229)<0.181520$. At $163$ the full-trace tests give $0.150750<r_+(163)<0.251359$.
For these two levels the final column uses \cref{thm:163,thm:first},
rounded outwards to six places.

\subsection*{Computational supplement}
For this full-cover calculation, the supplement contains the rational coefficients and endpoints,
programs and checksums of the integer tables. The full calculation
regenerates the class sums and checks $388\,618$ weights. The spectral
calculation uses $385\,861$ hyperbolic terms and $2\,657\,337$ prime
powers, counted across the levels, and tests $1\,986$ real intervals.
One program checks the constants and local factors in the character
formula, including $518$ weights with $p\mid f_0$. The level-$229$
calculation in \cref{sec:229} has its own sieve, polynomial construction
and quadrature. Both spectral implementations use Arb \cite{JohArb}
and the same certified integer data. They verify inequalities from the
geometric side of the trace formula. No numerical list of eigenvalues
is assumed. The Python driver \texttt{run.py} checks the printed tables
against the computed bounds.

\subsection*{Reproducing the two first eigenspaces}
The command \texttt{python3 anc/run.py -{}-full} regenerates the
arithmetic for both levels and verifies the inequalities for the
threshold and first eigenspace. The programs use Python with
assertions enabled, \texttt{python-flint}, NumPy and Numba.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Program & Quantity checked\\
\midrule
\texttt{modular\_weights163.py} & Both determinant signs at $163$\\
\texttt{isolate163.py} & $83$ ordinary traces and the signed $D_9$ trace\\
\texttt{fourier163.py} & Exclusion of $H_{73}$ and enclosure for $H_9$\\
\texttt{independent229.py} & Full trace below $343$ at $229$\\
\texttt{modular\_weights.py} & Both determinant signs at $229$\\
\texttt{parity229.py} & Even trace below $0.549$ at $T=10$\\
\texttt{isolate.py} & $116$ ordinary traces and the odd quotient\\
\texttt{fourier.py} & \eqref{eq:dualcheck}, both tails and the final interval\\
\bottomrule
\end{tabular}
\end{center}
The option \texttt{-{}-extra} also checks the ordinary trace at
$163$ separately and performs both direct Bessel evaluations.
The files \texttt{first163.json}
and \texttt{first229.json} record the respective conclusions of
\cref{thm:163,thm:first}. The file \texttt{arb\_results/summary.csv} retains the full-trace
bounds. The file \texttt{census.csv} gives the final enclosures for
all $61$ primes.

\begin{table}[p]
\caption{Full-cover tests at 43 prime levels. See \cref{tab:more} for the remaining levels.}\label{tab:census}
\centering
\setlength{\tabcolsep}{3.7pt}
\renewcommand{\arraystretch}{1.10}
\footnotesize
\begin{tabular}{@{}rrrrrrrrrl@{}}
\toprule
$p$ & $K$ & $T$ & $\mathcal B_p\!<$ & $w{+}p{-}1$ & $r_-$ & $r^+$ & $t_1$ & $g^+$ & $r_+(p)$\\
\midrule
3 & 1100 & 18.39 & 0.000001 & 2 & 2.023500 & 3.536004 & -- & -- & $(2.023500,\,3.536004)$ \\
5 & 1100 & 20.43 & 0.000001 & 4 & 1.975687 & 2.043745 & 3.26425 & 2.043745 & $(1.975687,\,2.043745)$ \\
7 & 1100 & 21.78 & 0.000001 & 6 & 1.501562 & 1.504188 & -- & -- & $(1.501562,\,1.504188)$ \\
11 & 1100 & 23.58 & 0.000001 & 10 & 1.073187 & 1.074083 & -- & -- & $(1.073187,\,1.074083)$ \\
13 & 4000 & 26.83 & 0.000001 & 12 & 0.969375 & 0.970817 & 1.31473 & 0.970817 & $(0.969375,\,0.970817)$ \\
17 & 1100 & 25.33 & 0.000001 & 16 & 0.893250 & 0.750065 & 0.74988 & 0.894150 & $=t_1$ \\
19 & 4000 & 28.35 & 0.000001 & 18 & 0.766000 & 0.766578 & -- & -- & $(0.766000,\,0.766578)$ \\
23 & 4000 & 29.12 & 0.000005 & 22 & 0.711093 & 0.720832 & -- & -- & $(0.711093,\,0.720832)$ \\
29 & 4000 & 30.04 & 0.000160 & 28 & 0.575625 & 0.579019 & 0.95359 & 0.579009 & $(0.575625,\,0.579009)$ \\
31 & 4000 & 30.31 & 0.000676 & 30 & 0.527656 & 0.533047 & -- & -- & $(0.527656,\,0.533047)$ \\
\addlinespace[2pt]
37 & 4000 & 31.02 & 0.002644 & 36 & 0.448750 & 0.449386 & 0.63039 & 0.449385 & $(0.448750,\,0.449385)$ \\
41 & 4000 & 31.43 & 0.001054 & 40 & 0.518718 & 0.380301 & 0.37767 & 0.538029 & $=t_1$ \\
43 & 4000 & 31.62 & 0.004837 & 42 & 0.460937 & 0.480641 & -- & -- & $(0.460937,\,0.480641)$ \\
47 & 4000 & 31.97 & 0.016485 & 46 & 0.420187 & 0.438232 & -- & -- & $(0.420187,\,0.438232)$ \\
53 & 4000 & 32.45 & 0.126044 & 52 & 0.354250 & 0.369997 & 0.79909 & 0.369992 & $(0.354250,\,0.369992)$ \\
59 & 4000 & 32.88 & 0.169962 & 58 & 0.345250 & 0.369476 & -- & -- & $(0.345250,\,0.369476)$ \\
61 & 4000 & 33.02 & 0.589240 & 60 & 0.303625 & 0.314692 & 0.42868 & 0.314264 & $(0.303625,\,0.314264)$ \\
67 & 4000 & 33.39 & 0.779622 & 66 & 0.295531 & 0.318302 & -- & -- & $(0.295531,\,0.318302)$ \\
71 & 4000 & 33.62 & 1.374676 & 70 & 0.272062 & 0.295416 & -- & -- & $(0.272062,\,0.295416)$ \\
73 & 4000 & 33.74 & 0.319642 & 72 & 0.326750 & 0.232260 & 0.20488 & 0.360554 & $=t_1$ \\
\addlinespace[2pt]
79 & 4000 & 34.05 & 5.161263 & 78 & 0.221625 & 0.249254 & -- & -- & $(0.221625,\,0.249254)$ \\
83 & 4000 & 34.25 & 4.235966 & 82 & 0.224437 & 0.265205 & -- & -- & $(0.224437,\,0.265205)$ \\
89 & 4000 & 34.53 & 3.206957 & 88 & 0.239250 & 0.267039 & 0.22739 & 0.283284 & $=t_1$ \\
97 & 4000 & 34.87 & 9.614211 & 96 & 0.203125 & 0.214992 & 0.16846 & 0.243547 & $=t_1$ \\
101 & 4000 & 35.03 & 8.473700 & 100 & 0.204375 & 0.262794 & 0.52390 & 0.262776 & $(0.204375,\,0.262776)$ \\
103 & 4000 & 35.11 & 38.892441 & 102 & 0.134625 & 0.169382 & -- & -- & $(0.134625,\,0.169382)$ \\
107 & 4000 & 35.26 & 8.333227 & 106 & 0.204750 & 0.270298 & -- & -- & $(0.204750,\,0.270298)$ \\
109 & 4000 & 35.34 & 11.260465 & 108 & 0.190687 & 0.256506 & 0.28228 & 0.255405 & $(0.190687,\,0.255405)$ \\
113 & 4000 & 35.48 & 20.238034 & 112 & 0.166718 & 0.231544 & 0.21379 & 0.234130 & $(0.166718,\,t_1]$ \\
127 & 4070 & 35.99 & 47.747653 & 126 & 0.123906 & 0.209996 & -- & -- & $(0.123906,\,0.209996)$ \\
\addlinespace[2pt]
131 & 3830 & 35.99 & 44.389602 & 130 & 0.130937 & 0.221981 & -- & -- & $(0.130937,\,0.221981)$ \\
137 & 3500 & 35.99 & 55.139036 & 136 & 0.120625 & 0.214233 & 0.19256 & 0.216543 & $(0.120625,\,t_1]$ \\
139 & 3400 & 35.99 & 68.549874 & 138 & 0.105000 & 0.209747 & -- & -- & $(0.105000,\,0.209747)$ \\
149 & 2960 & 35.99 & 104.123153 & 148 & 0.074687 & 0.200681 & 0.38208 & 0.200670 & $(0.074687,\,0.200670)$ \\
151 & 7830 & 37.99 & 146.265528 & 150 & 0.019625 & 0.154863 & -- & -- & $(0.019625,\,0.154863)$ \\
157 & 2660 & 35.98 & 134.687009 & 156 & 0.048250 & 0.198178 & 0.29298 & 0.197779 & $(0.048250,\,0.197779)$ \\
\textbf{163} & 4075 & 36.99 & 200.901120 & 326 & 0.150750 & 0.251359 & -- & -- & $(0.209428,\,0.209429)$ \\
167 & 3882 & 36.99 & 107.349757 & 166 & 0.080781 & 0.211828 & -- & -- & $(0.080781,\,0.211828)$ \\
173 & 3618 & 36.99 & 168.452682 & 172 & 0.017875 & 0.196151 & 0.61101 & 0.196144 & $(0.017875,\,0.196144)$ \\
179 & 3379 & 36.99 & 174.194540 & 178 & 0.017968 & 0.200474 & -- & -- & $(0.017968,\,0.200474)$ \\
\addlinespace[2pt]
181 & 3305 & 36.99 & 179.976811 & 180 & 0.001250 & 0.201023 & 0.21895 & 0.200574 & $(0.001250,\,0.200574)$ \\
199 & 12300 & 39.99 & 193.000071 & 198 & 0.018000 & 0.186505 & -- & -- & $(0.018000,\,0.186505)$ \\
\textbf{229} & 34000 & 42.59 & 336.258284 & 343 & 0.018750 & 0.181521 & 0.57910 & 0.181520 & $(0.112377,\,0.112378)$ \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{0.98\textwidth}\footnotesize
Bold levels have nonzero multiplicity at $1/4$. At those levels the last column uses \cref{thm:163,thm:first}. A dash means that real quadratic induction of the specified type does not apply. At $113$ and $137$, respectively, $t_1<0.213793$ and $t_1<0.192569$. The two closed endpoints are improved in \cref{tab:more}.
\end{minipage}
\end{table}

\clearpage
\section{The prime census by deck representation}\label{sec:more}

The table of modular geodesic weights is independent of the level.
We change the class function on the finite quotient and the scalar part
of each repeated-root weight. This permits a short verification of
all threshold multiplicities and a second set of first-parameter bounds.

\subsection*{Uniform conventions}
Set $a=(p-1)/2$, $c=(p+1)/2$. Let $g_p$ generate $\F_p^\times$ and
let $z$ of trace $b_p$ generate the norm-one torus of order $p+1$.
Use $\chi_j(g_p)=e^{2\pi i j/a}$, $\theta_j(z)=e^{2\pi i j/c}$,
and the rows
\[
 \mathbf1,\quad\mathrm{St},\quad
 P_j\ (1\le j\le\lfloor a/2\rfloor),\qquad
 D_j\ (1\le j\le\lfloor c/2\rfloor).
\]
Their degrees are $1,p,p+1,p-1$. The row of quadratic torus character
counts the two constituents additively. These are the even central-sign
rows of the calculation in \cref{sec:composite}, with indices doubled
in the full-torus conventions there. They also follow from the
arguments of \cref{sec:deck,sec:d163} for the two congruence classes
modulo four. For $p=3$ the group is $A_4$, from its faithful action
on the four lines. The row $D_1$ combines its two nontrivial linear
characters, and $\mathrm{St}$ is the degree-three character.
Here $SU$ is unipotent up to sign. Thus the same formulas apply.
In all cases \eqref{eq:decktrace} uses the actual character values
at $S$ and $SU$ and the prime $p$ in the logarithmic and arithmetic
terms. The proof there depends only on the character table, the
unipotent invariants and the scalar conductors.

For $t^2-4=df^2$ the scalar fraction of $M_t(f)$ in \eqref{eq:deckgeo}
is zero unless $p\mid f$, in which case it is
$M_t(f/p)/M_t(f)$. The common factors $h^+(d)/J$ cancel.
The same rule holds for $t^2+4$ for the signed test below.
At $T=24$ both $2\cosh(12)$ and $2\sinh(12)$ lie in $(162754,162755)$.
For the two signs this requires $162\,752$ and $162\,754$ weights.
The integer procedure of \cref{sec:weights} checks $162\,292$ and
$162\,680$ distinct fields respectively, with errors in class-number
units below $0.000817$ and $0.000410$. The $T=22$ ordinary table is
the corresponding prefix. For every ordinary test the sum of the
row traces with constituent degrees as weights agrees, by interval
overlap, with the independently normalized full trace.

\subsection*{Counting at the threshold}
Write $h=F^2$, with $F=B_1$ except at $251$, where $F=2B_1-B_2$.
Both densities are nonnegative and integrate to one. For the latter,
writing $v=s(1-s)$ gives $12v-30v^2\ge0$ since $0\le v\le1/4$.
Thus $h(i\theta)\ge1$ and $h$ is nonnegative on the real axis.
Each occurrence of an irreducible constituent at or below the threshold
therefore costs at least one unit in its row.

For $p=229,257$ the class characters give one copy in the quadratic
row by Frobenius reciprocity, as in \cref{sec:deck}. For $257$
the trace of $\eps_p^2$ is $1026$, and the class number check above
gives three. More generally a conductor-$p$ form of character $\eta_p$
at any $t_k$ gives one occurrence in the quadratic row. At $193,241$
we subtract one $h(t_1)$ there. The traces of the squared fundamental
units are $12448646853698$ and $20170287114002498$, respectively.

At $163,277$ existence follows from \cite[Table~1 and Remarks~1.3]{BLS20}
and Langlands--Tunnell, as in \cref{sec:mult}. For each of $163,277,349,397$
the cyclic cubic quotient $A_4/V_4$ of the projective representation
ramifies at $p$, its only possible ramified prime, by Minkowski's
discriminant bound. Projective inertia is tame cyclic and therefore
has order three. Conductor exponent one gives a fixed line for
inertia, so the determinant has order three there as well. Hence
the character and its inverse give $P_{(p-1)/6}$ in the projective
indexing of this section.
The representation cannot have a quadratic self-twist, since the
induced projective image would be dihedral. In the ordinary tests
only $P_{27}$ at $163$ and $P_{46}$ at $277$ can accommodate even
one threshold copy. These rows are irreducible. Subtracting one
unit there exhausts the required contribution in each case.

Specifically, use $T=22$ through $229$ and $T=24$ above $229$.
The program \texttt{threshold.py} gives the following bounds
before the threshold subtractions.
\[
\begin{array}{c|cccc}
p&163&229&257&277\\\hline
V&P_{27}&P_{57}&P_{64}&P_{46}\\
\cT_V(h)< &1.024564&1.033907&1.027393&1.027538
\end{array}
\]
All other rows at these four primes are below one. In all $4\,228$
rows over the $61$ primes the largest trace after the specified
subtractions is below $0.995177$, attained in $D_{41}$ at $281$.
No further copy at or below $1/4$ is possible. The two quadratic
constituents that occur have dimensions $115,129$ and the tetrahedral
orbits have dimensions $164,278$.

\subsection*{Bounds above the threshold}
For \cref{tab:more} we use $T=24$ throughout. Make the same
subtractions, also subtracting one $h(t_1)$ in $P_{70}$ at $281$
where the trace of $\eps_p^2$ is $4524401260098$. Write $M$
for the largest remaining row trace. To exclude residual parameters
through $l$ we check $12l<\pi$, $F(l)>0$ and $M<h(l)$.
Indeed the cosine integral for $F$ decreases over this interval.
For $x=12r$ the two transforms, with their continuous values at zero, are
\[
 B_1=3\frac{\sin x-x\cos x}{x^3},\qquad
 B_2=15\frac{(3-x^2)\sin x-3x\cos x}{x^5}.
\]
In the column headed $V$ we exhibit a row with no removed modes
satisfying
\[
 0<\cT_V(r^2B_2^2)<u^2\cT_V(B_2^2),
\]
except for the signed refinement at $241$ below. The weighted average
forces a positive parameter strictly below $u$.
At $193$, $0.104189662<t_1<0.104189663<l$, so the removed copy
is the entire first eigenspace, of dimension $97$. At $241,281$
the upper bounds lie strictly below the removed $t_1$.
Hence $l<r_+(p)<u$ except at $193$, where $r_+(p)=t_1$.

\begin{table}[htbp]
\caption{Deck traces at support $24$. The columns $g_p,b_p$ specify the torus generators. $W$ maximizes the adjusted trace over
the indicated number of rows. The last column identifies
six first deck types and the first induction at $193$.}
\label{tab:more}
\centering\footnotesize
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrrcrrcrrc@{}}
\toprule
$p$ & $g_p$ & $b_p$ & Rows & $W$ & $M<$ & $l$ & $V$ & $u$ & $t_1$ & First\\
\midrule
113 & 3 & 4 & 58 & $P_{25}$ & 0.315002 & 0.19179 & $P_{25}$ & 0.195787 & 0.21379 & $P_{25}$ \\
137 & 3 & 3 & 70 & $P_{11}$ & 0.412317 & 0.16972 & $D_{9}$ & 0.178202 & 0.19256 & -- \\
191 & 19 & 5 & 97 & $D_{17}$ & 0.687341 & 0.11255 & $D_{17}$ & 0.132363 & -- & -- \\
193 & 5 & 3 & 98 & $D_{30}$ & 0.679396 & 0.11423 & $D_{30}$ & 0.130825 & 0.10418 & $t_1$ \\
197 & 2 & 3 & 100 & $P_{31}$ & 0.738569 & 0.10146 & $P_{31}$ & 0.124693 & 0.47121 & $P_{31}$ \\
211 & 2 & 6 & 107 & $D_{52}$ & 0.683705 & 0.11332 & $D_{52}$ & 0.136746 & -- & $D_{52}$ \\
223 & 3 & 3 & 113 & $P_{2}$ & 0.727179 & 0.10397 & $P_{35}$ & 0.140050 & -- & -- \\
227 & 2 & 3 & 115 & $D_{27}$ & 0.880877 & 0.06606 & $D_{27}$ & 0.116588 & -- & -- \\
233 & 3 & 4 & 118 & $D_{43}$ & 0.824052 & 0.08140 & $D_{43}$ & 0.107128 & 0.14621 & $D_{43}$ \\
239 & 7 & 5 & 121 & $P_{3}$ & 0.848867 & 0.07498 & $P_{56}$ & 0.135699 & -- & -- \\
241 & 7 & 5 & 122 & $D_{25}$ & 0.860741 & 0.07177 & $D_{25}$ & 0.083639 & 0.08367 & $D_{25}$ \\
251 & 6 & 9 & 127 & $D_{19}$ & 0.881694 & 0.05796 & $D_{60}$ & 0.138007 & -- & -- \\
257 & 3 & 3 & 130 & $D_{50}$ & 0.690880 & 0.11180 & $D_{50}$ & 0.140081 & 0.45310 & -- \\
263 & 5 & 13 & 133 & $D_{46}$ & 0.939781 & 0.04633 & $D_{46}$ & 0.088068 & -- & -- \\
269 & 2 & 8 & 136 & $D_{25}$ & 0.902964 & 0.05931 & $D_{66}$ & 0.128137 & 0.30800 & -- \\
271 & 6 & 4 & 137 & $P_{33}$ & 0.901982 & 0.05962 & $P_{33}$ & 0.088549 & -- & $P_{33}$ \\
277 & 5 & 3 & 140 & $P_{64}$ & 0.700416 & 0.10976 & $D_{28}$ & 0.143334 & 0.19963 & -- \\
281 & 3 & 4 & 142 & $D_{41}$ & 0.995177 & 0.01295 & $D_{12}$ & 0.107624 & 0.10780 & -- \\
283 & 3 & 3 & 143 & $D_{69}$ & 0.826103 & 0.08088 & $D_{66}$ & 0.111410 & -- & -- \\
293 & 2 & 3 & 148 & $D_{44}$ & 0.942632 & 0.04519 & $P_{14}$ & 0.114744 & 0.55374 & -- \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\textwidth}\footnotesize
The $t_1$ column is truncated to five decimals. A dash in the last
column leaves the type open. At $193$ the lower endpoint $l$ concerns
the spectrum after removing $t_1$. At $241$ the quotient uses the
negative central sign in $D_{25}$.
\end{minipage}
\end{table}

\subsection*{The close comparison at 241}
Here $0.083679880<t_1<0.083679881$. As in \cref{sec:reflection}
let $\iota^2=-1$ modulo $241$. Extend $D_{25}$ to the extended
modular group by reducing a negative-determinant matrix $M$ to
$[\iota M]\in\PSL_2(\F_{241})$. This is a homomorphism since
$\iota^2$ is scalar. In this extension the central involution
$\tau$ acts trivially. Write $\mathcal S$ for the difference
of the traces of central signs $+$ and $-$.

The kernel argument of \cref{prop:signed163} applies because the
translation has no fixed vector and the trace-zero and upper triangular
negative-determinant classes have split noncentral image.
Now repeated roots are possible. For $\Delta=t^2+4=df^2$ let
$M_t^-(f)$ be the total mass of \cref{sec:reflectiontrace} and
let $S_t^-=M_t^-(f/p)$ if $p\mid f$, zero otherwise.
With $\ell=2\operatorname{arsinh}(t/2)$, we obtain
\[
 \mathcal S(h)=\sum_{t\ge1}\frac{2\ell\,g(\ell)}{\sqrt{\Delta}}
 \begin{cases}
 0,&(\Delta/p)=1,\\
 pS_t^--M_t^-(f),&p\mid\Delta,\\
 -2\cos(2\pi\cdot25 k/121)\,M_t^-(f),&(\Delta/p)=-1.
 \end{cases}
\]
In the last case $z^k+z^{-k}=\pm\iota t$ for the generator of
trace $5$, with $k$ taken modulo $121$ up to sign.
The middle line weights the scalar and nontrivial unipotent parts
by $240$ and $-1$. The nonzero scalar masses are
$2,12,10,6,22,16$ at traces $28069,30012,86150,88093,144231,146174$
in that order. These follow by taking the scalar fraction of each
negative-determinant weight. For
\[
 L=150B_2-304B_3+579B_4-490B_5+165B_6,\qquad
 \mathcal T_-=(\cT_{D_{25}}-\mathcal S)/2
\]
the computation in \texttt{d25.py} gives
\[
 62.04841059<\mathcal T_-(r^2 L^2)<62.04841060,\qquad
 8869.83013<\mathcal T_-(L^2)<8869.83014 .
\]
The square root of their ratio is below $0.083639<t_1$.
This is the entry $u$ in the table. The signed calculation
uses the ordinary and reflected traces on the same multiplicity space.

\subsection*{Six further first eigenspaces}
For the six nonquadratic entries in the last column of \cref{tab:more}
we bound every competitor by $C$ and bound $h(u)$ below by $d$.
The inequalities $C<d$ and $M<2d$ imply that the copy forced
in $V$ is unique through $u$. At $241$ the removed induction lies
above $u$. Thus the first eigenspace has the indicated degree.
\[
\begin{array}{c|crrr}
p& V & C & d & m_p(\lambda_+(p))\\\hline
113&P_{25}&0.236634&0.298525&114\\
197&P_{31}&0.573705&0.629298&198\\
211&D_{52}&0.485232&0.570584&210\\
233&D_{43}&0.680366&0.712674&232\\
241&D_{25}&0.745017&0.815088&240\\
271&P_{33}&0.746049&0.794860&272
\end{array}
\]
For $241$ the central sign is negative. The reflection has trace zero
by the split column, giving even and odd dimensions $120$ each.
At the other five levels the table asserts only the deck action.

\begin{proof}[Proof of \cref{thm:census}]
The threshold calculation gives (a) and (b). The union of the two
tables contains all $61$ odd primes through $300$ and their intersection
is $\{113,137\}$. The preceding bounds and \cref{sec:computation}
give (c). In particular the quotients at $113$ and $137$ are below
their respective $t_1$. The five equalities from the first table
and the equality at $193$ give (d), since all $23$ other comparisons
are strict.
\end{proof}

The driver verifies the support-$24$ refinements and the short
threshold and composite proofs. The latter proofs use only the
ordinary modular weights. With \texttt{-{}-extra}, the program
\texttt{composite/compare241.py} evaluates the signed quotient
at $241$ by direct quadrature and polynomial evaluation using
the same class numbers.

\section{Composite levels from 228 to 300}\label{sec:composite}

\begin{proposition}\label[proposition]{prop:228}
For every composite $N$ with $228\le N\le300$, the surface
$\Gamma(N)\backslash\HH$ has no cuspidal eigenvalue in $(0,1/4)$.
\end{proposition}

We use the two bounds in \cite[Theorem~1.1]{BLS20} to remove proper
divisor levels and types with unipotent invariants. For the remaining
types we can work directly with the vector-valued trace formula, without
scattering terms. The following observation explains why the character
of an entire orbit can be used even when its trace exceeds one.

\begin{lemma}[Determinant conjugation]\label[lemma]{lem:detconj}
Let $N\ge 3$. If an irreducible representation of
$G_N=\mathrm{SL}_2(\Z/N\Z)/\{\pm I\}$ occurs in the cuspidal
eigenspace at $0<\lambda<1/4$ on $\Gamma(N)\backslash\HH$, every
conjugate by $\mathrm{GL}_2(\Z/N\Z)$ occurs in the same eigenspace.
\end{lemma}
\begin{proof}
For a prime $\ell\nmid N$ define
\[
 H_\ell F(z)=\ell^{-1/2}\sum_M F(Mz),
 \qquad \det M=\ell,\quad M\equiv\operatorname{diag}(1,\ell)\pmod N,
\]
using integral matrices modulo left multiplication by $\Gamma(N)$.
Write $d_\ell=\operatorname{diag}(1,\ell)\bmod N$.
Given $\gamma\in\mathrm{SL}_2(\Z)$, lift
$d_\ell\gamma d_\ell^{-1}$ modulo $N$ to $\gamma'\in\mathrm{SL}_2(\Z)$.
The substitution $M\mapsto (\gamma')^{-1}M\gamma$ permutes the cosets.
Thus $H_\ell$ carries an irreducible subspace either to zero or to
its conjugate by this determinant class.

As in \cref{sec:mult}, the variable $z=Nw$ identifies the space with
the direct sum over even $\chi\bmod N$ of the spaces at $N^2$ with
nebentypus $\chi$. In this variable the matrices become
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ with
$c\equiv0\pmod{N^2}$ and $a\equiv1\pmod N$, modulo
$\Gamma_0(N^2)\cap\Gamma_1(N)$. This selects one coset in each
$\Gamma_0(N^2)$ orbit of determinant-$\ell$ matrices with $N^2\mid c$.
Indeed $a$ is a unit modulo $N$, and the upper left entry on
$\Gamma_0(N^2)$ maps onto $(\Z/N\Z)^\times$. Dropping the restriction
on $a$ and using any representative introduces the factor $\chi(a)$
in the summand, by the transformation law. Upper triangular representatives
have diagonal $(1,\ell)$ and $0\le b<\ell$, or diagonal $(\ell,1)$
and $b=0$, by integral row reduction. The reducing matrix has lower left
entry divisible by $N^2$ since $a$ is prime to $N$. This is the usual
normalized $T_\ell$ of \cite[\S1.1]{BLS20}. It acts by
$a_f(\ell)$ on the entire oldspace of a normalized newform $f$,
since the degeneracy maps defining that space commute with $T_\ell$
for $\ell\nmid N$.

In a nonzero vector of the proposed irreducible subspace fix one nonzero
newform component $f$. Products of the $H_\ell$ for which $a_f(\ell)\ne0$
leave that component nonzero. These primes generate
$(\Z/N\Z)^\times$ modulo squares. Otherwise some nontrivial quadratic
character $\psi$ modulo $N$ would be trivial on all of them. The Hecke
eigenvalues of $f$ and $f\otimes\psi$ would then agree away from $N$,
so strong multiplicity one would give a self-twist. As in the proof of
\cref{lem:selftwist}, an odd self-twist is impossible and an even one
gives induction of a unitary character of a real quadratic field.
Its archimedean parameters are tempered, contrary to $\lambda<1/4$.
Finally conjugation by a matrix of square determinant is inner after
division by a scalar. This proves the claim.
\end{proof}

For the $60$ composite levels under consideration write
$N=\prod_{p\mid N}q_p$, $q_p=p^{v_p(N)}$.
By the Chinese remainder theorem, a row $R$ is a tensor product
of local sums over conjugation orbits at the $q_p$, retained if the
product of the central signs at $-I$ is $+1$. Its constituents form
one orbit of size $m_R$ equal to the product of the local orbit sizes,
since the determinant classes can be chosen independently. Any type
factoring through a proper divisor level is excluded by
\cite[Theorem~1.1]{BLS20}, because all proper divisors are at most
$150$. If a row has a vector fixed by $U$, every constituent has one,
since the determinant classes have diagonal representatives normalizing
$\langle U\rangle$. Such a vector would give a form on $\Gamma_1(N)$,
again excluded by the same theorem.

\subsection*{Character computation at small prime powers}
For $q\in\{2,3,4,8,9,16\}$ the following procedure in
\texttt{morelocal.py} uses only the multiplication table of
$J=\mathrm{SL}_2(\Z/q\Z)$. It recovers exact multiplicities of
roots of unity before evaluating any character by interval arithmetic.
Put $n=|J|$ and $P=331777$. The program checks primality,
$n\mid P-1$, and that $5$ generates $\F_P^\times$.
Reduce the cyclotomic integers by sending $e^{2\pi i/n}$ to
$5^{(P-1)/n}$. Denominators prime to $P$ are allowed.

For each irreducible character $\chi$ of degree $d$, put $v=\chi/d$.
These vectors remain a basis of class functions after reduction, by
orthogonality using the pairing $\sum_{x\in J}v(x)w(x^{-1})$.
Indeed the diagonal entries $n/d^2$ are nonzero modulo $P$.
By Schur's lemma every operator
\[
 (Bv)(x)=\sum_{y\in J}a_{[y]}v(xy),
\]
with coefficients depending only on the conjugacy class $[y]$, is
diagonal in this basis. The calculation enumerates the classes,
chooses coefficients and checks that $B$ has as many distinct roots of
its characteristic polynomial in $\F_P$ as there are classes.
Thus its eigenvectors normalized at the identity give precisely the
reduced $v$. The pairing recovers $d^2$ uniquely since $d^2\le n<P$.
For $q=p^e$ we omit characters trivial on the kernel of reduction to
$p^{e-1}$ by averaging over that kernel. This test is exact in $\F_P$
because the invariant dimension is either $0$ or $d$.
Conjugation by $\operatorname{diag}(u,1)$ for all units $u$ gives the
full orbit of each remaining character.

Let $C$ be an orbit sum. For $x$ of order $h$ the finite Fourier
transform of $C(x^j)$ recovers the multiplicities of the $h$th roots
of unity as eigenvalues of $x$, initially modulo $P$. The integers
between $0$ and $P-1$ so obtained are the actual multiplicities,
since $C(1)\le n<P$. For equal multiplicities at roots of equal
order the trace is a rational integer and we take the centered residue
($2n<P$). Otherwise the code checks symmetry under inversion and
sums cosines with these multiplicities.

To evaluate $C$ on a determinant-one integral matrix $M$ of trace $t$,
let $b$ be the gcd of $q$ and the content of $Q_M$. Then
$M=rI+bB$ with $0\le r<b$. The congruences
\[
  2r\equiv t\pmod b,\qquad r^2-rt+1\equiv0\pmod{b^2}
\]
determine $r$ uniquely. Indeed, if $r+u$ is also a solution,
$b\mid2u$. The only possible other residue is $u=b/2$ for even
$b$. But $u(2r-t)+u^2$ would then be congruent to $b^2/4$ modulo
$b^2/2$, a contradiction.
If $b=q$ the reduction is scalar. Otherwise $B$ is nonscalar modulo
$p$, so some vector $v$ and $Bv$ form a basis modulo $q/b$.
Indeed if every line over $\F_p$ were invariant the reduction would be
scalar. In this basis the matrix of $B$ is the companion matrix
determined by its trace and determinant. Lifting the basis modulo $q$
shows that $M$ is similar to
\[
 \begin{pmatrix}r&(rt-r^2-1)/b\\ b&t-r\end{pmatrix}\pmod q .
\]
Consequently $t\bmod bq$ and $b$ suffice for the lookup.

\subsection*{Character computation at larger prime powers}
For the remaining nine prime powers
\[
 q=p^e\in\{25,27,32,49,121,125,243,256,289\}
\]
we use functions on $J=\mathrm{SL}_2(\Z/q\Z)$ invariant under
$\mathrm{GL}_2(\Z/q\Z)$ conjugation. Write $n=|J|$.
For $M=rI+bB$ as above put $k=q/b$. When $b=1$ the similarity
class is determined by $t\bmod q$. Otherwise use the triple
$(b,r,\det B\bmod k)$. Indeed $r^2\equiv1\pmod b$, so $r$ is a
unit and
\[
 r\operatorname{tr}B\equiv (1-r^2)/b-b\det B\pmod k .
\]
The companion matrix argument applies when $k>1$, and $k=1$ gives
a scalar. Every such triple occurs by taking $B$ in companion form.
In particular inversion preserves each class. For integral lifts the
lookup uses only $t\bmod bq$, since
$\det B=(r^2-rt+1)/b^2$. The same two congruences for $r$ are checked.

The orbit sums $C$ of irreducible characters form a basis of these
functions. If an orbit has size $m$ and constituent degree $d$, its
normalized row $v=C/(md)$ satisfies
\[
 \sum_{x\in J} v(x)^2=\frac{n}{md^2}.
\]
Use the same reduction and diagonalization as for small powers,
with a prime $P>2n$, $n\mid P-1$, and a primitive root checked
separately for each $q$. The convolution coefficients are constant
on similarity classes, so the eigenvalue is constant on each orbit.
The code \texttt{class\_matrices.py} enumerates each primitive first column
and solves the determinant equation for one remaining entry, the
other ranging freely. It sums the convolution coefficients in
signed $64$-bit integers, with absolute sum at most
$n(P-1)<47\cdot10^6\cdot330\cdot10^6$.
The program \texttt{biglocal.py} checks that all eigenvalues are
distinct and verifies the eigenvectors and their normalization.
Thus $D=md^2$ is recovered exactly from the pairing since $D\le n$.
Averaging over the kernel of reduction to $q/p$ removes the old rows.

The unit square classes act on the irreducibles, so $m\in\{1,2\}$
for odd $p$ and $m\in\{1,2,4\}$ for $p=2$. A nonsquare $D$ forces
$m=2$. For a square $D$ at $p=2$, apply Fourier inversion on cyclic
subgroups to $2\sqrt D\,v$. This is $2C$ for $m=1$ and $C$ for $m=4$,
so its degree is less than $P$ and any odd eigenvalue multiplicity
forces $m=4$. Taking $m=1$ elsewhere among these ambiguous rows gives
a lower bound for the number of irreducibles.

To check equality, count conjugacy classes in $J$ independently.
Each similarity class splits into as many $J$-classes as the index of
the determinant image of the invertible centralizer. For $k=1$ this
index is one. For $k>1$ commuting with $M$ means commuting with $B$
modulo $k$. Cyclicity gives precisely the matrices $aI+cB$ there,
and every invertible such matrix lifts. The determinant image contains
all squares. Thus for powers of two it suffices to enumerate the odd
values of $a^2+ac\operatorname{tr}B+c^2\det B$ modulo $\min(k,8)$,
since every unit congruent to $1$ modulo $8$ is a square.
Subtracting the class count at $q/2$ gives $92$ and $736$
new irreducibles at $32$ and $256$, respectively. These equal the
lower bounds from the Fourier calculation, so all orbit sizes are
exact. The numbers of orbits of sizes $1,2,4$ are $(20,20,8)$ and
$(160,160,64)$, respectively.

\subsection*{Prime factors of exponent one}
For $p\ge5$ use \eqref{eq:decktable} with degrees $1,p,p+1,p-1$, now on
$\mathrm{SL}_2(\F_p)$. On generators of the full split and nonsplit
tori take the characters with values $e^{2\pi i j/(p-1)}$ for $P_j$
($1\le j\le(p-1)/2$) and $e^{2\pi i j/(p+1)}$ for $D_j$
($1\le j\le(p+1)/2$), respectively. The code checks the generator
orders by powering. At the negative of a matrix, multiply the
corresponding value by $(-1)^j$, with sign $+1$ for the trivial
and Steinberg rows. We verify that the last row in each family
is one orbit of size two, and all other rows are singletons.

The double coset argument of \cref{sec:deck} applies to $P_j$.
At $j=(p-1)/2$ the quadratic determinant matrix of that section
has trace zero and square $\eta_p(-1)pI$, by row orthogonality
and its transpose symmetry. Its two eigenspaces have degree
$(p+1)/2$ and are interchanged by a nonsquare determinant, since
acting on line representatives multiplies the determinant pairing
by its quadratic character. For $D_j$ use the virtual character
of \cref{sec:deck}, inducing two additive characters (one from each
square class of nonzero frequencies) from $\{\pm I\}\mathcal U$
with central sign $(-1)^j$, and subtracting induction from the full
nonsplit torus. The same centralizer calculation gives the stated
values. For equal central signs the inner product of $D_j,D_k$ is
$\mathbf1_{j=k}+\mathbf1_{j+k=p+1}$ by torus orthogonality,
and for opposite signs it is zero. Indeed in the equal-sign case
the central and noncentral unipotent contributions total $4/(p+1)$,
precisely the two omitted central terms of the torus sum.

The rows $D_j$ for $j<(p+1)/2$ are irreducible by norm and degree.
Averaging over $\mathcal U$ gives zero, so they are distinct from
all Borel constituents by Frobenius reciprocity.
For $D_{(p+1)/2}$ the virtual $\mathcal U$-invariant character on
the diagonal torus vanishes identically, by averaging the split and
unipotent columns. Hence it is orthogonal to every Borel induction.
It is orthogonal to the trivial character directly from the induction
formula, hence also to Steinberg. The two constituents of $P_{(p-1)/2}$
have central sign opposite to that of $D_{(p+1)/2}$.

Subtracting the known squared degrees from $p(p^2-1)$ leaves
$(p-1)^2/2$. The virtual character $D_{(p+1)/2}$ has squared norm two
and degree $p-1$. Consequently it is the sum of two irreducibles
of degree $(p-1)/2$, by equality in $(a+b)^2\le2(a^2+b^2)$
for the two signed degrees. Each restricts to the nonzero additive
characters of one square class, since diagonal conjugation permutes
these characters and no invariant occurs. A nonsquare determinant
interchanges the two. This proves completeness. We omit the trivial
row when forming the full-level tensors.

\subsection*{Trace bound}
For each row $R$ without $U$-invariants let $c_R$ be its character.
The proof of \cref{prop:decktrace} for a representation without
$U$-invariants gives
\[
 \cT_R(h)=(\dim R)I(g)+c_R(S)E_2(g)+c_R(SU)E_3(g)
    +H_R(g)-g(0)\log|\det(1-R(U))|.
\]
All its character values are real. To evaluate the last term put
$b(q)=\frac qN\sum_{0\le k<N/q}c_R(U^{qk})$ for $q\mid N$.
This counts the eigenvalues of $R(U)$ of order dividing $q$.
Conjugation by units permutes the primitive roots of any given order
transitively. Evaluating their cyclotomic polynomials at one yields
\[
 \log|\det(1-R(U))|=
 \sum_{\substack{\ell^a\mid N,\ a\ge1\\ \ell\ \mathrm{prime}}}
 \frac{b(\ell^a)-b(\ell^{a-1})}{\varphi(\ell^a)}\log\ell.
\]

For $H_R$ use the modular weights of \eqref{eq:deckgeo}.
At trace $t$ write $t^2-4=df^2$ as there. The mass of classes with
content divisible by $b\mid N$ is $M_t(f/b)$ when $b\mid f$ and
zero otherwise, by the divisor sum for the class numbers.
At each prime take successive differences of these nested masses,
keeping the last mass for the maximal exponent in $N$.
The ratios to $M_t(f)$ factor over the primes dividing $N$ by multiplicativity.
Thus we obtain the mass for each exact gcd of the content with $N$.
It is weighted by $c_R(M)$, which is determined by $t$ and that gcd
by the local tables. This replaces $W_V(t)$ in \eqref{eq:deckgeo}.

\subsection*{Locating threshold forms by Hecke operators}

Three levels require a further step. We give the argument without
having to identify the local characters of the known forms. For $N$
in the first column let $M$ denote the indicated conductor. The
ordinary trace calculation has exactly one full-level row without
$U$-invariants for which $\cT_R(B_1^2)/m_R\ge1$, with the following
orbit size and strict upper bound at $T=24$.
\[
\begin{array}{rrrr}
\toprule
N&M&m_R&\cT_R(B_1^2)/m_R\ \text{below}\\
\midrule
248&1984=2^6\cdot31&2&1.003705\\
282&282^2&2&1.002225\\
285&285^2&1&1.013890\\
\bottomrule
\end{array}
\]
Suppose that at $M$ we have a twist-minimal cuspidal newform $f$
of eigenvalue $1/4$ with nebentypus of conductor dividing $N$,
and that $f$ admits no nontrivial quadratic self-twist.
The last condition holds for a form attached to an
irreducible Artin representation with projective image $A_4$ or $S_4$.
Indeed a quadratic self-twist would also fix the Artin representation
by Chebotarev and character theory. An intertwiner for that twist
has scalar square and is nonscalar by irreducibility and the
nontriviality of the twist. Its two eigenlines would be permuted
by the representation, forcing the projective image into the
normalizer of a torus, which contains neither group.

Since $M\mid N^2$, the function $F(z)=f(z/N)$ belongs to the
cuspidal space for $\Gamma(N)$. Let $W$ be the linear span of its
deck translates. We show that every newform component $g$ of $W$
in the decomposition at $N^2$ is a Dirichlet twist of $f$.
Write $D(\gamma)$ for pullback by $\gamma^{-1}$ and, for a
unit $u$ modulo $N$, put $J_u=D(\operatorname{diag}(u,u^{-1}))$.
On the component of $g$ it acts by $\chi_g(u)$, since in the $w$
coordinate the inverse lift has lower right entry $u\bmod N$.
Give $H_\ell$ residue $\ell$ and $J_u$ residue $u^2$. For either
operator $A$ of residue $v$, the relation is
\[
 D(\gamma)A=A D(d_v\gamma d_v^{-1}),\qquad d_v=\operatorname{diag}(1,v).
\]
For $H_\ell$ this is the coset substitution above. For $J_u$ it
follows from $d_{u^2}=u\operatorname{diag}(u^{-1},u)$.
A product with total residue one commutes with the deck action,
so its eigenvalue on $F$ is its eigenvalue on all of $W$.

Taking powers shows that $a_g(\ell)$ and $a_f(\ell)$ vanish at
the same primes away from $N$. On all remaining generators,
including $J_u$, the ratios of the eigenvalues for $g$ and $f$
respect every multiplicative relation among their residues.
Indeed each ratio raised to the order of its residue equals one,
so negative exponents may be replaced by nonnegative ones.
These ratios give a character on a subgroup of $(\Z/N\Z)^\times$.
Extend it to a character $\psi$ on the whole group, using the
extension property of characters of finite abelian groups. Then
\[
 a_g(\ell)=\psi(\ell)a_f(\ell),\qquad
 \chi_g(u)=\psi(u)^2\chi_f(u).
\]
Thus both coefficients of the unramified Euler polynomials agree
for $g$ and $f\otimes\psi$. Strong multiplicity one identifies them.
As $f$ is twist-minimal, the conductor formula immediately preceding
\cite[Lemma~1.4]{BLS20} gives $M\mid\operatorname{cond}(g)$.
Consequently $W$ contains no vector fixed by $U$, since this would
give a form on $\Gamma_1(N)$ with newform components of conductor
dividing $N<M$. Nor can a constituent descend to a proper divisor
$d$ of $N$, since that would give a component of conductor dividing
$d^2$, whereas $M\nmid d^2$ in each case. These statements use
the same oldform decomposition as in \cref{sec:mult}. In the
variable $z=Nw$ the $\Gamma_1(N)$ forms become oldforms by dilation
by $N$, and the forms at principal level $d$ by dilation by $N/d$
after passage to level $d^2$.

Pick any constituent of $W$. The proof of \cref{lem:detconj}
applies to it also at this eigenvalue, because each of its newform
components is a twist of $f$ and has no quadratic self-twist.
Thus every member of its orbit occurs at $1/4$, contributing at
least $m_R B_1(0)^2=m_R$ to the trace of that row. The row must
be the unique one singled out above. An exceptional eigenvalue there
would contribute at least another $m_R$, contradicting the strict
upper bound. This proves the exclusion as soon as the stated
threshold forms are supplied.

\subsection*{The form of conductor 1984}
The unstarred tetrahedral entry $1984$ in
\cite[Table~1 and Remarks~1.3]{BLS20} supplies an even irreducible
Artin representation $\rho$ of minimal conductor in its twist class.
Langlands--Tunnell gives its cuspidal form of eigenvalue $1/4$,
and twisting preserves the correspondence by comparison away from
the ramified primes. It remains to check that the conductor of
$\det\rho$ divides $8\cdot31$.

At $31$ the Artin exponent one gives a tame inertia action with a
fixed line, hence determinant exponent one. At $2$, suppose first
that the local representation is reducible. It is then the sum
of two characters. By local class field theory their ratio on
inertia factors through $\Z_2^\times$, a pro-$2$ group. Its image
is cyclic in $A_4$ and so has order at most two. It is therefore
trivial on $1+8\Z_2$, since these units are squares.
A Dirichlet twist of $2$-power conductor cancelling the first
character on inertia leaves the second of conductor exponent at
most three. Such a twist exists by the identification of finite
characters of $\Z_2^\times$ with characters modulo powers of two.
It changes no odd conductor exponent, contradicting minimality since
$a_2(\rho)=6$. Thus $\rho$ is locally irreducible at $2$.
Every ramification group is normal in the local Galois group, so
its invariant subspace has dimension zero or two. For each group
the codimension of the invariants of the determinant is therefore
at most half the corresponding codimension for $\rho$. Summing
with the Artin conductor weights gives
$a_2(\det\rho)\le a_2(\rho)/2=3$, as required.

\subsection*{Octahedral contributions at 282 and 285}
\begin{lemma}\label[lemma]{lem:octahedral}
For $N=282,285$ there is a normalized, twist-minimal, weight-zero
cuspidal Maass newform $f_N$ of eigenvalue $1/4$, conductor $N^2$
and nebentypus of conductor dividing $N$. It has no nontrivial
Dirichlet self-twist. Its $\varphi(N)$ twists by characters modulo $N$
are distinct normalized newforms with the same conductor and
eigenvalue, each with character of conductor dividing $N$ and
coefficients zero at indices not coprime to $N$.
\end{lemma}
\begin{proof}
Use the quartics
\[
 F=X^4+X^3-29X^2+3X+150,\qquad
 G=X^4+2X^3-27X^2+29X+25
\]
for $282$ and $285$, respectively. Their polynomial discriminants are
$2^2\,3^3\,47^3$ and $3^3\,5^2\,19^3$. Their signs alternate on
$(-6,-5,-2,7/2,4)$ and $(-7,-6,0,5/2,3)$, respectively, so both
splitting fields are totally real. Here are the local checks, with
$a$ the indicated repeated root.
\[
\begin{array}{ccccr}
\toprule
 P & p & P\bmod p & a & P(a)/p\\
\midrule
 F&2 &X(X+1)^3 &-1 &59\\
 F&3 &X^2(X-1)^2 &0 &50\\
 F&47 &(X+12)^4 &-12 &318\\
 G&3 &(X-1)^4 &1 &10\\
 G&5 &X(X-1)^3 &1 &6\\
 G&19 &(X-9)^4 &9 &322\\
\bottomrule
\end{array}
\]
Each last entry is a $p$-adic unit. Hensel factorization separates
the cluster at $a$ from all other residue classes. Translating by $a$
makes its monic factor Eisenstein, since the complementary factor is
a unit at $a$. For $F$ at $3$ the second pair is unramified quadratic,
as $F(1+3Y)/9$ is integral and reduces to $Y^2-Y+2$, irreducible
and separable modulo $3$. Thus the ramified indices in table order
are $3,2,4,4,3,4$, all prime to the residue characteristic. The
splitting fields are tame there since composita of tame extensions
are tame, and are unramified outside the displayed primes.
A generator of inertia acts as one cycle of the indicated length
and fixes the remaining roots. Each Galois group contains a $3$-cycle
and a $4$-cycle, hence is $S_4$ since its order is divisible by $12$
and the unique subgroup of index two is $A_4$.

Embed $S_4$ as the octahedral subgroup of $\mathrm{PGL}_2(\mathbb C)$.
Every ramified decomposition group has noncyclic projective image.
Indeed at inertia order $e>2$ one has $p\equiv-1\bmod e$, so Frobenius
acts by nontrivial inversion. At $3$ for $F$ the ramified and
unramified quadratic pairs give the Klein four group generated by two
disjoint transpositions. Here the distinction between cyclic and
noncyclic decomposition is essential.

For clarity, at each such prime we can lift the local projective
representation tamely. Diagonalize a tame inertia generator with
eigenvalue ratio $\zeta$ of order $e$. Frobenius interchanges the
two lines, also for $e=2$ since the Klein group cannot be contained
in a diagonal torus. Choose $\alpha$ with $\alpha^{1-p}=\zeta$.
Then $\alpha^{p^2-1}=1$. Lift inertia by
$\operatorname{diag}(\alpha,\alpha^p)$ and Frobenius by an
antidiagonal representative scaled to square to the identity.
These matrices satisfy the tame Frobenius relation and generate a
finite group. Elsewhere take unramified lifts. Tate's lifting theorem
\cite[Theorem~3.1 and Proposition~3.3]{BG09} gives a global lift $\rho$ with these inertia
restrictions. Its projective image is $S_4$, so it is irreducible,
and complex conjugation acts by a scalar $\pm I$, so it is even.

Locally at every $p\mid N$ any lift with finite image is irreducible,
since a reducible finite subgroup is diagonalizable in a common basis
in dimension two if it preserves a line, and then its projective
image is cyclic. The inertia invariants are stable under the
decomposition group and hence vanish, since inertia is projectively
nontrivial. Thus the local Artin conductor exponent is at least two
for every twist and is exactly two for our tame lift and its twists
modulo $N$. The determinant is at most tamely ramified, so its conductor
divides $N$. All corresponding local Artin $L$-factors at $p\mid N$
are $1$.

Apply Langlands--Tunnell \cite{Lan80oct,Tun81} to $\rho$ and its
Dirichlet twists. Their images are solvable, being scalar extensions
of $S_4$. The cuspidal representations have matching finite Euler
factors and archimedean factors \cite[Proposition~9]{Martin15oct}.
Comparison of the functional equations, also for the duals, gives
equality of conductors. The central character is the determinant by
the unramified correspondence. The real factor
$\Gamma_{\mathbb R}(s+\delta)^2$ for scalar $(-1)^\delta I$ gives
weight zero and spectral parameter zero. Thus the normalized newforms
have the asserted conductor properties, and their coefficients at
indices divisible by any $p\mid N$ vanish. Compatibility with twisting
follows by strong multiplicity one away from the ramified primes.

Finally a self-twist by $\psi$ yields $\rho\simeq\rho\otimes\psi$
by Chebotarev and equality of characters. The determinant gives
$\psi^2=1$, and comparison of traces on the kernel of the projective
representation makes $\psi$ trivial on that kernel. The only possible
nontrivial character left is the sign on $S_4$. It is negative on a
$4$-cycle, whose lifts have nonzero trace since their eigenvalue ratio
has order four. This excludes the last possibility.
\end{proof}

\subsection*{Exclusion on every remaining row}
\begin{proof}[Proof of \cref{prop:228}]
Take $h=B_1^2$ with $T=22$ for $N\le240$ and $T=24$ thereafter.
The density $6s(1-s)$ gives $h(i\theta)\ge1$ for real $\theta$,
and $h\ge0$ on the real axis. We use the positive-determinant
weights through $t=59874$ and $t=162754$, respectively.
For each full-level orbit without $U$-invariants set
\[
 A_R=\cT_R(h)/m_R-\delta_R ,
\]
where $\delta_R=1$ in the three rows singled out above and is
zero elsewhere. At those rows the preceding constructions supply
at least one copy of each constituent at $1/4$. Their total
dimensions are $128,92,144$ at $248,282,285$, respectively.
The subtractions are therefore valid. In fact the upper bounds
there also rule out any additional copy in those rows, since
$m_R\le2$ and each copy costs one.

The calculation in \texttt{composite/extensions.py} groups geodesics by
their local similarity classes, applies the moments of \cref{sec:deck}
and checks the sum of squared constituent dimensions by inclusion-exclusion
of proper divisor levels. The table groups the $60$ composite levels
into blocks of ten. The second column counts the rows covered by
$\Gamma_1(N)$, and the third counts the remaining rows. The last
columns give the level of the largest residual in each block and a
strict upper bound on that residual.
\[
\begin{array}{rrrrr}
\toprule
 N&U\text{-invariants}&\text{Rows tested}&N_{\max}&\max A_R\ \text{below}\\
\midrule
228\text{--}240&248&1522&237&0.924832\\
242\text{--}252&294&1381&245&0.929513\\
253\text{--}264&295&1523&254&0.892621\\
265\text{--}276&299&1587&274&0.883634\\
278\text{--}289&329&1680&286&0.977882\\
290\text{--}300&342&1685&299&0.930064\\
\midrule
\text{Total}&1807&9378&&0.977882\\
\bottomrule
\end{array}
\]
The largest residual lies in $(0.977881,0.977882)$.
By \cref{lem:detconj}, an exceptional eigenvalue would contribute
at least $m_R$ to its row in addition to any subtracted contribution.
It would force $A_R\ge1$, contradicting these inequalities.
\end{proof}

For the exclusion through $300$, the driver regenerates the ordinary
geodesic weights and the finite convolutions. It checks the prime
thresholds, the quartic data and the composite rows. The per-level bounds are in
\texttt{composite/bounds.csv}. The verification uses the mathematical
inputs above, including the two ranges in \cite[Theorem~1.1]{BLS20}.
It requires neither the reflection weights nor the high-precision
Fourier certificates.

\section{Extending the range}\label{sec:extend}

We keep the ordinary table through trace $162754$ and use the
longer pair of tables at $T=51/2$ where needed. The latter are
verified by the method of \cref{sec:weights}. For determinants
$+1$ and $-1$ the numbers of fundamental discriminants are $343888$
and $344458$, respectively. The error bounds in class-number units
are below $0.001628$ and $0.000818$. These calculations use no
rounding of the resulting rational masses.

\subsection*{The 33 primes between 300 and 500}\label{sec:primes500}
\begin{proposition}\label[proposition]{prop:primes500}
For every prime $300<p<500$ the principal surface has no cuspidal
eigenvalue in $(0,1/4)$. Its multiplicity at $1/4$ is $p+1$ for
$p=349,397,401$ and zero otherwise.
\end{proposition}

Use the generators and rows of \cref{sec:more} at $T=51/2$.
Both $2\cosh(T/2)$ and $2\sinh(T/2)$ lie in $(344551,344552)$.
Start with $h=B_1^2$. For $p\equiv1\pmod4$ the check of
\cref{sec:computation} gives $h_p=1$ except at $401$, where
$\operatorname{tr}(\eps_p^2)=1602$ and $h_p=5$.
In the quadratic row subtract
\[
 (h_p-1)/2+h_p\big(h(t_1)+h(t_2)\big).
\]
Indeed Frobenius reciprocity places all these copies there as in
\cref{sec:more}. At $401$ the two threshold copies have dimension
$201$ each. At $349$ and $397$ use the tetrahedral forms in
\cite[Table~1 and Remarks~1.3]{BLS20}. The argument for $277$ in
\cref{sec:more} gives a threshold copy in a nonquadratic principal
series at each level. The tests below leave room only in $P_{58}$
and $P_{66}$ respectively. Each of these rows has ordinary trace
strictly between one and two, so subtracting one exhausts the copy.

\smallskip\noindent\textit{Reflection.}
For the 30 rows listed in \texttt{primes500.csv} use both halves
$(\cT_V\pm\mathcal S_V)/2$. Here $\mathcal S_{P_j}$ is
\eqref{eq:reflect} with $\chi_j$ in place of $\chi_{56}$,
counting parity on the character space. In the repeated-root term
$\chi_j(t/2)=(-1)^j$, since $(t/2)^2=-1$ in $\F_p$.
For $\mathrm{St}$ we need only $p=359,479$, both $3\bmod4$. Then
\[
 \mathcal S_{\mathrm{St}}=
 \sum_{t\ge1}\frac{2\ell\,g(\ell)}{\sqrt{\Delta}}
 M_t^-(f)\left(\frac{\Delta}{p}\right)
 -D^{(1)}(g)+(\log\pi+\tfrac12\log2-\log p)g(0)+2Q_1(g),
 \qquad \Delta=t^2+4 .
\]
Indeed the $\Gamma_0(p)$ space of trivial character counts the
trivial and Steinberg rows by the action on the lines, equivariantly
for reflection. Subtract level one in \cite[(2.26)]{BLS20}. The
constants cancel, the $h(0)$ terms vanish, and the difference of
the prime sums retains just the indicated powers prime to $p$.
On the geometric side the number of fixed lines minus one is the
Legendre symbol, since $\Delta$ never vanishes modulo $p$.

For $D_j$ and $p\equiv3\pmod4$ use \eqref{eq:signed163} with
$p+1$ in place of $164$. For $p\equiv1\pmod4$ multiply the negative
determinant matrix by $i\in\F_p$ with $i^2=-1$, as at $241$.
The proof of \cref{prop:signed163} applies because trace-zero and
upper triangular matrices are split and the character vanishes on them.
In the sum with factor $2\ell\,g(\ell)/\sqrt\Delta$, use
$-2M_t^-(f)\cos(2\pi jk/c)$ at a nonsplit matrix, where
$z^k+z^{-k}=it$ and $c=(p+1)/2$. At a repeated root use
$pS_t^--M_t^-(f)$ by the scalar and unipotent character values.
These tests only split irreducible rows.

\smallskip\noindent\textit{Six replacements.}
Use $h=F^2$ in the six indicated rows, with
$F=3B_1-3B_2+B_3$ for the five $D$ rows and
$F=2B_1-\tfrac72 B_2+\tfrac92 B_3-2B_4$ for $P_{86}$.
After division by $v=s(1-s)$ the densities are respectively
$18-90v+140v^2$ and $12-105v+630v^2-1260v^3$.
Each decreases to a positive value on $[0,1/4]$, the second having
derivative $-105(1-6v)^2$. Thus both densities are nonnegative
and have integral one. As before every occurrence at or below the
threshold costs at least one in the corresponding trace.
\[
\begin{array}{c|rrrrrr}
p&383&421&439&457&479&499\\
V&D_{17}&D_{29}&P_{86}&D_{78}&D_1&D_{77}\\\hline
\max_{\pm}(\cT_V\pm\mathcal S_V)/2<&
0.993109&0.977395&0.999375&0.812770&0.994305&0.802145
\end{array}
\]
The program \texttt{primes500.py} checks all $6\,680$ ordinary
rows, the indicated splits and the agreement of each ordinary
dimension-weighted sum with the full trace. All adjusted traces are
below one except for the odd character space of $P_{120}$ at $491$,
where the trace is below $1.366$.

\smallskip\noindent\textit{The last odd character space.}
It lies in the $\Gamma_1(491)$ space, so strict exclusion follows
from \cite[Theorem~1.1]{BLS20}. A threshold space here would be
one-dimensional by the last trace bound. Apply
\eqref{eq:lineexpansion}--\eqref{eq:lineidentities} with
$p=491$, $\chi=\chi_{120}$, $r=0$, $Y=39/50$. Use the same row
scaling and order as in \cref{sec:fourier}, with $d=1,\ldots,245$
and shifts $(2j+1-13)/26$ for $0\le j<13$ in the first identity,
and shifts $11(2j+1)/880$ for $0\le j<44$ in the second.
Truncate after $2455$ terms for $f$ and $12$ for $f^*$.
The strip and truncation bounds of \cref{sec:fourier} with spacing
$1/12$, endpoint $10$ and Bessel arguments above $0.009$ give error
below $10^{-26}$ for each $K_0$.
Multiply the rows by the successive complex integer pairs in
\texttt{odd491.tsv} divided by $10^{16}$ and add without conjugating.
The program \texttt{odd491.py} verifies that the absolute coefficient
of $a_1$ exceeds $0.001818$, while the sum for the other retained
coefficients weighted by $\sigma_1(n)/\sqrt n$ is below
$1.974\cdot10^{-6}$ and the combined Fourier tail is below
$1.557\cdot10^{-7}$. This contradicts $a_1=1$ and proves
\cref{prop:primes500}.

\subsection*{The next 81 composite levels}
\begin{proposition}\label[proposition]{prop:397}
No composite level $301\le N\le397$ has a cuspidal eigenvalue
in $(0,1/4)$ on $\Gamma(N)\backslash\HH$.
\end{proposition}

All proper divisors are at most $198$. As in \cref{sec:composite},
\cite[Theorem~1.1]{BLS20} removes the old levels and the
$3224$ full-level rows with $U$-invariants. In this range the
larger prime powers added to the local computation are
\[
 64,81,128,169,343,361.
\]
The bound on the integer convolutions in \cref{sec:composite}
includes these moduli. At $64$ and $128$ the orbit counts for sizes
$1,2,4$ are $(40,40,16)$ and $(80,80,32)$. Their weighted totals
$184,368$ agree with the independent class counts.

For the first pass take $h=B_1^2$ at $T=24$. The program
\texttt{composite/sweep.py} evaluates the ordinary trace on every
remaining row. For clarity we give the equivalent summation order
used here. Let $c_p(t,j)$ be the local character at trace $t$ and
content valuation truncated to $j\le v_p(N)$, and put $c_p(t,-1)=0$.
At trace $t$ replace the character-weighted mass by
\[
 \sum_{b\mid\gcd(f,N)} M_t(f/b)
 \prod_{p\mid N}\big(c_p(t,v_p(b))-c_p(t,v_p(b)-1)\big).
\]
Indeed, a single class of content $u$ contributes the terms with
$b\mid\gcd(u,N)$. Telescoping at each prime gives its character.
For fixed $b$ the computation groups the weights by $t\bmod bN$.
This suffices by the companion matrix calculation. For $b\mid N$
one has $b\mid f$ exactly when $(t^2-4)/b^2$ is integral and
congruent to $0$ or $1$ modulo four.

Of $16394$ tested rows, $16369$ give $\cT_R(h)/m_R<0.997$.
Exactly $25$ exceed one. At each of $321$ and $366$ only one row
exceeds one. The data before subtraction are
\[
\begin{array}{rrrrr}
\toprule
N&\dim R&m_R&\text{conductor}&\cT_R(h)/m_R\ \text{below}\\
\midrule
321&212&1&103041&1.107091\\
366&248&2&549&1.006293\\
\bottomrule
\end{array}
\]
We first justify subtracting one from both normalized traces.

\subsection*{The octahedral form at 321}

The same construction works for $N=321$ with
\[
 P=X^4+X^3-120X^2-341X-242.
\]
Its discriminant is $321^3\cdot11^2$ and the signs alternate on
$(-10,-9,-3/2,-1,12)$. At $3$ and $107$ it reduces to $(X+1)^4$
and $(X+27)^4$, respectively. The quotients $P(-1)/3=-7$ and
$P(-27)/107=4049$ are units at the corresponding primes. The translated
polynomials are Eisenstein, so inertia acts by a $4$-cycle at each of
these primes and Frobenius acts by inversion. At $11$ the reduction is $X^2(X^2+X+1)$, and
$P(11Y)/121$ is integral with reduction $Y^2+2Y-2$. Both quadratics
are separable there, so Hensel's lemma gives all four roots over an
unramified extension. Hence only $3,107$ ramify. Modulo two the factorization is
$X(X^3+X^2+1)$ with irreducible cubic, giving a $3$-cycle.
Thus the Galois group is $S_4$ and both ramified decomposition groups
are noncyclic. The lifting and automorphy argument of
\cref{lem:octahedral} now gives its conclusion at $321$ as well.

\subsection*{The tetrahedral contribution at 366}

For $N=366$ we require a form of conductor $M=549=3^2\cdot61$.
Take
\[
 P=X^4-7X^2+3X+1.
\]
Its discriminant is $183^2$, and its signs alternate at
$(-3,-2,0,1,3)$. Thus the splitting field is totally real, unramified
outside $3,61$, and its Galois group is contained in $A_4$.

At $3$ write $P=(X^2+1)^2+3(X-3X^2)$. Over the unramified quadratic
extension of $\Q_3$, Hensel factorization separates the two pairs
reducing to the roots of $X^2+1$. Each monic quadratic factor becomes
Eisenstein upon translation by the corresponding root of $X^2+1$,
since $P$ has valuation one there and the other factor is a unit.
Tame inertia therefore acts by a double transposition, and Frobenius
interchanges the pairs. The decomposition group acts transitively
and preserves the unordered partition into pairs. The stabilizer of this partition
in $A_4$ is the Klein four group, so the decomposition group equals
that group.

At $61$ the reduction is $(X+28)^3(X-23)$ and $P(-28)/61=9985$
is a unit at $61$. The same Eisenstein argument gives inertia of
order three. The Galois group is therefore $A_4$, and the decomposition
group at $61$ is cyclic since the normalizer in $A_4$ of a subgroup
of order three is that subgroup.

Use the tetrahedral embedding in $\mathrm{PGL}_2(\mathbb C)$. At $3$
use the tame lift for the Klein four group in the proof of
\cref{lem:octahedral}. At $61$ lift the cyclic group of order three
by sending an inertia generator to $\operatorname{diag}(\zeta_3,1)$
in a suitable basis, with $\zeta_3$ a primitive cube root of unity.
Take unramified lifts elsewhere. The conductor exponents at $3,61$
are two and one, respectively, and are minimal. Indeed, at $3$ the
local representation stays irreducible under twisting and has no
inertia invariants, while at $61$ projective inertia is nontrivial.
The determinant is at most tamely ramified. Tate's theorem and the
same Langlands--Tunnell argument as above give a twist-minimal
cuspidal newform $f$ of eigenvalue $1/4$ and conductor $549$ with
nebentypus of conductor dividing $183$ and no nontrivial self-twist.

Here $183$ is the only proper divisor $d$ of $366$ for which
$549\mid d^2$. Let $K$ be the kernel of the reduction map
$G_{366}\to G_{183}$. In the deck span $W$ of $F(z)=f(z/366)$
take the vector
\[
 F_0=F-|K|^{-1}\sum_{\gamma\in K}\gamma F .
\]
The average projects onto the forms from $\Gamma(183)$, which in
the coordinate $w=z/366$ are periodic of period $1/2$. Hence $F_0$
is nonzero, since $f(w)$ has first Fourier coefficient one.
By normality of $K$, the deck span of $F_0$ remains orthogonal to
all forms from $\Gamma(183)$. All its newform components are twists
of $f$ by the argument for $W$ above. The conductor divisibility
therefore excludes $U$-invariants and descent to every other proper
divisor. Any irreducible constituent in this span now supplies the
required full-level orbit at $1/4$ by determinant conjugation.

\subsection*{Separating the two extensions of a row}
The remaining $23$ rows are irreducible. Five require the trace
on the negative determinant coset. We detail the character normalization since
some local factors are nontrivial at $-I$.

In all five cases $N$ is squarefree. For each odd $p\mid N$ the
local row is Steinberg or an irreducible $D_j$ in the full-torus
indexing of \cref{sec:composite}. At $p=3$ the computed row $R_4$
is Steinberg, by its degree and values on the classes. At odd $p$ Steinberg extends by the permutation action
on the lines minus one. If $p\equiv1\pmod4$, choose $i_p^2=-1$
in $\F_p$. For a local representation $V$ with $V(-I)=(-1)^j I$
extend its action to determinant $-1$ by
$M\mapsto \mathrm i^{j\bmod 2} V(i_p M)$. Multiplication of two
such matrices verifies the rule. It preserves content and replaces
$t$ by $i_p t$ in the character lookup.

For $p\equiv3\pmod4$ and $D_j$, let $z$ be the chosen generator of
the norm-one torus. Choose $y$ in $\F_{p^2}^\times$ with $y^2=z$.
It has order $2(p+1)$ and norm $-1$. Extend the character
$\theta(y)=\exp(\pi\mathrm i j/(p+1))$ from this cyclic subgroup
to $\F_{p^2}^\times$. For completeness the extension to the finite
matrix group follows from a virtual character. With $Z$ the scalars,
$\mathcal U$ the upper unipotents, $\nu$ a nontrivial additive
character, and $C=\F_{p^2}^\times$ acting by multiplication, take
\[
 \operatorname{Ind}_{Z\mathcal U}^{\mathrm{GL}_2(\F_p)}
      (\theta|_Z\otimes\nu)
 -\operatorname{Ind}_{C}^{\mathrm{GL}_2(\F_p)}\theta .
\]
Its values at a scalar $a$, a noncentral Jordan block with eigenvalue
$a$, a split regular element and a nonsplit element with eigenvalue
$x$ are respectively
\[
 (p-1)\theta(a),\quad -\theta(a),\quad 0,\quad
 -\theta(x)-\theta(x^p).
\]
Indeed the central indices differ by $p-1$. In the Jordan case
the centralizer has order $|Z\mathcal U|$ and the sum over nonzero
additive arguments is $-1$. The nonsplit centralizer is $C$ and its
intersection with the class consists of the two conjugates.
Restriction to determinant one gives $D_j$. To see directly that
this extension is genuine, the squared norm on $\mathrm{GL}_2(\F_p)$
is one. The scalar and Jordan terms contribute $2/(p+1)$ together.
The nonsplit contribution is
\[
 \frac{1}{2(p^2-1)}\sum_{x\in C\setminus Z}
 |\theta(x)+\theta(x^p)|^2=1-\frac{2}{p+1},
\]
by $\theta\ne\theta^p$ on $C$ and orthogonality. The degree is positive.

On determinant $-1$ there are no repeated roots at these primes.
The nonsplit eigenvalues are $y^k$ for odd $k$. After division by
$\mathrm i^{j\bmod 2}$ the last character value is
$-2\cos(\pi jk/(p+1))$ for even $j$ and
$-2\sin(\pi jk/(p+1))$ for odd $j$. The code generates their traces
by the recurrence $u_{k+2}=u_1u_{k+1}+u_k$, $u_0=2$,
$u_1^2=\operatorname{tr}(z)-2$. In every tensor product the
suppressed phases multiply to $\pm1$ by the central sign condition.
Thus the two half traces are well defined up to interchange.
We label them by the signs used after suppressing the phases.

For each row here a finite cuspidal factor at an odd prime kills
the trace on upper triangular integral matrices of determinant $-1$
and on trace-zero reflections, since their two eigenvalues are
$1,-1$ up to order. Hence the kernel proof in
\cref{prop:signed163} gives
\[
 \mathcal S_R(h)=\sum_{t\ge1}
 \frac{2\ell\,g(\ell)}{\sqrt{t^2+4}}\,W_R^-(t),
 \qquad \ell=2\operatorname{arsinh}(t/2).
\]
Here $W_R^-$ is the telescoping sum above with $t^2+4=df^2$,
the masses $M_t^-$, and the extended character values.
The two multiplicity traces are $(\cT_R\pm\mathcal S_R)/2$.

\subsection*{The final comparisons}
For a normalized combination $F=\sum a_j B_j$ set
\[
 P_a(X)=\sum_{j=1}^m a_j
  \prod_{k=2}^j(2k+1)\prod_{k=j+1}^m(2X+2k+1).
\]
If $P_a$ has nonnegative coefficients, $F(i\theta)\ge1$ for
real $\theta$. Indeed the $2n$th moment of $2s-1$ for density $b_j$,
divided by the same moment for $b_1$, is
$\prod_{k=2}^j(2k+1)/(2n+2k+1)$ by the beta integral.
Clearing the positive denominator gives $P_a(n)$.
The assertion follows from the series of the hyperbolic cosine,
since $\sum a_j=1$. In particular, if
$Z_a=(T^2/4)\sum_j a_j/(2j+3)$, then
$F(i\theta)^2\ge1+Z_a\theta^2$.

\begin{proof}[Proof of \cref{prop:397}]
At $321,366$ the preceding constructions and the uniqueness of
the row above one justify the two subtractions. For the other
$23$ rows use $T=51/2$ and $h=F^2$, with at most three coefficients.
The following table gives all five cases requiring reflection.
The indices are on the full tori. The last column bounds the larger
of the two traces.
\[
\begin{array}{rllr}
\toprule
N & R & F & \text{upper bound}\\
\midrule
301&D_3\otimes D_9 & B_1&0.985558\\
339&\mathrm{St}\otimes D_{30}&(3B_1-B_2)/2&0.996781\\
355&D_1\otimes D_{17}&B_1&0.835490\\
381&\mathrm{St}\otimes D_{28}&B_1&0.735192\\
393&\mathrm{St}\otimes D_{16}&4B_1-4B_2+B_3&0.973477\\
\bottomrule
\end{array}
\]
The other $18$ are bounded by the ordinary trace alone.
The file \texttt{composite/refine.csv} gives each coefficient vector
as three integers divided by their sum. In the same directory,
\texttt{verify\_edge.py} checks $P_a$ exactly, evaluates
the quadratic form in $a$ by polarization, and checks every bound
directly in ball arithmetic. The largest final comparison occurs
at $339$ and is strictly below $0.996781$. By \cref{lem:detconj}
an exceptional eigenvalue would force a comparison of at least
one. This proves the proposition.
\end{proof}

\subsection*{Data availability and reproduction}
The Hexagon source includes the manuscript and a directory
\texttt{anc/} containing the Python programs, rational witnesses
and reference tables. Keep the directory beside
\texttt{Selberg\_397.tex}. From this parent directory, in a fresh
Python~3.12 environment on Linux with assertions enabled, run
\begin{verbatim}
    python3 -m pip install python-flint==0.9.0 numpy==2.4.6 \
        numba==0.67.0 llvmlite==0.49.0
    python3 anc/run.py --full
\end{verbatim}
The calculation regenerates the integer sums and finite convolution
matrices, then verifies the spectral inequalities and compares both
output tables with \texttt{Selberg\_397\_Levels.csv} and
\texttt{Prime\_Thresholds\_500.csv}. These cover the $171$ new levels
and the $94$ odd primes, respectively. The option \texttt{-{}-extra}
adds the independent numerical checks described above.
The driver documents the intermediate files and optional checks.

\end{document}